\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\allowdisplaybreaks[1]
\hypersetup{
  pdftitle={Continuous Split-State Non-Malleable Codes under Persistent Entanglement: Statistical Capacity and a Post-Quantum Rate Separation},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{claim}{Claim}[section]

\newcommand{\rowlen}{H_{\mathrm{row}}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\msg}{M}
\newcommand{\pad}{a_{\mathrm{pad}}}
\newcommand{\base}{c_{\mathrm{base}}}
\newcommand{\shift}{\mathsf{sh}}
\newcommand{\codekey}{\mathcal K}
\newcommand{\same}{\mathsf{same}}
\newcommand{\bob}{\mathsf{Bob}}
\newcommand{\hmin}{H_{\min}}
\newcommand{\ein}{\varepsilon_{\mathrm{in}}}
\newcommand{\eout}{\varepsilon_{\mathrm{out}}}
\newcommand{\etag}{\varepsilon_{\mathrm{tag}}}
\newcommand{\ehash}{\varepsilon_{\mathrm{hash}}}
\newcommand{\etail}{\varepsilon_{\mathrm{tail}}}
\newcommand{\esch}{\varepsilon_{\mathrm{sched}}}
\newcommand{\ec}{\varepsilon_0}
\newcommand{\dpur}{D_{\mathrm p}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Dec}{Dec}
\DeclareMathOperator{\Auth}{Auth}
\DeclareMathOperator{\Open}{Open}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Lin}{Lin}
\DeclareMathOperator{\pref}{pr}
\DeclareMathOperator{\cut}{cut}

\newcommand{\stopmark}{\mathsf{end}}
\newcommand{\Real}{\mathsf{Real}}
\newcommand{\Sim}{\mathsf{Sim}}
\newcommand{\Adv}{\mathsf{Adv}}
\newcommand{\Samp}{\mathsf{Samp}}
\newcommand{\Hash}{\mathsf{Hash}}
\newcommand{\Com}{\mathsf{Com}}
\newcommand{\Pad}{\mathsf{Pad}}
\newcommand{\vk}{\mathsf{vk}}
\newcommand{\eps}{\varepsilon}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\concat}{\mathbin{\Vert}}

\title{Continuous Split-State Non-Malleable Codes\\
under Persistent Entanglement\\[4pt]
\large Statistical Capacity and a Post-Quantum Rate Separation}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{December 31, 2026; revised January 1, 2027}
\begin{document}
\maketitle

\begin{abstract}
How much classical information can two shares protect through \(T\)
rewrites? Two noncommunicating laboratories retain their inputs and
quantum memory. An observer sees the decoded record through rejection.
For equal classical shares at zero communication, Benedek Blackthorn
established capacity \(1/(T+1)\) for batch reports and \(1/(2T)\)
with marker feedback~\cite[December 22, 2026, \S~17.5, pp.~83--87]{Blackthorn}.
Our statistical laboratories learn only whether to continue.

With perfect correctness and deterministic decoding, the supremum
over allocations is \(1/(T+1)\) for fixed \(T\) against arbitrary
spatial entanglement. Explicit codes on \((Tn,n)\) approach it with
arbitrarily small fixed slack. A separate family reaches relative
rate \(1-o(1)\) for \(T\to\infty\) with \(T^{10}\le n\).
For two \(n\)-bit shares, \(K\) messages and fixed \(T\ge2\), an
inequality for every positive integer split of \(T\) refines
Blackthorn's bound \(2n-(T+1)\log K\ge 2\log(1/\eps)-O_T(1)\)
at positive rate and vanishing error \(\eps\).
The refinement combines his signed-cell argument with a new
occupancy estimate. We extend his random-table coloring argument
to entangled strategies chosen after publication of the table.
An inefficient search attains limiting rate \(1/(T+1)\) for Schmidt
rank at most \(\lfloor 2^{n(T-1)/(2(T+1))}\rfloor\) per pure component
or any prescribed sublinear bound on mean entanglement entropy.
Unrestricted balanced capacity remains open. Stopping also at the
first accepted replacement permits rates approaching one half for
every polynomial horizon.

Under post-quantum decisional learning with errors (LWE), two balanced
codes attain \(\lambda/(2(\lambda+1))\) with rejection alone.
One length schedule suffices for every polynomial horizon with a
fresh public common reference string (CRS). Without setup the lengths
depend on a prescribed polynomial budget \(L(\lambda)\) and one code
serves all \(T\le L(\lambda)\). Both online simulations allow efficient
causal plaintext feedback and an untouched quantum reference.
\end{abstract}

\section*{Introduction}
Consider two successful calls. Each answer might be a fair bit
independent of the stored message, yet their parity might equal that
message. A guarantee for either answer alone would miss this dependence.
Continuous non-malleability asks for one simulation of the entire record,
including the time of rejection. The observer can see this record even
when the devices themselves learn only whether to proceed.

A split-state code stores a classical message in two strings. The
devices can agree to substitute a fixed encoding or leave the inputs
alone. A simulator~\cite{DPW} may therefore name literals and request
copies. A template can specify a copy, two identical random replacements
and another copy. Its literals may be correlated. One simulator must
work for every message. A copy substitutes a classical string. Quantum
systems belong to the laboratories and, in the computational experiment,
an outside observer. Quantum-message codes~\cite{BGJR} protect a
different payload.

\paragraph{Classical results and scope of this paper.}
Benedek Blackthorn's December 22, 2026 preprint
(\doi{10.5281/zenodo.25493976}) predates our first release.
Section~17.5 of that work~\cite[pp.~83--87, Theorem~17.2,
Proposition~17.3 and Corollary~17.4]{Blackthorn} treats two equal
classical words. For fixed \(T\) and zero communication it gives
batch capacity \(1/(T+1)\) and capacity \(1/(2T)\) with feedback
of marked reports. The coefficient two in the logarithmic error
cost, the signed product-cell argument
and the greedy \((2T+1)\)-coloring of the random table's dependency
graph are also due to Blackthorn.

The December 31, 2026 release (\doi{10.5281/zenodo.25823447})
contained Theorems~\ref{thm:it}, \ref{thm:first} and~\ref{thm:comp}
in the present numbering. The January 1 revision adds the balanced
results in Sections~\ref{sec:finite}--\ref{sec:rank} and the
plain-model result in Part~III.

\paragraph{Rates and experiments.}
The denominator counts the bits in both shares, including padding.
All constructions have perfect correctness, private encoder coins and
deterministic public decoding. Except in the first-replacement experiment,
only rejection stops the run. A successful replacement leaves the next
call available. Write \(r_\lambda=\lambda/(2(\lambda+1))\) and
\(d_n=\lfloor 2^{n(T-1)/(2(T+1))}\rfloor\).

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Guarantee & Shares & Calls & Rate\\
\midrule
Statistical, all dimensions (\ref{thm:it}) & \((Tn,n)\) & Fixed \(T\) & \(1/(T+1)\) (sup.)\\
Statistical, all dimensions (\ref{thm:it}) & \((Tn,n)\) & \(T\to\infty,\ T^{10}\le n\) &
\((1-o(1))/(T+1)\)\\
Statistical, checked padding & \((n,n)\) & Fixed \(T\ge2\) & \(1/(2T)\) (sup.)\\
Statistical, rank or entropy (\ref{thm:rank}) & \((n,n)\) & Fixed \(T\ge2\) & \(1/(T+1)\)\\
Statistical, first replacement (\ref{thm:first}) & \((n,n)\) & Every polynomial \(H\) &
\(\ge 1/2-\xi\)\\
\midrule
LWE, fresh public CRS (\ref{thm:comp}) & \((n,n)\) & Every polynomial \(T\) & \(r_\lambda\)\\
LWE, zero CRS bits (\ref{thm:plain}) & \((n,n)\) & \(T\le L(\lambda)\) & \(r_\lambda\)\\
\bottomrule
\end{tabular*}
\end{center}

\subsection*{What determines a successful prefix?}
\paragraph{Statistical security.}
At \(T=2\) the proof can disclose one complete changed key and a short
string while keeping the honest key fresh. Two full keys would exceed
the budget. If both headers change and both calls succeed, a hash
of the pair identifies the large spectral components. On the
remainder either coordinate has enough entropy for an authentication
test when its returned ciphertext has small operator marginal.
We separate the coordinates at the level of amplitudes. At fixed
\(T\) each test can use just over \(T-1\) key lengths. For growing
\(T\) we sacrifice another fraction \(1/(T+1)\) of the payload to
disclose every changed key at once.

\paragraph{Public setup.}
In Part~II matched headers and fixed analysis data determine every
expanded literal. For a fixed sequence acceptance factors into two
local events. An orthogonal sum over sequences bounds each round
independently of their number. Consecutive differences of tests account
for rejection, costing a factor linear in the horizon in the statistical
estimate without changing the lengths.

\paragraph{No setup.}
In Part~III matched headers need not determine a literal. We also
index a successful prefix by short keys. Given these keys each laboratory
can compute trial feedback locally. An independent fingerprint compares
the entire sequence of long headers. The number of key lists depends
on the horizon. Section~\ref{sec:budget-limit} explains both uses of \(L\).

\paragraph{Reading the rates.}
Parentheses in the first column refer to theorems. The first four rates
are asymptotic. Rows one and three take the supremum as fixed rational
\(\xi\in(0,1/2)\) decreases to zero. At \(T=2\) they approach \(1/3\)
and \(1/4\), respectively. Theorem~\ref{thm:it} bounds every allocation.
For equal shares and fixed \(T\ge2\) the unrestricted question remains
open, with \(\frac1{2T}\le C_{\rm bal}(T)\le\frac1{T+1}\).
Theorem~\ref{thm:finite} refines the converse for every positive split.
Row four attains the upper endpoint by finite, non-polynomial search
for mixtures with Schmidt rank at most \(d_n\) per pure component or
any specified \(o(n)\) bound on mean entanglement entropy. Row five
continues only on exact return of both strings, including padding.
A different valid pair ends the run, even if it decodes to the same message.

For fixed \(T>1\) and sufficiently large \(\lambda\), the last two
rates exceed the statistical upper bound. The fresh public CRS permits
one schedule with \(k=\lambda H\) for overhead \(H\) per share.
Without setup choose the polynomial \(L\) before the lengths. A single
plain-model schedule for all polynomial horizons remains open.

\subsection*{Which observations can a simulator reproduce?}
\paragraph{Joint reports.}
Cheraghchi and Guruswami~\cite{CG} proved classical one-use capacity
\(1/2\). Chattopadhyay, Goyal and Li~\cite{CGL} studied one-to-many
codes. Aggarwal, Boddu and Jain~\cite[Theorems~1--4 and Appendix~A,
Definitions~15--16]{ABJ} already simulate the joint literal/copy vector
under two local isometries with shared entanglement, including
\(t=n^{\Omega(1)}\) outputs and \(n^{\Omega(1)}\) message bits in two
\(n\)-bit states. Their distributional definition requires neither an
efficient online simulator nor a retained reference. With continuation
alone we too can generate two lists and then stop them.

\paragraph{Markers and rejection.}
Blackthorn~\cite[\S~17.5, Corollary~17.4]{Blackthorn} obtains
\((1-\alpha)/(T+1)\) in a batch and \((1-\alpha)/(2T)\) with feedback
when communication per direction divided by word length tends to
\(\alpha<1\). Both retain the original pair. The comparison uses
independent uniform words, marks exact returns and decodes changes.
Rejection may occur inside the list. With feedback both markers and
rejections can affect later maps.

Here the statistical laboratories learn only whether to continue.
At zero communication fix classical coins, always supply continuation,
then stop both marked batches at their respective first rejections,
fill with \(\bot\) and expand copies. This common postprocessing for each
message and averaging over coins transfer classical batch achievability.
The less informative unmarked record needs its own converse
(Sections~\ref{sec:count} and~\ref{sec:finite}). Checked padding gives a
lower bound here, distinct from the marker-feedback capacity result.

\paragraph{Persistent writes and changed words.}
Faust et al.~\cite{FMNV} studied limits of repeated two-state queries.
Jafargholi and Wichs~\cite{JW} distinguish persistence of writes from
self-destruction. Aggarwal, Kazana and Obremski~\cite[Definition~6,
Remark~1 and Theorem~1]{AKO} give efficient unconditional security
with self-destruction for persistent classical writes. Functions compose
on the current word and the first different valid word is disclosed
in full, ending the run. Theorem~\ref{thm:first} uses that stopping
time with a decoded literal. Our main rule continues, with persistent
quantum memory and access to the original inputs. Aggarwal et
al.~\cite{ADNOP} use eight states with self-destruction. The threshold
sharing problem of Brian, Faonio and Venturi~\cite{BFV} also imposes
access and privacy conditions and allows joint tampering in fixed
blocks. We count total storage without a separate privacy requirement.

\paragraph{Adaptive computational replies.}
Ostrovsky et al.~\cite[Definitions~3--4 and Theorems~1, 3]{OPVV}
give classical plain-model security from one-to-one one-way functions.
Their oracle masks either challenge plaintext by the same symbol
even on changed encodings, gives other literals and absorbs rejection.
If \(m_0\) is stored, full plaintext feedback here reveals \(m_1\ne m_0\)
on a submission decoding to \(m_1\), and expands a copy to \(m_0\).

Dachman-Soled and Kulkarni~\cite[Theorems~2 and~4]{DK} use a CRS
and injective one-way functions for one bit in two states and, via
one-to-one commitments, multiple bits in four states. Their adaptive
oracle applies local functions to the originals, marks exact returns,
gives full valid changed words and stops on rejection. For that oracle
their no-CRS theorem rules out a reduction, black-box in the adversary,
from one-bit two-state security to a true falsifiable assumption~\cite[Definitions
2--4, 6--7 and Theorem~5]{DK}. Here even full plaintext feedback hides
the submitted words and equality flags, giving the same reply for a
copy and a new encoding of the stored message. That lower bound thus
does not apply. Venturi~\cite[Theorem~4.3]{Ven} allows disclosure of
tampered codewords and exponentially many non-persistent queries with
three states, a public prime and constant rate.

Coretti, Faonio and Venturi~\cite[Definition~2, Fig.~1, Theorem~1(ii)
and Sections~3.2, 5.1]{CFV} already obtain classical adaptive rate
\(1/2\) with a CRS, decoded replies and external copy expansion. Their
compiler duplicates and compares an authenticated ciphertext and uses
agreement on a unique candidate message. The ACNS theorem assumes
non-interactive zero knowledge and collision-resistant hashing. The
compiler uses secret-key authenticated encryption, with non-malleable
public-key encryption as an application. Rate one there uses non-adaptive
queries with a CRS or adaptive queries with a random oracle. We retain
a long common ciphertext and use only polynomial-modulus decisional LWE
for straight-line simulation with persistent entanglement and a reference.

\subsection*{From one use to a list of changes}
\paragraph{Prescribed messages.}
For separate classical functions Wang and Tan~\cite[versions~1--2]{WT}
give setup-free length \(2k+O(k/\log k)\) on December 26, 2026.
Their December 31 revision gives \(k+O(\log^6 k)\) bits per share at
error at most \(k^{-\log k}\) under individual tampering, hence
\(2k+O(\log^6 k)\) in total at threshold and share count two.
Batra, Boddu and Jain~\cite[Theorems~1, 4, 7 and Corollary~3]{BBJ}
approach \(1/2\) for a randomness encoder generating its own payload
and \(1/5\) for uniform classical messages under entangled tampering.
An average can hide large error on one message. Boddu~\cite[Theorem~12
and Corollaries~23--24]{Boddu} uses fresh padding before a keyed
permutation for one simulator on all messages, approaching \(1/5\)
with unequal shares and \(1/8\) after balancing.

Our one-use codes~\cite{PW,PWC} approach one half without setup. The
first treats arbitrary spatial entanglement, the second commuting
operators. Each simulates one classical decoded output by a single law
for all messages. Here we use spatial tensor products. The entropy
tree, cipher, seeded extraction and spectral recovery arguments in
Part~I adapt the one-use construction and proofs of~\cite{PW},
distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
We prove all needed specializations here, including simultaneous
separation and common normalization for a tuple of changed keys.

\paragraph{Quantum extraction.}
De et al.~\cite{DPVR} analyze weak designs with quantum side information.
Boddu, Jain and Kapshikar~\cite[Lemmas~1--2 and Theorems~4--5]{BJK}
develop alternating extraction and simultaneous guarantees.
See also one-to-many extraction in~\cite[Appendix~A]{ABJ} and unequal
lengths with a correlation breaker in~\cite[Algorithms~1--3 and Theorem~8]{BBJ}.
Section~\ref{sec:inner} proves the common transmission estimates.

\paragraph{Quantum-message companion.}
Batra, Boddu and Jain~\cite[Theorem~5 and Corollary~1]{BBJ} also encode
a quantum message in three shares for one use. Our companion~\cite{PWQ}
initially gave fixed-horizon statistical capacity \(1/(T+1)\) in diamond
norm against commuting laboratories and a computational code with public
setup. Its later December 31 deposit already gives two shares without
setup for a prescribed polynomial budget, qubits on one side and rate
tending to \(1/2\) after balancing~\cite[Part~IV, \S~29]{PWQ}.
Submissions are consumed, feedback is survival only, and the input
can be delivered at most once among possibly entangled replacements.
Here copies may recur and computational replies may include plaintexts.
The companion credits our December 31 release for separating advice
and public-CRS simulation. Section~\ref{sec:short} compares the list estimates.

\clearpage
\part{Statistical capacity}
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\(L,R\) & Shares in the experiment, \(L\) also the tree depth\\
\(H,\rowlen,H(\mathbf J,o)\) & Replacement horizon, extractor row length, event test\\
\(J,\mathbf J,h_0\) & One cipher key, tuple of changes, tuple hash length\\
\(d,\lambda_{\rm mix}\) & Right seed length and mixing factor before the balanced results\\
\end{tabular}\end{center}
\section{Experiments and the counting converse}\label{sec:experiment}

\subsection{Local operations and observation}
An encoder on message \(i\in\mathcal M\) samples classical
shares \((L,R)\) of lengths \(n_L,n_R\). Write \(D_*=n_L+n_R>0\)
and \(K_*=|\mathcal M|\ge2\). The rate is \(\log K_*/D_*\), using
binary logarithms. A fixed table \(\Dec\) takes a pair to
\(\mathcal M\cup\{\bot\}\) and returns \(i\) on every point of
the support \(S_i\) of the honest law \(P_i\).

The laboratories start with an arbitrary normal state on a tensor
product, independent of the message and encoder coins. At each live
round a local quantum instrument at each site outputs a classical
string of the prescribed length. All private classical and quantum
memory can be used again. The labs cannot communicate. They learn only
whether another call occurs. Each lab has its original share. Delivering
its own most recent write after the first round is equivalent, since
it can retain either classical string in private memory.

In the ordinary experiment the decoder has just a death bit. Any
success produces a literal message and permits another call. The
first failure fills the suffix from that position with \(\bot\).
We also consider a marked observation that writes \(\same\)
whenever the submitted pair is exactly the original pair.
For the first-replacement experiment a live round continues precisely
when
\[
                  (L',R')=(L,R).
\]
The game must have access to both complete original strings to test
this, including padding. A different valid pair ends the record with
its literal followed by \(\stopmark\) symbols, even if that literal equals
\(i\). Failure still gives the absorbing \(\bot\) suffix. The comparison
is performed by the game, with no stored-plaintext test in the decoder.

For each strategy, including its initial state, we require one law
\(Q\) on legal templates that works for all messages and all events.
Write \(Q[i]\) for substitution of \(i\) for each \(\same\), leaving
literals and terminal symbols alone. If \(Z_i\) denotes the unmarked
record, the required comparison is
\begin{equation}\label{eq:ordinary}
       \max_i\TV(\mathcal L(Z_i),Q[i])\le\eps .
\end{equation}
Here \(\TV\) is the maximum absolute event difference. Our statistical
constructions give the stronger bound
\(\max_i\TV(\mathcal L(Z_i^{\rm marked}),Q)\le\eps\), which implies
\eqref{eq:ordinary} by expansion. The private final memories are
excluded. There is no external quantum register in this observation.

\begin{theorem}[Statistical rates]\label{thm:it}
For every fixed integer \(T\ge1\), the supremum of asymptotic rates
over share allocations with vanishing error in \eqref{eq:ordinary}
and rejection as the only stopping condition is \(1/(T+1)\).
For fixed rational \(0<\xi<1/2\) and all sufficiently large \(n\)
there is a uniform polynomial-time code on \((Tn,n)\) with
\(\ell=\lceil(1-2\xi)n\rceil\) message bits and marked error at most
\(2^{-n^c}\) for some \(c=c(T,\xi)>0\).
There is also a uniform family with marked error at most
\(2^{-n^{1/260}}\) eventually for \(T^{10}\le n\), whose rate divided
by \(1/(T+1)\) tends to one whenever \(T\to\infty\) in that range.
\end{theorem}

\begin{theorem}[First accepted replacement]\label{thm:first}
For every fixed rational \(0<\xi<1/2\), the \(T=1\) construction
on \((n,n)\) has rate at least \(1/2-\xi\) and, under the
first-replacement rule, marked error at most \(3H\,2^{-n^c}\) for
every finite horizon \(H\) and all sufficiently large \(n\).
The same code works for all polynomial \(H\).
\end{theorem}

\subsection{A converse for arbitrary allocations}\label{sec:count}
We use Blackthorn's observation~\cite[\S~17.5, pp.~85--86]{Blackthorn}
that fixing an opposite input lets each side report local labels
outside a set of target messages. We account for rejected pairs
and unequal lengths through the two line counts below.
We prove the upper bound using only the unmarked premise. Correctness
makes the nonempty \(S_i\) pairwise disjoint. A row fixes the left
index, a column the right. Let \(v,h\) be the maximum numbers of
distinct accepted labels in a row and a column, respectively, and set
\(N_L=2^{n_L}, N_R=2^{n_R}\).

\begin{proposition}\label{prop:upper}
If \eqref{eq:ordinary} holds for every strategy on \(T\ge1\)
calls with continuation after every success, then
\[
 \eps\ge \frac12-\frac{3\,2^{D_* /(T+1)}}{K_*-1}.
\]
In particular, when \(\eps\le1/4\),
\(\log K_*/D_*\le 1/(T+1)+(\log 13)/D_*\).
\end{proposition}

\begin{proof}
For \(i\ne j\) an event requiring the first answer outside
\(\{i,j\}\) has the same ideal probability under \(i,j\) when it
depends only on that answer. The same holds for any subset of
\((\mathcal M\setminus\{i,j\})^T\). In the latter case only literal
templates can contribute. Hence the corresponding actual probabilities
differ by at most \(2\eps\) for each fixed strategy.

\paragraph{Counts on a single line.}
We first show
\begin{equation*}\tag{D1}\label{eq:d1}
                \min(v,h)\ge(1-2\eps)(K_*-1).
\end{equation*}
If \(v<K_*\), take a row \(l_0\) missing label \(i\). Let \(U_j\)
be the left projection of \(S_j\). For each \(j\ne i\) use the
left map equal to the identity on \(U_j\) and equal to \(l_0\)
elsewhere, with the right index unchanged. On message \(j\) the
first answer is \(j\). On message \(i\) the probability of an
answer outside \(\{i,j\}\), counting rejection, is at most \(2\eps\).
For a point \((l,r)\in S_i\), at most \(v\) projections contain
\(l\), including \(U_i\). Among the remaining at least \(K_*-v\)
indices, at most one equals \(\Dec(l_0,r)\), and this value
cannot be \(i\). The sum of the outside-event indicators is
therefore at least \(K_*-v-1\). Averaging gives
\(K_*-v-1\le 2\eps(K_*-1)\). The case \(v=K_*\) is immediate.
Exchanging the indices proves the other inequality.

\begin{claim}[Representation of product bins]\label{cl:bins}
Fix \(2\le g<\min(h,v)\) and nonnegative integers \(a+b=T\).
For any \(g\)-element target set \(B\), every product partition into
at most \(U=(h-g)^a\) left and \(V=(v-g)^b\) right bins is readable
from all-accepted records avoiding \(B\). An empty power equals one.
\end{claim}
Indeed, a column attaining \(h\) has
representatives for \(h-g\) distinct labels outside \(B\).
Use this column in the first \(a\) positions. Any map from the
left alphabet to \(U\) bins can be recorded by the corresponding
\(a\)-letter words in those representatives. Similarly use a row
attaining \(v\) for \(b\) positions and any map to \(V\) bins on
the right. A zero-length part encodes just one bin. Consequently
each product partition \(F\) of these sizes is represented injectively
by all-accepted literal records avoiding \(B\), using only local
functions of the original indices. This step needs continuation after
replacements.

\paragraph{Averaging the partitions.}
For the maximal bin counts \(U,V\) this gives
\begin{equation*}\tag{D2}\label{eq:d2}
 \eps\ge 1-\frac1g-\frac{g-1}{K_*-1}
 \left(\frac{N_L-1}{U}+\frac{N_R-1}{V}
       +\frac{(N_L-1)(N_R-1)}{UV}\right).
\end{equation*}
For \(i\in B\), let \(E_i\) be the cells of \(F(S_i)\) appearing in
no other \(F(S_j)\) with \(j\in B\). Identify them with their literal
records. The \(E_i\) are disjoint and the same template law serves
every \(i\in B\) at this fixed \(B,F\). Thus
\[
       \frac1g\sum_{i\in B}P_i\{F(L,R)\in E_i\}\le \frac1g+\eps .
\]
Average over uniform \(B\), uniform \(i\in B\) and independent uniform
bin assignments on the two alphabets. Equivalently choose \(i\)
first, then its \(g-1\) companions without replacement. For a point
in \(S_i\), each point in another support has its label selected
with probability \((g-1)/(K_*-1)\). Coincidence of cells costs
\(1/U,1/V,1/(UV)\) according as only the left, only the right,
or both indices differ. Disjointness bounds the respective numbers
of points by \(N_L-1,N_R-1,(N_L-1)(N_R-1)\). A union bound for
failure to lie in \(E_i\) gives \eqref{eq:d2}.

\paragraph{Allocating the coordinates.}
Set \(x=2^{D_* /(T+1)}\),
\(a=\min\{T,\lfloor(T+1)n_L/D_*\rfloor\}\) and \(b=T-a\).
Then \(N_L\le x^{a+1}\), \(N_R\le x^{b+1}\) and
\(N_LN_R=x^{T+1}\). If \(\min(h,v)\ge\lceil x\rceil+2\),
take \(g=2\) in \eqref{eq:d2}. Each term in parentheses is at most
\(x\). Otherwise \eqref{eq:d1} gives
\(\eps\ge1/2-(\lceil x\rceil+1)/(2(K_*-1))\), which suffices as well.
At error at most \(1/4\) we obtain \(K_*\le1+12x\le13x\).
\end{proof}

The bound uses arbitrary partitions and a fixed perfectly correct
decoder. It is the joint comparison that constrains the horizon.
If \(D_*,T\to\infty\) with vanishing error, the rate tends to zero.
Even a single family working for every fixed \(T\) has limiting
upper rate at most \(1/(T+1)\) for each \(T\), hence zero.

The construction uses a tree of short functions, a cipher and a key
map. We first give the operator estimates on finite supports.
Section~\ref{sec:dimension} passes to arbitrary spatial states.

\subsection{Conventions and entropy estimates}\label{sec:conventions}

Logarithms are binary. We write \(A\le B\) for positive semidefinite
order and take inverses on supports. A classical-quantum (cq) state
is block diagonal in its classical label. Substates have trace at most
one. Trace distance \(\Delta\) is half the trace norm, equal for
equal-mass states to the maximum probability difference on an effect
\(0\le V\le I\). A positive operator-valued measure (POVM) consists of
positive effects summing to \(I\). Pulling back classical output
projectors through a channel gives such a measure. We may retain a
dilation and its work space. Local effects act on separate tensor factors.

For normalized states write \(S(A)=-\tr A\log A\) and
\(H(A\mid B)=S(AB)-S(B)\), using register names for their marginals.
Entropy is at most the logarithm of dimension and at least minus the
logarithm of the largest eigenvalue. Conditional entropy obeys the
chain rule and increases weakly on dropping conditioning registers by
strong subadditivity~\cite{LR}. For a classical \(A\) of alphabet size
\(d_A\), it lies in \([0,\log d_A]\), by copying the label and applying
these inequalities. Forgetting a binary mixture label increases
conditional entropy by at most the entropy of that label. Thus if two
such states are at distance \(e\), then
\begin{equation}\label{eq:continuity}
 \abs{H(A\mid B)_\rho-H(A\mid B)_\sigma}
 \le e\log d_A+(1+e)h_2\bigl(e/(1+e)\bigr)
 \le e\log d_A+4\sqrt e .
\end{equation}
Indeed, adding the negative and positive Jordan parts of \(\rho-\sigma\)
to \(\rho\) and \(\sigma\), respectively, gives the same matrix.
Divide it by \(1+e\) and apply the mixture bounds to the two descriptions.
The binary entropy satisfies \(h_2(x)\le 2\sqrt x\) for \(x\le 1/2\).

\subsection{Parameters and uniform arithmetic}\label{sec:parameters}

Until Section~\ref{sec:growing} fix \(T\) and \(\xi\).
All asymptotic constants may depend on them.
Put \(n_X=Tn\), \(\ell=\lceil(1-2\xi)n\rceil\) and set
\[
\begin{aligned}
 \gamma&=2^{-14-\lceil\log T\rceil},& \alpha&=\xi/100,& d_0&=\alpha/8,\\
 \kappa&=d_0\gamma^{16},& \eta_0&=\kappa^4,&
 L&=\lceil 2/\kappa\rceil .
\end{aligned}
\]
Put \(N=100(L+3)\) and let \(P\) be the least power of two satisfying
\(P^N\ge n\). The remaining lengths are
\[
 m=P^{100},\quad b=P^4,\quad r=m/128,\quad d=P^{52},
 \qquad n_0=\lceil n/m^L\rceil m^L .
\]
Put \(r_1=\lfloor r/(2T)\rfloor\). The right seed has \(d\) bits, a test seed \(m\) bits and a short tag
\(b\) bits. For \(P>1\), \((P/2)^N<n\le P^N\), so
\(\log n=O_{T,\xi}(\log P)\), \(m^L/n<2^NP^{-300}\), and
\(n_0/m^L>2^{-N}P^{300}\). In particular \(n_0=n+o(n)\le 2n\)
eventually. The large separation of scales simplifies the estimates.
The resulting block lengths are asymptotic.

For fields of binary degree \(2^k\), start with \(\F_2\) and
\(\theta=1\). At step \(i\) adjoin \(z_i\) with
\(z_i^2+z_i=\theta\) and replace \(\theta\) by \(\theta z_i\).
The absolute trace of \(\theta\) stays one. Indeed every \(w^2+w\)
has trace zero, so the quadratic is irreducible, and the conjugates
\(z_i,z_i+1\) have relative trace one. We use the monomial tensor basis
\[
  z_1^{e_1}\cdots z_k^{e_k},\qquad e_i\in\{0,1\},
  \quad\text{in order of }\ \sum_{i=1}^k 2^{i-1}e_i .
\]
Splitting a word into \(a+bz_k\) at the last step reduces multiplication
to a constant number of multiplications at half the degree and linear
work. Thus the arithmetic is uniform and polynomial in the binary
degree. The trace pairing is nondegenerate, since multiplication by
a nonzero element permutes the field.

For a field of polynomial order whose degree requires a different
construction, take the first monic irreducible binary polynomial in
coefficient order by trial division. This is polynomial in the order.
Existence follows by considering the roots of \(T^{2^a}-T\) in its
splitting field. For \(a\ge2\) the union of proper subfields has size
at most \(\sum_{i=1}^{\lfloor a/2\rfloor}2^i<2^a\), and degree one
is immediate. We use fixed binary coordinates throughout. Addition
of strings is XOR. The polynomial \(P_v\) uses successive field words
of the fixed-length string \(v\) as coefficients, constant term first,
zero padding the last word. The map \(\cut_j\) keeps the first \(j\)
bits of its argument.

The tree list on \(n_0\) bits fixes the key and ciphertext lengths
in Section~\ref{sec:outer}, hence the output length of the key map
in Section~\ref{sec:inner}. Section~\ref{sec:simulation} gives storage
and decoding. All spectral choices are confined to the proof.

\section{Hashing and a tree of short functions}\label{sec:extract}

In Section~\ref{sec:bands} fixing one base key will cancel the cost
of the other \(T-1\) keys. The resulting blocks on the right are
diffuse. We need a single row that spreads a fixed fraction of their
mass over light spectral components, using the same bit function on
all siblings. We develop the entropy tree of~\cite[\S~2]{PW} for this purpose.

\subsection{Hashing with quantum side information}\label{sec:hashing}

For positive blocks \(A_w\) on \(B\) of total trace at most one,
\(\hmin(W\mid B)\ge h\) means that \(A_w\le 2^{-h}R\) for all \(w\)
and one density operator \(R\). Write \(U_j\) for a uniform \(j\)-bit
register. When comparing a substate with a product containing \(U_j\)
we keep the original marginal, including its mass.

\begin{lemma}\label{lem:collision}
Suppose \(\hmin(W\mid B)\ge h\) and a uniform member \(f\) of a finite
list of maps to \(j\) bits satisfies
\(\Pr_f[f(w)=f(v)]\le 2^{-j}+\delta\) for distinct \(w,v\).
For \(G=\sum_w A_w\), let \(\rho^f\) be the cq substate of the hash
and \(B\). Then
\begin{equation}\label{eq:collision}
 \E_f\Delta(\rho^f,U_j\otimes G)
 \le \tfrac12\sqrt{2^j(2^{-h}+\delta)} .
\end{equation}
\end{lemma}

\begin{proof}
The zero state is immediate. For a Hermitian \(D\) supported on \(G\),
test with \(\operatorname{sign}(D)\) and pair
\(G^{-1/4}DG^{-1/4}\) with \(G^{1/4}\operatorname{sign}(D)G^{1/4}\)
in the Hilbert--Schmidt inner product. The squared norm of the second
factor is at most \(\tr G\le1\), by Cauchy--Schwarz and contraction.
Thus
\[
 \norm{D}_1^2\le\tr(DG^{-1/2}DG^{-1/2}).
\]
The numbers \(c_{wv}=\tr(A_wG^{-1/2}A_vG^{-1/2})\) are nonnegative
and sum to \(\tr G\). Their diagonal sum is at most \(2^{-h}\),
since the effects \(G^{-1/2}A_wG^{-1/2}\) sum to the support projection
and we can bound each tested \(A_w\) by \(2^{-h}R\).
For \(D_z=\sum_{w:f(w)=z} A_w-2^{-j}G\), summing the right side
over \(z\) gives
\[
 \sum_{w,v}\bigl(\ind_{\{f(w)=f(v)\}}-2^{-j}\bigr)c_{wv}.
\]
Its average is at most \(2^{-h}+\delta\).
Cauchy--Schwarz over the output blocks and the seed now gives
\eqref{eq:collision}.
\end{proof}

Two lists will serve different purposes. For a seed \(z=(a,u)\) of
\(m\) bits, regarded as two words in \(\F_{2^{m/2}}\), put
\[
 E(v,z)=\cut_b\bigl(uP_v(a)\bigr).
\]
For inputs of a common length at most \(2n\) the excess \(\delta\)
is at most \(2n\,2^{-m/2}\). Outside the roots of a nonzero
difference polynomial the multiplier makes the product uniform.

For a single bit on an \(s_*\)-bit block, choose the least binary field
order \(q\ge 8(s_*+1)\gamma^{-40}\) and evaluate \(P_w\) at every
field point. Use the \(\log q\) output bits in turn as coefficients
over the least binary field of order \(q'\ge 8(1+\log q)\gamma^{-40}\).
For each evaluation there and each multiplier in that field take the
absolute trace of the product. This gives \(q(q')^2\) entries, in
lexicographic order with repetitions allowed. Two distinct words
agree before multiplication with probability at most
\(s_*/q+(\log q)/q'\). Otherwise the trace of their difference
after multiplication is balanced. Hence the collision excess is
at most \(\gamma^{40}\) and the list size is
\(O(s_*\log^2(s_*+2))\).

\subsection{A tree with a common function on siblings}\label{sec:tree}

Pad the input word to \(n_0\) bits and split each node into \(m\)
consecutive equal children for \(L\) levels. For each internal node
and each entry of the single-bit list for its child length, include
one row applying that same function to each of its \(m\) children
in order. Index the resulting maps by \(h_i\), \(0\le i<D\), in
depth order, then left to right and in list order. At each level the
sum of child lengths counted once per parent is \(n_0/m\). Thus
\begin{equation}\label{eq:rows}
 D=O_{T,\xi}\bigl((n/m)\log^2(n+2)\bigr),\qquad
 Db=O_{T,\xi}(nP^{-96}\log^2(n+2))=o(n).
\end{equation}
We may translate each output by its own fixed \(m\)-bit string.

\begin{lemma}[Tree lemma]\label{lem:tree}
Let \(A_w\) be positive blocks indexed by the padded words on a space
of dimension \(q_0\), of total mass \(M_0\) with \(2^{-P}\le M_0\le1\).
Suppose
\[
 \sum_w A_w\le 2I/q_0,\qquad A_w\le 2^{-d_0n_0}I/q_0 .
\]
For some row \(i\), write \(A[z]=\sum_{w:h_i(w)=z}A_w\), including
any fixed translations. In the separate spectral decompositions of
the \(A[z]\), the parts with eigenvalues at most
\begin{equation}\label{eq:light}
 2^{-m+\gamma m}/q_0
\end{equation}
have total trace at least \(\eta_0^{L+1}M_0\).
\end{lemma}

\begin{proof}
We first descend to a node at which no child has much mass below
a slightly stronger entropy threshold. The chain rule will then
force good average extraction on the children. The last step must
transfer this conclusion back to the original bins.

\paragraph{Descent.}
At depth \(j\) consider a normalized ensemble on a node of length
\(s_*\), with the register \(B\) still of dimension \(q_0\).
Its density on \(B\) is at most \(2^aI/q_0\) and each node word has
block at most \(2^{a-d_js_*}I/q_0\), where
\[
 d_j=d_0+j\kappa,\qquad a\le P+1+j\log(1/\eta_0).
\]
The root has these bounds after normalization. For a child of length
\(l=s_*/m\), sum to obtain its marginal blocks on \(B\). If some
child has mass at least \(\eta_0\) at eigenvalues at most
\(2^{-d_{j+1}l}/q_0\), keep just those parts, normalize and descend
to that child. Normalization costs at most \(\log(1/\eta_0)\) bits
in the two bounds.

Multiplying the current ensemble by \(M_0\) and all success fractions
so far gives blocks dominated by the corresponding original marginals.
Indeed restriction first sums positive blocks, then a spectral cut
decreases each summed block. At depth \(L\) the word bound would
give total mass at most \(2^{a+(1-d_L)s_*}<1\), since \(d_L\ge d_0+2\)
and \(s_*\ge 2^{-N}P^{300}\). We therefore stop at an internal node.

\paragraph{Entropy at the stopping node.}
Write \(W_1,\ldots,W_m\) for its children of length \(l\).
The largest eigenvalue bound on the full cq state and
\(S(B)\le\log q_0\) give
\begin{equation}\label{eq:chain}
 \sum_{i=1}^m H(W_i\mid B,W_{<i})\ge d_jml-a .
\end{equation}
For a fixed child let \(R=(B,W_{<i})\). For each possible \(w\) of
that child, let \(P_w^{\mathrm{hi}}\) project onto eigenvalues above
\(2^{-d_{j+1}l}/q_0\) of its marginal block on \(B\). The total rank
is at most \(q_0 2^{d_{j+1}l}\). Apply these projectors controlled by
\(W_i\) and acting trivially on earlier children, then normalize.
The resulting state \(A\) of \(W_iR\) is within \(\sqrt{\eta_0}\)
in trace distance of the initial marginal. In fact the normalized
projected purification has overlap at least \(\sqrt{1-\eta_0}\)
with the original purification.

The projectors commute with the marginal blocks used to define them,
so \(A_B\le 2^aI/(q_0(1-\eta_0))\). With \(F=I_{W_i}\otimes A_R\)
and \(Q\) the support projection of \(A\), the controlled support gives
\begin{equation}\label{eq:rank}
 \tr(QF)\le \sum_w\tr(P_w^{\mathrm{hi}}A_B)
 \le \frac{2^{d_{j+1}l+a}}{1-\eta_0}.
\end{equation}
In particular there is no factor for the number of earlier words.

\paragraph{Smoothing in different eigenbases.}
Take positive eigenpairs \((p_u,e_u)\) of \(A\) and \((f_v,g_v)\)
of \(F\), within the classical blocks. The weights
\(p_u\abs{\ip{e_u}{g_v}}^2\) sum to one because \(A\) is supported
on \(F\). Under these weights \(Z=\log(f_v/p_u)\) has
\[
 \E Z=H(W_i\mid R)_A,\qquad \E 2^Z=\tr(QF).
\]
Put \(B_0=d_{j+1}l+a+\log(1/(1-\eta_0))\).
By \eqref{eq:rank}, integrating the tail bound \(2^{-x}\) above
\(B_0+x\) gives \(\E(Z-B_0)_+\le 1/\ln 2<2\).
For \(e_i=\Pr[Z<d_0 l/2]\) we obtain
\[
 H(W_i\mid R)_A\le B_0+2-e_i(B_0-d_0l/2).
\]
Applying \eqref{eq:continuity} and \eqref{eq:chain} and putting
\(\bar e=m^{-1}\sum_i e_i\) yields
\[
 (B_0-d_0l/2)\bar e
 \le \kappa l+a+a/m+\log(1/(1-\eta_0))+2
       +\sqrt{\eta_0}\,l+4\eta_0^{1/4}.
\]
Since \(a=o(l)\) and \(\sqrt{\eta_0}=\kappa^2\), this gives
\begin{equation}\label{eq:badchild}
 \bar e\le (2/d_0)\bigl(\kappa+\sqrt{\eta_0}+o(1)\bigr)
 \le 5\gamma^{16}.
\end{equation}

To turn this tail estimate into an operator bound, use amplitude
columns \(\sqrt{p_u}e_u\). In the group \(2^{-h-1}<p_u\le2^{-h}\)
delete the components with \(f_v<2^{d_0l/2-h-1}\).
All deleted entries lie in the lower tail, so their squared
Frobenius norm is at most \(e_i\). If \(V,\widetilde V\) are the
initial and retained column matrices, both have Frobenius norm at
most one. Factoring the difference of their products with their
adjoints gives
\(\norm{A-\widetilde V\widetilde V^*}_1\le2\sqrt{e_i}\).
Each group now contributes at most \(2^{-h}\) times its retained
spectral projector of \(F\). At a fixed \(f_v\) the sum of eligible
\(2^{-h}\) is at most \(4\,2^{-d_0l/2}f_v\), by the geometric
series. This proves
\(\widetilde V\widetilde V^*\le 2^{2-d_0l/2}F\).
The retained substate is cq because the entire procedure respects
the classical blocks.

\paragraph{A common row.}
Apply \eqref{eq:collision} to the retained substates with the
single-bit list. Undo both perturbations on the output and on the
reference marginal. Averaging over children and list entries and
using \eqref{eq:badchild}, the mean distance from uniform given \(R\)
is at most
\[
 2\sqrt{\eta_0}+2\sqrt{5\gamma^{16}}
 +\sqrt{2\bigl(4\,2^{-d_0l/2}+\gamma^{40}\bigr)}
 \le 8\gamma^8 .
\]
Equation~\eqref{eq:continuity} and concavity of the square root give
mean conditional entropy at least \(1-\gamma/4\) for the bit.
For each fixed list entry, the earlier output bits are functions of
the earlier children. Dropping those children in favor of their
bits can only increase the conditional entropies. The chain rule
and averaging therefore give a single common row whose output has
entropy at least \((1-\gamma/4)m\) given \(B\). A fixed translation
preserves this entropy.

\paragraph{Return to the original bins.}
In each original \(A[z]\) let the high projection select eigenvalues
above \eqref{eq:light}. Their ranks sum to at most
\(q_0 2^{(1-\gamma)m}\), by the original trace bound.
If the original light mass were below \(M_0\eta_0^{L+1}\), domination
along the descent and surviving mass at least \(M_0\eta_0^j\) would
give failure probability \(p\le\eta_0^{L+1-j}\le\eta_0\) for these
projections on the normalized node output.
Pinching into the two spectral parts cannot lower entropy.
The binary flag costs at most one bit. The weighted logarithms
of the dimension bounds for the high and complementary parts are
\[
 \begin{aligned}
 &(1-p)\bigl(\log q_0+(1-\gamma)m\bigr)+p(\log q_0+m)\\
 &\hspace{15mm}=\log q_0+(1-\gamma)m+p\gamma m .
 \end{aligned}
\]
Consequently the joint entropy is at most
\(\log q_0+(1-\gamma)m+\eta_0m+1\).
The marginal on \(B\) has entropy at least \(\log q_0-a\).
Since \(a=o(m)\), the resulting conditional entropy is below
\((1-\gamma/4)m\), a contradiction.
\end{proof}

\section{Encryption and the message incidence operator}\label{sec:outer}

The tree gives one useful equation on a diffuse ensemble. Honest
encryption needs mixing for \emph{every} nonzero combination. Without
shifts, repeated rows would have constant tag XOR over the nonce.
Four field words separate the characters as in~\cite[\S~3]{PW}.

\subsection{The ciphertext and its posterior}\label{sec:posterior}

Use a base key \(w=(\pad,u,v,j,h,\base)\), consisting of an \(\ell\)-bit
pad and five words in \(\F_{2^m}\). For a uniform \(m\)-bit nonce \(R\)
and payload \(\msg\) the base ciphertext is
\begin{equation}\label{eq:base}
 \begin{aligned}
 G(R)&=\cut_\ell\bigl((uRv^i)_{0\le i<\lceil\ell/m\rceil}\bigr),\\
 W&=\msg+\pad+G(R),\\
 T_{\mathrm{base}}&=\base+hP_{(R,W)}(j),\qquad
 x=(R,W,T_{\mathrm{base}}).
 \end{aligned}
\end{equation}
Here \(R\) is the constant coefficient in the tag polynomial.
A full key \(J\) also contains a shift
\(\shift=(A,B,A_1,B_1)\) of four words in \(\F_{2^{m/2}}\)
and \(D\) masks \(c_i\in\bits^b\). All fields are independent for
a uniform key. On \(w\) padded to \(n_0\) bits let
\(h_i(w)=(l_i,r_i)\) be the unshifted row. Define
\begin{equation}\label{eq:extra}
 \begin{aligned}
 z_i&=(l_i+AB^i,\ r_i+A_1B_1^i),\\
 t_i&=c_i+E(x,z_i),\qquad
 C=(x,(t_i)_{0\le i<D}) .
 \end{aligned}
\end{equation}
A zeroth power is always one. The key and ciphertext lengths, the
number of ciphertexts and the inverse density of a message fiber are
\[
 k=\ell+7m+Db,\quad \ell_C=\ell+2m+Db,\quad
 N_C=2^{\ell_C},\quad D_C=N_C/2^m .
\]
Let \(\Open(J,C)\) reject with \(\bot\) if the base tag or any extra
tag fails. Otherwise it returns \(W+\pad+G(R)\). In particular
the decoder uses the pad in the key and the masked word in \(x\).
Write \(V(J,C)=\ind_{\{\Open(J,C)\ne\bot\}}\).

\begin{lemma}\label{lem:posterior}
For a uniform key and each fixed payload the ciphertext is uniform.
Given the payload and ciphertext, the posterior probability that a
different ciphertext passes verification is at most
\begin{equation}\label{eq:beta}
 \beta=(2n+1)2^{-m},
\end{equation}
provided its choice is conditionally independent of the posterior
key given those data.
\end{lemma}

\begin{proof}
Fixing \(\msg,C\) fixes \(R\). After choosing \(u,v,j,h,\shift\)
freely, the equations force \(\pad,\base\) and then every \(c_i\).
Thus the same \(2^{6m}\) equally likely key choices remain at every
\(C\), with the free fields uniform and independent.
If \(R,W\) are unchanged, any change of tags fails. Otherwise the
difference of the two tag polynomials is nonzero. At most \(2n\)
values of \(j\) are roots, and elsewhere \(h\) makes the difference
of base tags uniform. This proves \eqref{eq:beta} for each fixed
alternative. Conditional independence permits averaging over the choice.
\end{proof}

Section~\ref{sec:spare} applies this bound only after substituting
an independent key. Then, given the payload and ciphertext, the
returned alternative carries no further information about that key.

\subsection{Mixing over the nonce}\label{sec:incidence}

For a fixed payload, let \((\mathcal A f)(J)\) average \(f(C)\) over the nonce
in \eqref{eq:base}--\eqref{eq:extra} at key \(J\). All expectations
in the following bound use uniform probability.

\begin{lemma}\label{lem:incidence}
For a Hilbert-space-valued function \(f\) of the ciphertext,
\begin{equation}\label{eq:mix}
 \E_J\norm{\mathcal A f(J)-\E_C f(C)}^2
 \le \lambda_{\rm mix}^2\E_C\norm{f(C)}^2,\qquad \lambda_{\rm mix}^2=2^{-m/3}.
\end{equation}
\end{lemma}

\begin{proof}
We expand successively in binary characters of the extra tags,
the base tag and the masked word. At each stage independent masks
separate distinct frequencies in the squared norm. In the first
expansion, for example, writing \(\mathbf t=(t_i)_i\),
\[
 f(x,\mathbf t)=\sum_\omega f_\omega(x)(-1)^{\omega\cdot\mathbf t},
 \qquad \sum_\omega\E_x\norm{f_\omega(x)}^2=\E_C\norm{f(C)}^2 .
\]
Averaging the \(c_i\) kills every cross term between different
\(\omega\)'s. We estimate each frequency using two independent
nonces at the \emph{same} key.

\paragraph{A nonzero extra-tag frequency.}
Via the nondegenerate trace pairing, extend the characters on
truncated outputs to full field characters with coefficients \(d_i\),
some \(d_i\ne0\). For distinct nonces the two base ciphertexts
\(x,y\) are distinct and fixed once the base key and nonces are fixed.
In particular neither depends on the shift. Averaging the product of
characters over \(A_1\) makes it zero unless
\[
 \sum_i d_i B_1^i(P_x+P_y)(l_i+AB^i)=0.
\]
Choose \(i\) with \(d_i\ne0\). Except when \(B=0\) or a root of
\(P_x+P_y\) is hit, the coefficient of \(B_1^i\) is nonzero. Indeed
for \(B\ne0\) the point \(l_i+AB^i\) is uniform as \(A\) varies.
The exceptional probability is at most \((1+2n)2^{-m/2}\).
Outside this exception the polynomial in \(B_1\) is nonzero because
the powers are distinct. The root bound adds at most \(D2^{-m/2}\).
The remaining phase, independent of \(A_1\), has modulus one.
Thus the absolute off-diagonal contribution is bounded by
\[
 (1+2n+D)2^{-m/2}\E_x\norm{f_\omega(x)}^2 .
\]
Here Cauchy--Schwarz uses the two uniform base marginals when
averaged over distinct nonces and the base key. The base ciphertexts
need not be independent. Equal nonces contribute
\(2^{-m}\E_x\norm{f_\omega(x)}^2\).

\paragraph{The base tag.}
For zero extra frequency expand \(f_0\) in the base tag characters.
The mask \(\base\) gives orthogonality. For each nonzero frequency,
averaging over \(h\) kills the term for distinct nonces unless the
difference polynomial vanishes at \(j\), as in Lemma~\ref{lem:posterior}.
This gives \(2n\,2^{-m}\) times the corresponding mean square off the
diagonal, and \(2^{-m}\) times that mean square on the diagonal.

\paragraph{The masked word.}
For zero frequency in both tag expansions, orthogonality in \(\pad\)
separates the characters of \(W\). Extending a nonzero word frequency
by zeros in padded positions, the phase due to \(G(R)\) has the form
\[
 (-1)^{\Tr(Ru\sum_i e_i v^i)}
\]
with coefficients \(e_i\) not all zero. Outside at most \(2n\)
exceptional \(v\)'s the frequency of \(R\) is uniform as \(u\) varies.
For any coefficient function \(g(R)\), Parseval gives
\[
 \E_a\norm{\E_R g(R)(-1)^{\Tr(aR)}}^2=2^{-m}\E_R\norm{g(R)}^2 .
\]
At the exceptional points use the full mean square. This gives
the factor \((1+2n)2^{-m}\) for a nonzero word frequency.
The all-zero frequency averages over \(R\) to exactly \(\E_C f(C)\).

Each nonconstant contribution has factor at most \(2^{-m/3}\)
eventually, by \eqref{eq:rows} and \(\log n=O_{T,\xi}(\log P)\).
Orthogonality and Parseval now prove \eqref{eq:mix}.
\end{proof}

\paragraph{Two consequences of mixing.}
For the operator moment let \((Q_C)_C\) be a POVM with
\(Q_C\le K_0I/N_C\), and set
\[
 H_J=D_C\sum_{C:\Open(J,C)=\msg} Q_C .
\]
The fiber contains exactly the \(2^m\) nonce outputs, so uniformity
and Lemma~\ref{lem:incidence} give
\begin{equation}\label{eq:moment}
 \E_J H_J=I,\qquad \E_J(H_J-I)^2\le\lambda_{\rm mix}^2 K_0 I .
\end{equation}
Indeed apply \eqref{eq:mix} to \(f(C)=N_C Q_C e\) on each unit
vector \(e\). Its mean is \(e\), its nonce average is \(H_Je\),
and \(N_C\sum_C Q_C^2\le K_0 I\). This argument preserves the
order of matrix products.

For the centered bilinear estimate, set \(w_K(C)=D_C\ind_{\{\Open(K,C)=\msg\}}\)
with \(D_C=N_C/2^m\). At each fixed \(y\), suppose \(K=K(X,y)\) has density
at most \(2^s\) relative to uniform. For arbitrary Hilbert vectors \(a_X,b_C\),
\begin{equation}\label{eq:factor}
 \left|\E_X\E_C(w_K(C)-1)\ip{a_X}{b_C}\right|
 \le 2^{s/2}\lambda_{\rm mix}
 \left(\E_X\norm{a_X}^2\,\E_C\norm{b_C}^2\right)^{1/2}.
\end{equation}
Cauchy--Schwarz in \(X\) reduces this to the second moment of the
centered nonce average of \(b_C\), bounded by \(2^s\) times
\eqref{eq:mix} by the density hypothesis. Proposition~\ref{prop:inner}
will supply this hypothesis even for a seed depending on \(X\).

\section{A key protected against reports on several changes}\label{sec:inner}

Let \(X,Y\) be independent uniform strings of lengths \(n_X,d\).
The local instruments on these inputs return lists
\(X'=(X'_j)_{j=1}^T\), \(Y'=(Y'_j)_{j=1}^T\) of strings of the
respective lengths. Keep the entire right workspace \(E_0\).
Let \(F\) consist of the two local equality bits at each position.
Call \(j\) changed if \((X'_j,Y'_j)\ne(X,Y)\). Write \(K=\codekey(X,Y)\)
and let \(\mathbf J\) collect \(\codekey(X'_j,Y'_j)\) in order at changed
positions only. Thus unchanged positions contribute no copy of \(K\).

\begin{proposition}[One report on the tuple]\label{prop:inner}
The map below produces a \(k\)-bit key. For every deterministic
\(f(F,\mathbf J)\) of length \(Q=(T-1)k+\lfloor\xi n\rfloor\), writing
\(B=(Y,Y',E_0)\), we have
\begin{equation}\label{eq:inner}
 \Delta\bigl(\rho_{K F f(F,\mathbf J) B},U_k\otimes\rho_{F f(F,\mathbf J) B}\bigr)
 \le\ein=2^{-P^3}.
\end{equation}
For every fixed \(y\) and \(k_0\),
\begin{equation}\label{eq:density}
 \Pr_X[\codekey(X,y)=k_0]\le 2^{s-k}.
\end{equation}
The map has the form \(\Lin(X,S)\), where a deterministic two-party
protocol of \(o(m)\) bits computes all returned seeds \(S'\) for the
list. Here \(s\) is the seed length below.
\end{proposition}

The communication is used solely in the proof. In particular,
\eqref{eq:inner} can be used with a different single report for each
test. It gives no guarantee for the simultaneous release of the reports.

\subsection{Seeded maps}\label{sec:seeded}

We use the weak design and overlap tables of De et al.~\cite[Proposition~4.4
and Theorem~4.6]{DPVR} and the linear maps of~\cite[\S~4.1]{PW}.
The following choices specify the three uses of the same construction.
Write \(A_*\) for the input length bound, \(j_*\) for the output cap and
\(\Phi\) for the last map. The disclosure is made once per test.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Calls & Input lengths & \(A_*,j_*,g\) & Disclosure & \(\Phi\)\\
\midrule
Fixed \(T\) & \(Tn,d\) & \(Tn,n,N\) & \(f(F,\mathbf J)\) in \eqref{eq:inner} & \(\Lin\)\\
Growing \(T\) & \(Tn,d\) & \(Tn,n,130\) & All \(T\) key slots & \(\Lin\)\\
Prescribed \(L\) & \(N_0,N_0\) & \(N_0,H_0,4\) & \(L\) slots and left report & \(\Ext_b\)\\
\bottomrule
\end{tabular*}
\end{center}
For fixed \(T\) put \(p=P^4,\ t=p^4,\ s=p^9,\ \rowlen=(T+3)s\).
Sections~\ref{sec:growing} and~\ref{sec:short} reset these lengths.

For \(j\le j_*\), the map \(\Ext_j\) takes an \(s\)-bit seed. Each bit
uses \(2t\) positions as two elements \(a,u\) of the field of binary
\emph{degree} \(t\), returning \(\Tr(uP_w(a))\). The root bound and
trace balance give collision excess at most \(A_*2^{-t}\).
For the position sets use fresh square grids over the field of
\emph{order} \(2t\). Assume \(g<2t,\ (2t)^{g+1}\ge j_*\). With \(R\)
sets still needed take the first \(\lceil R/2^g\rceil\) graphs of
polynomials of degree at most \(g\) in coefficient order, reading each
in evaluation-point order. Different graphs meet at most \(g\) times.
Earlier grids are disjoint, so each set \(S_i\) in this batch satisfies
\[
 \sum_{v<i}2^{|S_i\cap S_v|}
 \le j-R+2^g(\lceil R/2^g\rceil-1)<j .
\]
The remainder at least halves every \(2^g\) batches. It suffices that
\(4t^2\,2^g(1+\lceil\log j_*\rceil)\le s\). Ignore spare positions.
We record the entropy cost of classical information. If a refinement
of a cq state appends \(q\) classical bits to the conditioning register,
each new block is bounded by its unsplit block. Appending a uniform
\(q\)-bit register to the dominating density matrix therefore costs
at most \(q\) bits of conditional min-entropy.

\begin{lemma}[Seeded extraction]\label{lem:seeded}
With an independent uniform seed and conditional min-entropy
at least \(j+t\) against \(B\), the trace distance of \(\Ext_j\)
from uniform given \(B\) and the seed is at most
\(j_*\sqrt{2(A_*+1)2^{-t}}\). We require this to be at most
\(2^{-t/3}\), equivalently \(3\log(2(A_*+1)j_*^2)\le t\).
\end{lemma}

\begin{proof}
Replace the output bits by uniform in reverse order. At step \(i\)
fix the seed outside \(S_i\). Supply the truth table of each earlier
bit as a function of the seed on its intersection with \(S_i\).
These tables depend only on the input and the fixed outside positions.
Their total length is less than \(j\), and they are independent of
the fresh inside seed. Thus at least \(t\) bits of min-entropy remain.
The earlier output bits can be recovered from the tables and the seed.
Equation~\eqref{eq:collision} with \(h=t\) and one output bit costs
at most \(\sqrt{2(A_*+1)2^{-t}}\) including the inside seed.
Sum over the \(j\) steps and average the fixed positions.
\end{proof}

At fixed \(T\), \((2t)^{N+1}\ge n_X\), \(g<2t\) eventually and
\(O(2^N(1+\log n)t^2)=o(s)\). The error test follows from
\(\log n=O_{T,\xi}(\log P)\). For fixed seed these maps are binary linear.
For \(\Phi=\Lin\) on \(n_X\) bits, replace any deficient matrix of
\(\Ext_k\) by the first \(k\) coordinate rows. On a uniform input a
deficient map has distance at least \(1/2\) from uniform. For \(k+t\le n_X\)
the fraction of deficient seeds
is at most \(2\cdot2^{-t/3}\) by Lemma~\ref{lem:seeded}. Thus \(\Lin\)
still has error at most \(3\cdot2^{-t/3}\) under the same entropy
hypothesis. Every map is now onto. Even if \(S=S(X,y)\) depends
on \(X\), the union of all \(2^s\) preimages of a specified \(k_0\)
has size at most \(2^s 2^{n_X-k}\). This proves \eqref{eq:density}
for a final key of the form \(\Lin(X,S)\).

\subsection{Transferring a seed between laboratories}\label{sec:transfer}

We give the alternating extraction estimate of~\cite[Lemmas~1--2]{BJK}
in the purification formulation of~\cite[\S~4.2]{PW}, including the
distance to the entropy witness. Assume the preceding grid and error
tests, \(t\ge32\), and \(k+t\le n_X\) when using \(\Lin\).

For normalized states let \(\dpur\) be the minimum Euclidean
distance of unit purifications in a common enlarged space.
Choose a minimizing pair for the two possibly different marginals
first. If a purification has already been prescribed, match its Schmidt
vectors with those of the chosen purification of that
\emph{same marginal}, enlarging the purifying register as needed.
Apply the resulting isometry to the other member of the minimizing
pair as well. This yields the prescribed first purification without
changing the distance. It also proves the triangle inequality by
aligning the middle state, and gives the extension property by
purifying the prescribed extension and then discarding extra registers. Isometric
dilations give contraction under channels. We use
\[
 \Delta\le\dpur\le\sqrt{2\Delta}.
\]
The first bound follows from the pure-state trace distance. For
the second, take positive square roots \(A,B\) of the two states.
Testing \(A^2-B^2\) with \(\operatorname{sign}(A-B)\) gives
\[
 \norm{A^2-B^2}_1\ge \tr\bigl(|A-B|(A+B)\bigr)
                    \ge\tr\bigl((A-B)^2\bigr).
\]
The last inequality follows on the diagonal in an eigenbasis of
\(A-B\). Vectorizing \(A,B\) supplies the two purifications. When
extending a classical marginal we may dephase classical labels
whenever this preserves the required marginals.

For a classical label \(Z\) held on one side, write \(e(Z\mid B)\)
for \(\dpur\) from \(U_{|Z|}\otimes\rho_B\) on its marginal with
the other side \(B\), where \(|Z|\) denotes bit length.
In a pure implementation we retain redundant local copies of labels
and send copies coherently in the computational basis. The receiving
marginal is classical on such a copy because the sender retains a
duplicate. The block bound above charges at most \(q\) bits of
min-entropy to a \(q\)-bit transmission from the input holder.
Operations on the conditioning side, including sending a register
away, cannot reduce this min-entropy. Local operations preserving a
label on its own side do not alter its marginal with the opposite
side. Fixing a transcript of probability \(a\) copied on both sides
costs at most \(\log(1/a)\) additionally, by restricting to its block
on the conditioning side and normalizing.

\begin{lemma}[Coherent seed transfer]\label{lem:transfer}
Just before transmission let \(\lvert\psi\rangle_{A_0 S B_0}\) be
pure, with marginals denoted by \(\rho\). Alice holds the outgoing
\(s\)-bit seed copy \(S\) and retains \(A_0\), including a duplicate
of \(S\). Bob's entire laboratory \(B_0\) contains the input word
\(W\) and a duplicate. Suppose
\[
 \dpur(\rho_{S B_0},U_s\otimes\rho_{B_0})\le u,\qquad
 \dpur(\rho_{W A_0 S},\omega_{W A_0 S})\le v
\]
for a cq state \(\omega\) with \(\hmin(W\mid A_0 S)_\omega\ge j+t\).
Alice sends \(S\). Bob computes \(D=\Ext_j(W,S)\) coherently into
a fresh register, keeping \(W,S\). Then
\begin{equation}\label{eq:transfer}
 e(D\mid A_0)\le 2u+2v+\ec,\qquad \ec=2^{-t/8}.
\end{equation}
The same bound holds with the roles interchanged and for \(\Lin\)
in its final use.
\end{lemma}

\begin{proof}
The retained duplicates make \(S B_0\) classical on \(S\) and
\(W A_0 S\) classical on \(W\). Copying the seed locally is an
isometry on Alice's laboratory, so the entropy hypothesis concerns
her full laboratory before sending. Rename the whole old purifying
space \(A_0 S\) of \(B_0\) as \(\widetilde A\). A purification of
\(U_s\otimes\rho_{B_0}\) is
\[
 \left(2^{-s/2}\sum_{z\in\bits^s}
      \lvert z\rangle_S\lvert z\rangle_{\widehat S}\right)
      \otimes\lvert\psi\rangle_{\widetilde A B_0}.
\]
Thus \(W\widetilde A\) has exactly the old \(W A_0 S\) marginal,
independent of the fresh seed pair. Isometries from \(A_0\) and
\(\widehat S\widetilde A\) into a common space align the two
purifications within \(u\). Both commute with Bob's computation on
\(S B_0\).

In the comparison purification, tracing out Bob's retained \(W,S\)
and remaining work leaves the strong seeded extraction experiment
on \(D,\widehat S,\widetilde A\), with the seed exposed through
\(\widehat S\). Replacing the old cq marginal by \(\omega\) costs
\(v\) on the output and \(v\) on its uniform product comparison.
Lemma~\ref{lem:seeded}, allowing for rank repair, costs at most
\(\sqrt{6\cdot2^{-t/3}}\le\ec\) in \(\dpur\) for \(t\ge32\). Returning
through the alignment costs at most \(u\) on each of these two
marginals, proving \eqref{eq:transfer}.
\end{proof}

\paragraph{Smoothing without a return message.}
If initially \(e(Z\mid\bob)\le u\) and Alice sends at most \(q'\) bits
with no intervening return, then the new marginal is within \(u\)
of one with \(\hmin(Z\mid\bob)\ge |Z|-q'\). Defer Bob's local work,
extend the original uniform comparison to the messages, and
dephase the copied labels. The extension keeps the uniform marginal
before the messages. The block bound applies, and redoing Bob's
local work preserves the distance.

\subsection{The key recursion}\label{sec:keymap}
Following~\cite[Algorithms~1--3]{BBJ} and~\cite[\S\S~4.3--4.4]{PW},
we separate one advice string from a list. Unlike the simultaneous
setting of~\cite[Theorem~5, Definitions~22--23]{BJK}, the changed side
need not be fixed. Use both equality bits. In the common construction
\(T\) counts list slots, \(n_X,d\) are the two input lengths and
\(k\) is the final output length. Take \(p,t\) powers of two with
\(p\le s,\ t\le s,\ \rowlen=(T+3)s\), and require
\(\max(n_X,d,\rowlen)\le A_*\), \(\max(k,\rowlen)\le j_*\).
Let \(\pref_i\) keep the first \(i\) bits. In the field of \(p\)-bit
words form
\[
 x_0=\pref_p X,\qquad y_0=\pref_p Y,\qquad a_0=x_0+y_0,\qquad
 G=(x_0,y_0,P_X(a_0),P_Y(a_0)).
\]
Choose the least power of two \(q>4Tp\). Over \(\F_q\), list
\(g_i=\ind_{\{P_G(u)=v\}}\) for \((u,v)\in\F_q^2\) in lexicographic
order, with \(1\le i\le D_g=q^2\). For any list of at most \(T\)
advice strings different from \(G\), one coordinate has honest bit
one and all their bits zero. Each distinct difference polynomial has
at most \(4p\) roots. Choose \(u\) outside their union and \(v=P_G(u)\).
Repeated strings do not change the argument.

Compute the following rows of length \(\rowlen\) and intermediate words of
length \(s\). Here \(C_i\) is internal to the recursion.
\begin{equation}\label{eq:key}
\begin{aligned}
 Z_0&=\Ext_{\rowlen}(X,\pref_sY),\\
 A_i&=\Ext_s(Y,\pref_sZ_{i-1}),&
 C_i&=\Ext_s(Z_{i-1},A_i),\\
 W_i&=\begin{cases}
 A_i & g_i=0,\\
 \Ext_s(Y,C_i)&g_i=1,
 \end{cases}&
 Z_i&=\Ext_{\rowlen}(X,W_i),\\
 S&=\Ext_s(Y,\pref_s Z_{D_g}),&
 \codekey(X,Y)&=\Phi(X,S).
\end{aligned}
\end{equation}
To compute all returned seeds deterministically, run every pair in
parallel, even identical ones. Exchange flags, advice and extractor
arguments through delivery of the seeds, using at most eight row
lengths per pair per step.

\subsection{Order of transmissions}\label{sec:rounds}
Put \(q_0=2T+4p(T+1)\) and
\(C_*=2q_0+p+8(D_g+2)(T+1)\rowlen\).
\begin{lemma}[One disclosure before the final seed]\label{lem:schedule}
In the list experiment of Proposition~\ref{prop:inner} allow a
classical label \(A\) of the left instrument and an inert reference
on the right. With the preceding parameters assume \(q_0+p+1\le t/12\) and
\[
 \min(n_X,d)\ge C_*+\rowlen+t,\qquad n_X\ge C_*+Q+k+t .
\]
For any disclosure length \(Q\) meeting this condition and either
\(\Phi=\Lin\) or \(\Phi=\Ext_k\), the distance in \eqref{eq:inner} with
any one \(Q\)-bit report \(f(F,\mathbf J,A)\) in place of \(f(F,\mathbf J)\) is at most
\[
 T(n_X+d)2^{-p}+2^{-p}+7\cdot40^{D_g}2^{-t/8}.
\]
\end{lemma}
\begin{proof}
Purify the joint initial state independently of \(X,Y\), use coherent inputs
and dilate the instruments, retaining local copies of all classical
inputs and outputs including \(A\). Transmit fresh copies only.
They are fixed within each final classical block, so dephasing and
discarding unused registers restores the full right workspace.

\paragraph{The initial exchange.}
Exchange the flags, prefixes and hashes of the original and the \(T\)
returned pairs in \(q_0\) bits. Equal advice on a change requires
unchanged prefixes. If \(X'_j\ne X\), the nonzero difference
polynomial must vanish at \(a_0\). Before imposing consistency on the
opposite side, \(a_0\) is uniform given \(X,X'_j\), by no-signalling
and uniformity of \(Y\). The symmetric argument applies to \(Y'_j\).
The total probability of a changed advice collision is therefore
at most \(T(n_X+d)2^{-p}\). Discard also transcripts of probability
below \(2^{-q_0-p}\), of total mass at most \(2^{-p}\).

Fix a remaining transcript and normalize. This fixes the changed
positions and all the advice bits. Omit unchanged computations.
Bob sends \(\pref_s Y\) and the prefixes of the changed \(Y'_j\).
Alice computes the initial rows. We claim \(e(Z_0\mid\bob)\le\ec\).
To justify this first use of a seed, observe that the fixed transcript
is the conjunction of two local consistency tests, because each incoming
value in them is fixed. Perform Alice's operation and send its consistency
bit to the as yet unprocessed Bob. Initially Bob has no information
about \(X\), so at least \(n_X-1\) bits of conditional min-entropy
remain. Apply Lemma~\ref{lem:seeded} with an independent uniform
\(\pref_sY\), including that seed on Bob's side.
Bob can complete \(Y\) coherently, execute his instrument, check his
consistency and copy the primed prefixes. Tracing out Alice dephases
those prefixes and the seed at Bob through the copies she holds.
These are exactly the conditioning registers of the claimed marginal.
Filtering on the two bits ignores \(Z_0\), hence has the same mass
on the actual state and its product comparison. After normalization
the trace distance is at most \(2^{q_0+p-t/3}\).
Since \(q_0+p+1\le t/12\) by hypothesis, the purification distance is
at most \(\ec\). No part of Bob's private workspace was dropped.

\paragraph{Separation.}
If there are changes, fix one coordinate separating all of them from
the honest advice. Before it we need freshness of the honest row against
Bob. From separation onwards we require this freshness even when Bob
has copies of all changed rows. To check the order of transmissions,
write \(Z=Z_{i-1}\) and \(u=e(Z\mid\bob)\).
Alice sends \(\pref_s Z\), and Bob forms \(A_i\) with error at most
\(2u+\ec\) against Alice by Lemma~\ref{lem:transfer}.
At separation Alice next sends all old changed prefixes. Before
Bob sends \(A_i\) he has received at most \((T+1)s\) bits in this
step. Thus \(Z\) has conditional min-entropy at least
\(\rowlen-(T+1)s=2s\ge s+t\) against Bob within distance \(u\).
For bit one, Bob sends \(A_i\), giving Alice \(C_i\) with error
at most \(6u+3\ec\). Alice sends \(C_i\), giving Bob \(W_i\)
with error at most \(12u+7\ec\) against Alice. For bit zero he
uses \(A_i\) directly. Additional sends away from the conditioning
party preserve the indicated comparison by data processing.

\begin{enumerate}
\item At every \(i\) before separation (all \(1\le i\le D_g\)
for the empty list), Alice sends the old changed rows after \(W_i\)
is formed. Bob computes the changed \(W'_i\), sends \(W_i\) first and
waits until Alice has formed \(Z_i\) before sending \(W'_i\) for her
new changed rows.
\item At separation all changed bits are zero, so the old prefixes
suffice for Bob to compute the changed \(W'_i\). He sends them after
\(C_i\) is formed and before receiving it. Alice computes all new
changed rows. After \(W_i\) is formed she sends these rows to Bob
before receiving \(W_i\).
\item After separation Bob has the old changed rows. He sends their
\(W'_i\) at the start of the step. Alice sends all new changed rows
after \(W_i\) is formed and before receiving it.
\end{enumerate}
In each case the transfer of \(W_i\) to form \(Z_i\) gives error
at most \(24u+15\ec\). In the last two cases the changed rows are
already included in Bob's registers when this estimate is applied.
Thus \(u_i=e(Z_i\mid\bob)\) satisfies \(u_i\le40^i\ec\) by induction.

\paragraph{The last extraction.}
Bob sends all changed final seeds, then receives the honest last
prefix and computes \(S\). Alice can now compute every changed key.
She sends \(f(F,\mathbf J,A)\) \emph{before} receiving \(S\). This send
preserves the bound for \(S\) against her by contraction. The two
transfers give \(4u_{D_g}+3\ec\le7\cdot40^{D_g}\ec\) for the last key.

The exchange and its conditioning cost at most \(2q_0+p\) bits.
Eight \(\rowlen\)-bit words per pair per step cover the prefixes,
rows and seeds in all three orders, including the two endpoint steps.
Thus \(C_*\) covers the losses for either input before the report,
leaving \(\rowlen+t\) for each short extraction. Only \(X\) pays
another \(Q\), leaving \(k+t\). The separate row bound above applies
to \(C_i\). Average the transcript comparisons, charging the discarded
mass once, and use \(\Delta\le\dpur\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:inner}]
Take \(\Phi=\Lin\) for \eqref{eq:density}. Here \(D_g=O_T(p^2)\),
so \(C_*=O_T(p+p^2s)=o(d)=o(m)\), including the seed protocol, and
\(q_0+p+1\le t/12\) eventually. The final surplus is
\[
 n_X-Q-k=T(n-k)-\lfloor\xi n\rfloor\ge (2T-1)\xi n-o(n).
\]
Hence Lemma~\ref{lem:schedule} with constant \(A\) gives
\begin{equation}\label{eq:recurrence}
 T(n_X+d)2^{-p}+2^{-p}+7\cdot40^{D_g}2^{-t/8}\le 2^{-P^3},
\end{equation}
since \(D_g=O_T(P^8)\), \(t=P^{16}\) and \(\log n=O_{T,\xi}(\log P)\).
\end{proof}

\section{The code and the joint history}\label{sec:simulation}
\subsection{Algorithms and correctness}
Draw independent uniform \(X,Y,R\) of lengths \(Tn,d,m\). Parse
\(\codekey(X,Y)\) as \(w,\shift,(c_i)_i\) in the order of
Section~\ref{sec:outer}. Compute \(x,C\) by
\eqref{eq:base} and \eqref{eq:extra} and return
\[
                X,\qquad Y\concat C\concat 0^{n-d-\ell_C}.
\]
Reject nonzero padding, recompute the key from \(X,Y\) and apply
\(\Open\) to \(C\). All honest pairs satisfy every equation and
recover the payload exactly. By \eqref{eq:rows}, \(k=\ell+o(n)\) and
\(d+\ell_C=\ell+o(n)<n\) eventually. The lists, field operations,
graph enumeration and rank tests take uniform polynomial time for
fixed \(T,\xi\). Use direct storage at the finitely many smaller
lengths failing the size checks.

\subsection{One law before stopping}\label{sec:history}
Give the continuation signal at every step, specifying arbitrary local
maps even on unreachable branches. For fixed input and a pair of
private histories through step \(j\), let \(A_i,B_i\) denote their
completely positive outcome maps, with memory included. The prefix
probability is
\[
 \tr\left[\bigl((A_j\circ\cdots\circ A_1)\otimes
                (B_j\circ\cdots\circ B_1)\bigr)(\omega)\right].
\]
Summing later outcomes preserves this trace. In the stopped experiment
the same unnormalized substate is multiplied by the indicator that
all earlier steps permit continuation, by induction on the steps.
Thus stopping this one history has exactly the adaptive law, even
when the remaining entanglement depends on private outcomes.

Write the right history as \(Y'\) and \(o\), where \(o\) contains all
ciphertexts \(o_j=(x'_j,t'_j)\) and the flag for invalid padding at
each step. The \emph{header} in Part~I means the pair \((X,Y)\).
The comparison law draws independent uniform \(X,Y,C\), pads with
zeros and runs both history instruments once. On valid padding it
uses the rule
\begin{itemize}
\item for an unchanged header, give \(\same\) if \(o_j=C\), and
\(\bot\) otherwise,
\item for a changed header, give \(\Open(\codekey(X'_j,Y'_j),o_j)\).
\end{itemize}
Invalid padding always gives \(\bot\). Apply the specified stopping
rule. This law depends on the strategy alone.

\begin{claim}[Accepted prefixes]\label{cl:prefix}
For every payload, \(1\le h\le T\) and joint predicate on the first
\(h\) marked outputs, the probability that all \(h\) calls succeed
and the predicate holds differs between the real and comparison
histories before stopping by at most
\begin{equation}\label{eq:prefix}
                       \delta=2^{-\Omega(P)} .
\end{equation}
\end{claim}
Up to \(T-1\) changes, one report holds all required changed keys
(Section~\ref{sec:spare}). The remaining case is
\begin{equation}\label{eq:hard}
      h=T,\qquad \text{all headers changed and all positions accepted}.
\end{equation}
Section~\ref{sec:signed} bounds a signed difference on base ciphertexts.
Section~\ref{sec:split} separates the remaining amplitudes by coordinate.
Section~\ref{sec:compare} recovers the tuple on one projection and bounds
its complement, returning to the same law of Section~\ref{sec:history}.
All comparisons use the mass of the event, without conditioning on success.

\subsection{Choosing the seed list before the ciphertext}
We develop the factorization of~\cite[Lemmas~11, 13--14]{Boddu}
and~\cite[\S~5.2]{PW} with one seed list and one joint continuation.
For analysis, mix the right history channel with probability
\(\zeta=2^{-Td}\) with uniform \(Y'\) and fixed valid-format remaining
fields. Removing this mixture will cost at most \(\zeta\) per law.
For given \(y,C\) write the mixed right POVM as
\(B^{y,C}_{y',o}\). Define
\[
 G^y_{y'}=\E_C\sum_o B^{y,C}_{y',o}\ge2^{-2Td}I,\qquad
 R^{y,y'}_{C,o}=\frac1{N_C}(G^y_{y'})^{-1/2}B^{y,C}_{y',o}(G^y_{y'})^{-1/2}.
\]
Bob first uses the instrument \(\sqrt{G^y_{y'}}\), independent of
\(C\). The continuation \(R\) sums to \(I\) in every \(y,y'\) block.
Sandwiching by the first operator recovers \(B^{y,C}_{y',o}/N_C\)
even jointly with arbitrary left outcomes. Moreover
\[
                 \sum_o R_{C,o}\le D_0 I/N_C,\qquad D_0=2^{2Td}.
\]
The whole left instrument and this first right operation are eligible
for \eqref{eq:inner}, with \(B\) the right system including \(y,y'\)
at this intermediate time.

The comparison uses \(R\) directly. For message \(\msg\) the real
experiment weights each \(C\) by the scaled fiber indicator \(w_K(C)\)
from Section~\ref{sec:incidence}.
Indeed, at fixed \(X,y\) with left list effect \(A_l^X\), the
joint mass of \(l,y',C,o\) is
\[
 \frac{w_K(C)}{N_C}\tr\bigl[(A_l^X\otimes B^{y,C}_{y',o})\omega\bigr].
\]
The prefactor is precisely the nonce probability for this ciphertext.
Both complete laws have mass one. Under an \emph{independent} uniform
key, \(\E_K w_K(C)=1\) for every \(C\) by Lemma~\ref{lem:posterior}.
To use this fact we first have to prevent the weights, which can be
exponentially large, from multiplying the error in \eqref{eq:inner}.

\subsection{Normalization and unchanged inputs}\label{sec:normalization}

Following the positive scaling in~\cite[Lemmas~15--16, Theorem~17
and Lemma~18]{Boddu} and the deficit argument in~\cite[\S\S~3.2, 5.3]{PW},
we use \eqref{eq:moment} with an explicit mass defect \(e\) for the
all-changed substate.
Consider any second POVM with \(C\)-marginals \(Q_C\le K_0 I/N_C\),
possibly including a dummy outcome. Keep the classical \(y,y'\) blocks
and let \(H_K=\sum_C w_K(C)Q_C\), as in \eqref{eq:moment}. For a
state with classical key \(K\), expressions involving \(H_K\) act
blockwise in \(K\).

\begin{lemma}\label{lem:normalize}
Let \(\mu\) be a substate of mass at most one with
\(\norm{\mu_{KB}-U_k\otimes\mu_B}_1\le 2\ein\).
If \(\abs{\tr\mu(H_K-I)}\le e\), then
\begin{equation}\label{eq:norm}
 \tr\mu(\sqrt{H_K}-I)^2\le e+4\ein+2\lambda_{\rm mix}\sqrt{K_0}.
\end{equation}
For small right side, using normalized weighted effects on the
original state costs at most three times the square root of this
bound on any event. This normalization statement allows additional
classical spectator labels in \(\mu\).
\end{lemma}

\begin{proof}
The deficit \((I-H_K)_+\) is a positive contraction, so comparison
with the independent uniform key, followed by Cauchy--Schwarz and
\eqref{eq:moment}, gives
\[
 \tr\mu(I-H_K)_+\le 2\ein+\lambda_{\rm mix}\sqrt{K_0}.
\]
The scalar inequality \((\sqrt x-1)^2\le |x-1|\) and
\(|H_K-I|=H_K-I+2(I-H_K)_+\) prove \eqref{eq:norm}.

For every weighted effect \(M_*\) use \(H_K^{-1/2}M_*H_K^{-1/2}\)
on the support of \(H_K\) and assign a dummy outcome on
the kernel. Each \(M_*\) vanishes on the kernel since \(0\le M_*\le H_K\).
The original weighted probabilities are exactly these normalized
measurements on a purification transformed by \(\sqrt{H_K}\).
The difference from the original purification has squared norm
given by the left side of \eqref{eq:norm}. After a tested contraction
the difference of squared norms is at most this distance times the
sum of the norms, which is at most three for the stated errors.
Only \(K,B\) enter the total operator, so the same argument permits
the spectator labels.
\end{proof}

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Use of Lemma~\ref{lem:normalize} & Marginal factor & Mass defect \(e\)\\
\midrule
Full continuation (\S\ref{sec:spare}) & \(D_0\) & \(0\)\\
All changed, completed branches (\S\ref{sec:common}) & \(K_0\) & \(\le 2^{s/2}\lambda_{\rm mix} K_0\)\\
Independent key, either measurement & \(K_0\) or \(D_0\) & \(0\)\\
\bottomrule
\end{tabular*}
\end{center}
For an independent uniform key, \eqref{eq:moment} gives \(e=\ein=0\)
in the lemma even after label-controlled contractions independent
of \(K\). Thus undoing normalization costs at most
\(\eout(K_0)=3\sqrt{2\lambda_{\rm mix}\sqrt{K_0}}\) per unit mass, also for
inputs of combined mass at most one. This yields the weighted product
experiment for tests reading \(K\). For tests ignoring \(K\), averaging
\(\E_Kw_K(C)=1\) recovers the unweighted law exactly.

\subsection{When all required keys fit in the report}\label{sec:spare}
Boddu~\cite[\S~4.3]{Boddu} retains a recomputed key.
Here we can keep \(T-1\) such keys before resorting to spectral
recovery as in~\cite[\S\S~4--6]{PW}.
For the full continuation \(R\) we have \(e=0\) on the whole state.
Normalize, apply \eqref{eq:inner} for one report and undo normalization
on the independent-key state. A test reading \(K,F\), the report,
\(y,y',C,o\) after the normalized measurement is an effect on
\(K,F\), the report and \(B\). Its discrepancy between the two
weighted experiments is at most
\[
     3\sqrt{4\ein+2\lambda_{\rm mix}\sqrt{D_0}}+2\ein+\eout(D_0)
           =2^{-\Omega(P^3)} .
\]
Here \(\log D_0=o(m)\).

Use the constant report first. In the weighted product experiment,
given \(C\), the key has exactly the posterior of
Lemma~\ref{lem:posterior} even given \(F\) and all right outcomes.
Only the weight depends on the independent key. The chance that
some unchanged header accepts a different ciphertext is at most
\(T\beta\) there. The preceding comparison therefore permits using
the simulator rule on unchanged headers in the real test at cost
\(T\beta+2^{-\Omega(P^3)}\).

For \(h<T\) report every changed key through \(h\). For \(h=T\)
use this report on the flag event of some unchanged header and a
constant elsewhere. Given \(F\) the ordered and padded report costs
at most \((T-1)k\) bits. On these events the modified test ignores
\(K\), so the independent weights average to one. This proves
Claim~\ref{cl:prefix} outside \eqref{eq:hard}, up to removal of the mixtures.

\section{Concentration on tuples of base ciphertexts}\label{sec:signed}

In \eqref{eq:hard} write \(\mathbf J=(J_1,\ldots,J_T)\) for the changed keys,
\(x=(x'_1,\ldots,x'_T)\) for the tuple of returned base ciphertexts,
and \(H(\mathbf J,o)\) for the tested predicate, zero on any padding or
decryption failure. Grouping outcomes by \(x\) retains all their tags.

By \eqref{eq:density}, \eqref{eq:factor} applies at each fixed \(y\)
with \(K=\codekey(X,y)\).

In each \(y,y'\) block set
\[
 B_x=\sum_{C,o:\,\mathrm{base}(o)=x}R_{C,o},\quad
 P_x=\ind_{\{B_x>2^{-r}I\}},\quad Q_x=I-P_x,\quad
 V_{C,o}=Q_x R_{C,o} Q_x .
\]
Here an operator indicator is a spectral projector. Since
\(P_x\le 2^r B_x\), \(\sum_xP_x\le2^r I\). Each \(P_x\) commutes
with its own \(B_x\). Thus \(V\) has total at most \(I\) and each
tuple marginal at most \(2^{-r}I\). For fixed \(C\),
\[
 \sum_o V_{C,o}\le D_1 I/N_C,\qquad D_1=D_0(2+2^{r+1}),
\]
by \((I-P)A(I-P)\le2A+2PAP\) for positive \(A\), grouping the
second term by \(x\).

\begin{claim}[Signed comparison]\label{cl:signed}
For the test \(H\) in \eqref{eq:hard}, the absolute difference
between the weighted and unweighted contributions of \(R-V\) is at most
\begin{equation}\label{eq:signed}
            3\cdot 2^{q_L+s/2+r}D_0\lambda_{\rm mix}=2^{-\Omega(m)}.
\end{equation}
Here \(q_L=O_T(p^2s)=o(m)\) counts the protocol bits for flags
and returned seeds. Each leaf admits at most one passing tag tuple
for each left list and base tuple.
\end{claim}
\begin{proof}
Fix \(y,y'\) and a purifying vector \(\psi\) after the first right
operation, with \(\sum_{y'}\norm{\psi}^2=1\) at fixed \(y\).
Use the protocol of Section~\ref{sec:keymap}, including delivery of
the seeds to Alice. At a leaf, fixed incoming values leave separate
local predicates. Retain leaves with all headers changed. There
\(\mathbf J\) is a function of Alice's list.

For each \(o\), let \(A_o^X\) sum the left effects consistent
with the leaf and satisfying \(H(\mathbf J,o)=1\). Use zero for a failed
right predicate or invalid padding. At every \(x\),
\begin{equation}\label{eq:unique}
             \sum_{o:\,\mathrm{base}(o)=x}A_o^X\le I .
\end{equation}
For a given left list and base tuple the tags are forced at every
position by \eqref{eq:extra}, and only one padding pattern can pass.
This is why a joint predicate on the literals costs no alphabet factor.

Write \(U_{C,o}=N_C R_{C,o}\). The difference \(N_C(R_{C,o}-V_{C,o})\)
is \(P_xU_{C,o}+U_{C,o}P_x-P_xU_{C,o}P_x\).
For the first term in \eqref{eq:factor} use
\[
 a_X=\bigoplus_o(A_o^X\otimes P_x)\psi,\qquad
 b_C=\bigoplus_o(I\otimes U_{C,o})\psi .
\]
Their squared norms are bounded by \(2^r\norm{\psi}^2\) and
\(D_0^2\norm{\psi}^2\), respectively, by \eqref{eq:unique},
\(U^2\le D_0 U\) and \(\sum_o U_{C,o}\le D_0I\).
The second term is conjugate. For the third use \(U_{C,o}P_x\)
in the right vector. At fixed \(x\), the sum of
\(P_x U_{C,o}^2P_x\) is at most \(D_0^2P_x\), so the squared bound
gains at most \(2^r\). Sum the three bounds over at most \(2^{q_L}\)
leaves and over \(y'\), then average \(y\), to get \eqref{eq:signed}.
\end{proof}

\section{From a tuple bound to coordinate bounds}\label{sec:split}

A small marginal for an entire tuple need not make a given coordinate
small. We separate the alternatives in order, keeping the interference
between branches under control.

\begin{lemma}[Ordered amplitudes]\label{lem:ordered}
There are positive arrays \(V^1,\ldots,V^T\) whose totals sum to
the total of \(V\) and which satisfy the coordinate bound and
outcome-wise domination
\begin{align}
 \sum_{C,o:\,x'_j=u} V^j_{C,o}&\le 2^{-r_1} I
       &&(1\le j\le T),\label{eq:coordinate}\\
 V_{C,o}&\le T\sum_{j=1}^T V^j_{C,o}
       &&\text{for each outcome}.\label{eq:ordered}
\end{align}
\end{lemma}
\begin{proof}
Within a \(y,y'\) block start with \(E^0=V\). At step \(j\) put
\[
 M_{j,u}=\sum_{C,o:\,x'_j=u}E^{j-1}_{C,o},\qquad
 D_{j,u}=\ind_{\{M_{j,u}>2^{-r_1}I\}},\qquad L_{j,u}=I-D_{j,u}.
\]
For \(u=x'_j\), define
\[
 V^j_{C,o}=L_{j,u}E^{j-1}_{C,o}L_{j,u},\qquad
 E^j_{C,o}=D_{j,u}E^{j-1}_{C,o}D_{j,u}.
\]
After summing to \(M_{j,u}\) the projections commute with the
marginal. Hence the two totals sum to the old total, each array is
a sub-POVM, \(\sum_u D_{j,u}\le 2^{r_1}I\), and
\eqref{eq:coordinate} holds.

Write \(D_j=D_{j,x'_j}\). For the last coordinate the bound on
each original tuple gives
\[
 M_{T,u}\le 2^{-r}\sum_{x'_1,\ldots,x'_{T-1}}
 D_{T-1}\cdots D_1 D_1\cdots D_{T-1}
 \le 2^{-r+(T-1)r_1}I\le 2^{-r_1}I .
\]
Sum first over the innermost coordinate \(x'_1\), then \(x'_2\)
and so on. Each projection depends only on its own coordinate in
this block. For \(T=1\) the product is empty. The strict high
projection \(D_{T,u}\) therefore vanishes, so \(E^T=0\).

For a given outcome the amplitudes
\[
      A_j=\sqrt{V_{C,o}}D_1\cdots D_{j-1}(I-D_j)
\]
sum to \(\sqrt{V_{C,o}}\) by telescoping and have
\(A_j^* A_j=V^j_{C,o}\). Vector Cauchy--Schwarz proves
\eqref{eq:ordered}. The equality of totals does not require equality
at a single outcome.
\end{proof}

\subsection{A common normalization}\label{sec:common}
Make distinct branches for \(V\) and each \(V^j\), each scaled
by \(1/2\). Their combined total is that of \(V\). Assign the missing
effect to a dummy uniformly distributed in \(C\).
If the current marginal at fixed \(C\) is at most \(A I/N_C\),
the next \(E\) has bound \(2^{r_1}A I/N_C\), by first bounding
each \(u\)-sum before sandwiching and then summing \(D_{j,u}\).
The corresponding \(V^j\) has bound \((2+2^{r_1+1})A I/N_C\)
by the two-term inequality of Section~\ref{sec:signed}. Summing
the geometric majorant, including the scaling, permits
\[
 K_0=1+D_1(2+2^{r_1+1})^T,\qquad
 \log K_0\le r+Tr_1+o(m)\le 3r/2+o(m).
\]

Restrict the input substate to all headers changed. The empty
report in \eqref{eq:inner} permits this restriction since \(F\)
records the event. The absolute mass defect of the completed POVM
is at most \(2^{s/2}\lambda_{\rm mix} K_0\). Indeed at fixed \(y,y'\) the
left effect for all changes is a contraction depending on \(X\),
and the right total for each \(C\) times \(N_C\) has norm at most
\(K_0\). Apply \eqref{eq:factor} to these operators on the two
sides of \(\psi\) and sum as in Section~\ref{sec:signed}.
Lemma~\ref{lem:normalize} now costs \(2^{-\Omega(P^3)}\) on the
actual input. Write \(\eout=\eout(K_0)=2^{-\Omega(m)}\).

\paragraph{Common congruence.}
For all branches \(A=V,V^1,\ldots,V^T\), use the same map
\(M\mapsto H_K^{-1/2} M H_K^{-1/2}\) on the support of the completed
weighted total. Put the kernel in the dummy. Write \(N^A_{K,o}\)
for these normalized weighted effects summed over \(C\), retaining
the factor \(1/2\), and \(B^A_o\) for their unweighted counterparts.
Common nonnegative weights, congruence and summation preserve
\eqref{eq:ordered}. Only the unweighted effects inherit
\eqref{eq:coordinate} directly. We transfer tested probabilities to \(N\).

\section{Comparing an event on the entire tuple}\label{sec:compare}
We adapt the recovery argument of~\cite[\S~6]{PW}. A single hash
must now recover a tuple. The projection onto the part to recover
will be common to all \(T\) coordinates, although the estimate on
the remaining part uses a different equation for each coordinate.

On the event of all changes let \(\mu_{K,\mathbf J}\) be the positive
blocks on \(B\) before the continuation, including their probabilities.
Put \(\rho_{\mathbf J}=\sum_K\mu_{K,\mathbf J}\), \(\sigma_{K,\mathbf J}=2^{-k}\rho_{\mathbf J}\).
After grouping \(\mathbf J\) by any \(Q\)-bit report, \(\mu\) and \(\sigma\)
are within \(2\ein\) in trace norm by \eqref{eq:inner}. We prove
\begin{equation}\label{eq:compare}
 \left|\sum_{K,\mathbf J,o} H(\mathbf J,o)\tr(N^V_{K,o}\mu_{K,\mathbf J})
       -\sum_{\mathbf J,o} H(\mathbf J,o)\tr(B^V_o\rho_{\mathbf J})\right|\le 2^{-\Omega(P)}.
\end{equation}
Every test here ignores the dummy.

\subsection{Testing a single equation}\label{sec:equation}
Fix a coordinate \(j\) and a tree index \(i\) in \(J_j\).
Write \(z,c\) for its seed and mask. Let \(D_{z,c}\) be the positive
blocks of a single indexed substate on a \(q_0\)-dimensional subspace,
with total trace \(\sum_{z,c}\tr D_{z,c}\le1\) and
\(\sum_c D_{z,c}\le 2^{-m+\gamma m}I/q_0\) for every \(z\).
The probability of a \emph{nondummy outcome of the unweighted
branch \(B^{V^j}\)} satisfying \(t'_{j,i}=c+E(x'_j,z)\) is at most
\begin{equation}\label{eq:tag}
 \etag=2^{-b}+2^{\gamma m}\sqrt{2^b(2^{b-r_1}+2n\,2^{-m/2})}
        \le 2^{-\Omega(b)} .
\end{equation}

To see this, purify \(I/q_0\) by a maximally entangled vector.
Perform the compressed unweighted branch measurement on one side,
retaining \(x'_j,t'_{j,i}\). The blocks on the other side are the
transposes of the compressed effects divided by \(q_0\), since the
Bell expectation of \(A\otimes B\) is \(\tr(A^\top B)/q_0\).
By \eqref{eq:coordinate} the base string has min-entropy at least
\(r_1-b\) against that register and the tag, witnessed by the
normalized identity and a uniform \(b\)-bit tag. Apply
\eqref{eq:collision} with a fresh uniform \(z\). On the purifying
side the operators \(q_0 2^{m-\gamma m}D_{z,c}^{\top}\) form a
sub-POVM at each \(z\). Applying it and multiplying probabilities
by \(2^{\gamma m}\) reproduces the desired ensemble exactly.
For a uniform extracted word the rescaled success is at most \(2^{-b}\)
since the rescaled mass is at most one and independent of that word.
The distance term gives \eqref{eq:tag}. Our choice of \(\gamma\)
puts \(\gamma m\) below \((r_1-2b)/2\) by a linear margin in \(m\)
at fixed \(T\).

\subsection{A projection on all changed keys}\label{sec:bands}
Include the \(T\) shifts as classical copies in \(B\) by reporting
them in every application below. Extend measurements by the identity
on these copies. On the support of \(R_*=\sum_{\mathbf J}\rho_{\mathbf J}\) take dyadic
bands \((2^{-i-1},2^{-i}]\), \(i\ge0\), subdividing by the classical
shifts. For each piece with projection \(U\), mass \(a>0\) and
dimension \(q_0\), set
\[
        A_{\mathbf J}=U\rho_{\mathbf J} U/a,\qquad \sum_{\mathbf J} A_{\mathbf J}\le 2I/q_0,\qquad
        b_0=(T-1)k+\alpha n .
\]
In each piece let \(P_{\mathbf J}\) be the high projection of \(A_{\mathbf J}\) above
\(2^{-b_0}I/q_0\), and use the same symbol for their direct sum,
zero on wrong shifts and outside the support. Thus
\(\sum_{\mathbf J} P_{\mathbf J}\le 2^{1+b_0}I\).
The residual blocks \((I-P_{\mathbf J})A_{\mathbf J}(I-P_{\mathbf J})\) are individually bounded
by \(2^{-b_0}I/q_0\), and in sum by \(2I/q_0\).

\paragraph{Cancellation of the other key lengths.}
Fix \(j\). At a fixed base key \(w\) of \(J_j\) there are at most
\(2^{(T-1)k+Db}\) tuple labels, since the shifts are fixed. Thus
the residual marginal at \(w\) is bounded by
\begin{equation}\label{eq:cancel}
             2^{(T-1)k+Db-b_0}I/q_0=
             2^{Db-\alpha n}I/q_0\le 2^{-d_0n_0}I/q_0 .
\end{equation}
Individual bounds survive label-controlled contractions. For the
total bound we use commutation with the current bin sums.

Start separately for each \(j\) with this same residual. While the
trace in the piece is at least \(2^{-P}\), use Lemma~\ref{lem:tree}
and \eqref{eq:cancel} to choose a row of \(J_j\). In each shifted
seed bin \(z\) remove the part selected by the projection \(Q_z\)
of its current sum onto eigenvalues at most \eqref{eq:light}.
Continue with \(I-Q_z\). The remaining total operator decreases
because each projection commutes with its own bin sum. The removed
blocks, grouped by seed and mask, meet the hypothesis of
\eqref{eq:tag}. At least the fraction \(\eta_0^{L+1}\) of the
remaining trace is removed. After at most \(P\) steps, padding
stopped procedures by zero removal, the remaining trace is at most
\begin{equation}\label{eq:tail}
       \etail=2^{-P}+(1-\eta_0^{L+1})^P=2^{-\Omega(P)} .
\end{equation}
The row sequence is fixed by \(\rho\) for this piece and coordinate,
common to all its labels. There are at most \((D+1)^P\) such
sequences. For a given label let \(Q_i\) now denote the projection
at step \(i\) for its seed. With \(W_0=I-P_{\mathbf J}\) and
\(W_i=(I-Q_i)W_{i-1}\) the exact amplitude identity is
\begin{equation}\label{eq:residual}
              I-P_{\mathbf J}=\sum_{i=1}^P Q_i W_{i-1}+W_P .
\end{equation}
The order matters. All summands are contractions.

\subsection{Coherent recovery from one hash}\label{sec:recovery}

A label-dependent \(P_{\mathbf J}\) cannot be applied directly using a short
report. Instead choose a uniform binary linear hash \(f\) to
\(h_0=(T-1)k+\lceil4\alpha n\rceil\) bits. For distinct labels the collision
probability is \(2^{-h_0}\). Only the analysis uses this randomness.
Given a hash value \(z\), define
\[
 \begin{aligned}
 S_z&=\sum_{l:f(l)=z}P_l,\qquad \tau=2^{-\alpha n},\\
 F_l&=P_l(S_z+\tau I)^{-1/2}\quad(f(l)=z),\\
 M_z&=\sum_l F_l^*F_l=S_z(S_z+\tau I)^{-1}.
 \end{aligned}
\]
Use zero for absent labels. The map with output components \(F_l\)
is a contraction into the orthogonal sum indexed by \(l\).

\begin{lemma}[Labeled recovery and unlabeled projection]\label{lem:hash}
For every \(\mathbf J\) and every vector \(e\), with \(z=f(\mathbf J)\),
\begin{equation}\label{eq:coherenthash}
 \begin{aligned}
 \text{Labeled}\quad \E_f\sum_l\norm{F_l e-\ind_{\{l=\mathbf J\}}P_{\mathbf J}e}^2
   &\le \ehash\norm{e}^2,\\
 \text{Unlabeled}\quad \E_f\norm{(M_z-P_{\mathbf J})e}^2 &\le \ehash\norm{e}^2 ,
 \end{aligned}
\end{equation}
where \(\ehash=4(\tau+c_0+c_0/\tau)=2^{-\Omega(\alpha n)}\)
and \(c_0=2^{1+b_0-h_0}\).
\end{lemma}

\begin{proof}
The positive collision operator \(C_f=S_z-P_{\mathbf J}\) has
\(\E_f C_f\le c_0 I\) by the sum bound on \(P_l\).
On \(P_{\mathbf J}^\perp\), \(M_z\le S_z/\tau\) shows that the expected
squared output norm is at most \(c_0/\tau\) times the squared
input norm. On a unit \(e\) in the range of \(P_{\mathbf J}\), the inner
product with the desired labeled output satisfies
\[
 \ip{e}{F_{\mathbf J}e}=\ip{e}{(S_z+\tau I)^{-1/2}e}
 \ge (1+\tau+\ip{e}{C_fe})^{-1/2}
\]
by scalar Jensen in the spectral measure of \(S_z\).
Its expected deficit from one is at most \((\tau+c_0)/2\).
Both output norms are at most one, giving expected squared error
at most \(\tau+c_0\) there.

For the second inequality, inverse order for positive matrices gives
\[
 M_z=I-\tau(S_z+\tau I)^{-1}\ge P_{\mathbf J}/(1+\tau).
\]
On the range use \((I-M_z)^2\le I-M_z\), giving squared error at
most \(\tau\) on a unit vector. On the complement \(M_z^2\le M_z\)
gives expected error at most \(c_0/\tau\).
Splitting any vector into its range and complement parts and applying
the squared triangle inequality proves both bounds. No commutation
between different \(P_l\)'s is needed.
\end{proof}

\subsection{Transferring the residual estimates}\label{sec:transferresidual}
\begin{claim}[Residual after measuring the piece]\label{cl:residual}
For each \(j\), start from the common \(I-P_{\mathbf J}\) and use the ordered
terms in \eqref{eq:residual} for this coordinate. After measuring
the piece, the squared norm on \(H=1\) of any one removed term,
summed over pieces and labels, is at most
\begin{equation}\label{eq:step}
              \etag+\esch+4\sqrt{\ehash}.
\end{equation}
This holds for both \(N^{V^j}\) and \(B^{V^j}\), with
\(\esch=(D+1)^P(2\ein+\eout)\). For \(W_P\) replace \(\etag\) by \(\etail\).
\end{claim}
\begin{proof}
In \(B^{V^j}\) enlarge the event to the current equation. Inequality
\eqref{eq:tag} applies to the removed blocks. Multiplying by the
piece masses and summing costs at most \(\etag\). For the remainder
use the full norm, bounded in square by \(\etail\).

Fix a hash and one sequence of tree indices. Report the shifts,
\(f(\mathbf J)\), and the seeds and masks for the scheduled rows of \(J_j\).
The length satisfies
\[
               2Tm+h_0+P(m+b)\le Q
\]
because \(Pm=o(n)\) and \(4\alpha<\xi\).
The report is defined on all labels before selecting the pieces
having this sequence. In these pieces replace \(I-P_{\mathbf J}\) by \(I-M_z\).
Every later contraction at the given step can be computed from the
piece and the report. In particular the test of the specified equation
in the \(N^{V^j}\) branch is now an effect on \(K\), the report and
\(B\). The same is true for the test of the entire remaining norm.
Replacing \(\mu\) by \(\sigma\) costs at most \(2\ein\) by
\eqref{eq:inner}. The preliminary contractions and the equation
ignore \(K\), so undoing independent normalization costs at most
\(\eout\). The total cost over sequences is bounded by
\[
       \esch=(D+1)^P(2\ein+\eout)=2^{-\Omega(P^3)}
\]
since \(\log D=O_{T,\xi}(\log P)\). We used unconditional comparisons
of effects. No entropy bound conditioned on a sequence is required.

The cost of replacing the projection is estimated \emph{after}
summing over the disjoint pieces. Apply the second inequality of
\eqref{eq:coherenthash} to each column of the input amplitude
after piece projection. Their squared norms sum to at most one,
and all subsequent operators are contractions. Factoring the
difference of squared norms and using Cauchy--Schwarz gives at most
\(2\sqrt{\ehash}\) on either side after averaging the hash.
Applying this unlabeled bound on both sides gives \eqref{eq:step},
also with the stated substitution for the remainder.
\end{proof}

\subsection{Restoring coherence between bands}\label{sec:coherence}
For a fixed term, take a block \(A=\mu_{K,\mathbf J}\) or \(\rho_{\mathbf J}\).
Within a classical shift block write \(U_i\) for the band projections,
\(T_i\) for this term's contractions and \(V_0\) for the final
tested effect in that block. We need the Frobenius norm
\[
           \left\|\sum_i\sqrt{V_0}T_i U_i\sqrt A\right\|_{\rm F}.
\]
The diagonal contribution to its square is controlled by
\eqref{eq:step} after summing over blocks. For \(i<l\), each
cross term is bounded in absolute value by
\begin{equation}\label{eq:band}
 \norm{U_i A U_l}_1
       \le \rank(U_i)2^{-(i+l)/2}
       \le 2a_i2^{-(l-i)/2},
\end{equation}
where \(a_i=\tr(U_iR_*)\). Indeed \(A\le R_*\), so factoring
through \(\sqrt A\) gives the operator norm bound, while
\(\rank(U_i)\le 2^{i+1}a_i\). Left and right contractions preserve
this estimate.

Set \(b_1=12(T+1)n\). For distances up to \(b_1\), including the
diagonal, \(2ab\le a^2+b^2\) charges at most \(2b_1+1\) times
the diagonal sum. For larger distances sum \eqref{eq:band} in both
orders. The piece masses sum to at most one, there are at most
\(2^{(T+1)n}\) choices of \(K,\mathbf J\) since \(k\le n\), and the geometric
tail is bounded by \(32\cdot 2^{-5(T+1)n}\) after this factor.
This covers \(V_0=I\) as well. Set
\[
 \begin{aligned}
 e_{\rm step}&=\max(\etag,\etail)+\esch+4\sqrt{\ehash},\\
 v&=(P+1)\sqrt{(2b_1+1)e_{\rm step}+32\cdot2^{-5(T+1)n}} .
 \end{aligned}
\]
Taking square roots before adding the \(P+1\) terms in
\eqref{eq:residual} bounds the accepted residual amplitude in each
\(V^j\) branch by \(v=2^{-\Omega(P)}\), independently of dimension.

\subsection{The retained amplitude and the prefix bound}\label{sec:retained}
\begin{proof}[Conclusion of Claim~\ref{cl:prefix}]
Apply \eqref{eq:ordered} on the actual event for each \(K,\mathbf J\).
The residual accepted squared norm in the \(V\) branch is at most
\(T^2v^2\). Removing this amplitude changes an accepted probability
by at most \(2Tv\) on either side, since the full and retained
amplitudes have norm at most one. This includes interference.

For the retained amplitude attach a copy of \(\mathbf J\) to \(P_{\mathbf J}\).
By the first part of \eqref{eq:coherenthash}, replacing this labeled
projection by the map into labels \(l\) with operators \(F_l\)
costs at most \(2\sqrt{\ehash}\) per side in probability averaged
over \(f\). Test \(H(l,o)\) on the recovered label. For fixed \(f\)
this needs only the shift and hash report. Apply \eqref{eq:inner}
and undo independent normalization, since label recovery ignores
\(K\). This proves \eqref{eq:compare} with bound
\[
                 4Tv+4\sqrt{\ehash}+2\ein+\eout=2^{-\Omega(P)} .
\]
Repeated keys, ciphertexts and literals were allowed throughout.

The common normalization costs at most
\(3\sqrt{2^{s/2}\lambda_{\rm mix} K_0+4\ein+2\lambda_{\rm mix}\sqrt{K_0}}\)
by \eqref{eq:norm}. Add this to the preceding bound and multiply
by two to undo the scaling of \(V\). Adding \eqref{eq:signed}
completes \eqref{eq:hard}. The other flag event is bounded by
Section~\ref{sec:spare}, and removing the mixtures costs at most
\(2\zeta\). Indeed \(\log K_0\le 3m/256+o(m)\),
\(\lambda_{\rm mix}=2^{-m/6}\), \(s=o(d)\), \(d=o(m)\) and \(q_L=o(m)\).
The sequence count was paid only on errors of size
\(2^{-\Omega(P^3)}\) or smaller. The decay constant in
\eqref{eq:tail} is positive for fixed \(T,\xi\), and polynomial
factors in \(n\) are absorbed in \(2^{-\Omega(P)}\). This proves
\eqref{eq:prefix} uniformly over messages and joint predicates.
\end{proof}

\section{Stopping and the dimension limit}\label{sec:stopping}
\subsection{Continuation after every acceptance}
\paragraph{One identity for an absorbing suffix.}
For a successful prefix \(z\) write \(\bar z\) for its padding by
rejections to length \(T\) and \(z^-\) for its parent. A test of a
complete record \(w\) is an effect \(E_w\) on an untouched register
\(R\), possibly one-dimensional. Let \(\sigma_z\) be its substate at
that prefix, including the probability of reaching it. Then
\begin{equation}\label{eq:stop}
 \Pr[\text{test accepts}]=\tr(E_{\bot^T}\sigma_\varnothing)
 +\sum_{j=1}^T\sum_{|z|=j}
   \tr\bigl[(E_{\bar z}-E_{\overline{z^-}})\sigma_z\bigr].
\end{equation}
Along each path the differences telescope up to its last success.
Summing later outcomes preserves the reduced reference substate
because the summed continuation is trace preserving off \(R\).
Thus the identity also holds for causal replies. Each difference
is a Hermitian contraction. No choice of local histories is required.

Here take scalar indicators on marked records. At each depth both
terms test acceptance through that depth, the second ignoring the
last value. By Claim~\ref{cl:prefix} with a single comparison law
the error is at most \((2T+1)\delta\le 2^{-n^{1/(2N)}}\)
eventually since \(P\ge n^{1/N}\).

The rate is at least \((1-2\xi)/(T+1)\ge 1/(T+1)-\xi\).
Taking arbitrarily small positive rational slack and using
Proposition~\ref{prop:upper} proves the fixed-horizon capacity in
Theorem~\ref{thm:it}. For intermediate total lengths use
\(n=\lfloor D_* /(T+1)\rfloor\) with fewer than \(T+1\) extra
zero bits on the right. Their failure flag is combined with the
padding test and the rate loss vanishes. The same reasoning for
padding the entire right share to \(Tn\) gives the balanced lower
bound stated in the introduction.

\subsection{Stopping on the first different accepted pair}
Use the \(T=1\) code and one all-continuing \(H\)-round history in
each experiment. The simulator uses the same \(X,Y,C\) at every
position. Stop on the first failure or literal, using \(\stopmark\)
only after a terminal literal.

For any \(t\) each lab can return a flag saying that all earlier
local writes were exactly its initial string. On the right this tests
the ciphertext and padding as well as the seed. Both flags hold
precisely on reaching \(t\). Conditioning the initial state on
this event before using a one-call bound could lose an uncontrolled
factor. Instead consider a local channel returning the \(t\)-th
share and the flag. We extend
\eqref{eq:prefix} for \(T=1\) by showing that an accepted marked event tested
jointly with the two true flags has discrepancy at most
\(\delta_1=2^{-\Omega(P)}\).

Include the left flag in \(F\) and its transmission in the initial
exchange of Section~\ref{sec:rounds}. This increases \(q_0\) by
one bit and preserves the local filter, collision and entropy bounds.
Keep the right flag in \(o\), treating a false value as a failed
padding test for this event. Section~\ref{sec:spare} can read the
left flag. In Section~\ref{sec:signed} transmit the extra left bit
in the protocol and retain only leaves with true flag. Only the true
right flag contributes, so \eqref{eq:unique} persists. In
Sections~\ref{sec:split} and~\ref{sec:compare} restrict the
all-changed substate also to a true left flag. The left effect is
still a contraction for \eqref{eq:factor} and the same equations
are necessary for acceptance. Removing the mixtures gives the
claimed estimate on the original flagged channels. The flags
are used only in the proof.

Reaching \(t+1\) is the reached copy event at \(t\). Rejection at
\(t\) is the difference between reaching \(t\) and reaching it with
acceptance. These errors sum to at most \((2H-1)\delta_1\), since
the first reach is certain. For an arbitrary record event its part
ending in a literal at \(t\) tests a subset of literals with
\(t-1\) preceding copies and the prescribed \(\stopmark\) suffix.
Such parts cost \(H\delta_1\) in total, including any literal equal
to the plaintext. The all-copy record costs another \(\delta_1\).
Every flagged channel is a postprocessing of the same history.
The total is at most \(3H\delta_1\), proving Theorem~\ref{thm:first}.

\subsection{Arbitrary spatial dimension}\label{sec:dimension}
For fixed lengths and horizon, a local history has finite classical
alphabet and defines a POVM on the original local space. Place the
purifying register of the shared state on one side. Approximate the
purification in norm by normalized finite sums of product vectors.
Compress the local history POVMs to the corresponding finite supports,
which preserves their totals there. Trace distance contraction gives
convergence of every history law in total variation uniformly over
classical inputs. Both the real and reference experiments draw such
inputs and apply classical stopping, so the dimension-free bounds
pass to normal tensor-product states. This argument also applies
to each finite instance of the following family.

\section{A uniform family for growing horizons}\label{sec:growing}
For \(T^{10}\le n\) choose the least power of two \(P\) with
\(P^{130}\ge n\). To fit all \(T\) keys in one report reset
\[
\begin{aligned}
 n_X&=Tn,& p&=P,& t&=P^{29},&s&=P^{59},\\
 \rowlen&=(T+3)s,&d&=P^{114},&m&=P^{128},\\
 \ell&=\lfloor Tn/(T+1)\rfloor-6m,&
 k&=\ell+5m,&\ell_C&=\ell+2m .
\end{aligned}
\]
Use \eqref{eq:key} with \(\Phi=\Lin,\ g=130\) and the base cipher
\eqref{eq:base} alone. Rejection alone stops the run. Correctness on
\((Tn,n)\) is exact. Since \(n>(P/2)^{130}\) and \(m=o(n)\), eventually
\(\ell>0\) and \(d+\ell_C<n\) uniformly.
\paragraph{Uniform entropy and error budgets.}
Here \(T\le P^{13}\), \(n_X\le P^{143}\), \((2t)^{131}\ge n_X\).
The grids cost \(O(2^{130}(1+\log n)t^2)=o(s)\), and
\(3\log(2(n_X+1)n^2)\le t\) eventually. Since \(q/2\le4Tp<q\),
\(D_g\le64P^{28}\), \(q_0=O(P^{14})\) and \(q_0+p+1\le t/12\)
eventually. Thus \(C_*=O(P^{28+26+59})=O(P^{113})=o(d)\),
\(\rowlen-(T+1)s=2s\ge s+t\), and with \(Q=Tk\)
\[
              n_X-(T+1)k=(T+1)m+(Tn\bmod(T+1)).
\]
These margins permit Lemma~\ref{lem:schedule}. Its number of honest
transfers per step is constant. The full tuple padded to \(T\) keys
and indexed by \(F\) satisfies \eqref{eq:inner} with error
\[
  T(n_X+d)2^{-P}+2^{-P}+7\cdot40^{D_g}2^{-P^{29}/8}
        \le 2^{-P/2}
\]
eventually, since \(T(n_X+d)\le2P^{156}\) and \(\log(40^{D_g})=O(P^{28})\).

\paragraph{One comparison.}
The base-tag and masked-word calculations give \eqref{eq:mix}
with \(\lambda_{\rm mix}=2^{-m/6}\) and the same \eqref{eq:beta}.
Now \(\log D_0=2Td\le2P^{127}=o(m)\). With full mass and zero
defect, Section~\ref{sec:spare} costs \(2^{-\Omega(P)}\) for both
normalizations, substitution and mixtures, plus \(T\beta\) for the
copy rule on the product side. The stopped record then depends only
on \(F,\mathbf J\) and continuation labels, so averaging the independent
weights gives the unweighted law without a spectral decomposition.

The honest algorithms have polynomial cost in \(n\) uniformly in
this range. Since \(P\ge n^{1/130}\), the error is at most
\(2^{-n^{1/260}}\) eventually. The ratio of the rate to
\(1/(T+1)\) is \(\ell/n\), at least
\[
                  1-\frac1{T+1}-\frac{6m+1}{n}.
\]
The upper ratio from Proposition~\ref{prop:upper} is at most
\(1+(\log 13)/n\). This proves the growing assertion of
Theorem~\ref{thm:it}. For fixed \(\xi\) the finite set of horizons
below \(\lceil1/\xi\rceil\) may use the fixed-horizon family,
and all larger horizons in range may use this one, shortening
to \(\lceil(1-2\xi)n\rceil\) bits if desired. A chosen polynomial
\(T(u)\) can be accommodated by \(n=\max(u,T(u)^{10})\).

\section{A finite-length converse for equal shares}\label{sec:finite}

Throughout Sections~\ref{sec:finite}--\ref{sec:rank} take \(T\ge2\),
\(n_L=n_R=n\), \(N=2^n\), and \(K=K_*\). The notation for the supports
\(S_i\), the laws \(P_i\) and the maximum line counts \(h,v\) is that
of Section~\ref{sec:count}. Only rejection stops the run.

Blackthorn's signed cells~\cite[p.~85]{Blackthorn} spend a sign bit
per side and give the factors \(9\) and \(1/3\) below. For the unmarked
record we refine occupancy at an encoder sample, keeping the integer
bins and actual line counts. Section~\ref{sec:partitions} isolates
what line queries reveal. Section~\ref{sec:rank} returns to full decoding,
combining Blackthorn's coloring~\cite[Proposition~17.3]{Blackthorn}
with joint list samples, a reduction for one signed event and a net
fixed before the table. Only the last step limits initial entanglement.
Here \(d\) denotes a signed difference, then a Schmidt rank.
\begin{theorem}[Finite balanced converse]\label{thm:finite}
Suppose \eqref{eq:ordinary} holds at error \(\eps\) even just for
deterministic classical strategies. Let \(a,b\) be positive integers
with \(a+b=T\). For
\[
 r=\lceil(1-2\eps)(K-1)\rceil-2\ge2,\qquad
 U=\lfloor r^a/2\rfloor,\qquad V=\lfloor r^b/2\rfloor,
\]
define
\begin{equation}\label{eq:occupancy}
 M=1+\frac2K\left(\frac{N-1}{U}+\frac{N-1}{V}
                              +\frac{(N-1)^2}{UV}\right).
\end{equation}
Then necessarily
\begin{equation}\label{eq:finite}
                         100\eps^2 M\ge1 .
\end{equation}
More generally this inequality holds for \(h,v>2\) and any positive
integers \(U,V\) satisfying \(2U\le(h-2)^a\), \(2V\le(v-2)^b\).
\end{theorem}

\begin{proof}
By \eqref{eq:d1}, \(h-2,v-2\ge r\). Apply Claim~\ref{cl:bins} to
\(B=\{i,j\}\) for distinct \(i,j\). Every product map with at most
\((h-2)^a,(v-2)^b\) bins gives successful records avoiding \(i,j\).
Every subset has equal ideal probabilities, so the actual bin laws
differ by at most \(2\eps\) in total variation. This uses unmarked
outputs and continuation after replacement.

\paragraph{Signed sums.}
For real \(d_{xy}\) in a cell take independent uniform signs
\(\sigma_x,\tau_y\) on rows and columns. Put
\(Z=\sum_{x,y}\sigma_x\tau_y d_{xy}\) and \(S=\sum_{x,y}d_{xy}^2\).
Then
\[
 \E Z^2=S,\qquad \E Z^4\le9S^2,\qquad \E|Z|\ge\sqrt S/3 .
\]
Indeed, the fourth moment of a linear sum of independent signs is
at most three times its squared second moment by expansion. Apply
this first in the row signs. In the resulting square, bound each
product of squared row sums by Cauchy--Schwarz in expectation over
the column signs and apply the linear fourth moment bound again.
For the last estimate use
\(\E|Z|^2\le(\E|Z|)^{2/3}(\E|Z|^4)^{1/3}\). The zero case is immediate.

Set \(d=P_i-P_j\). First use arbitrary \(U\) by \(V\) bins.
Append the sign of each row and column to its bin. In each old cell,
\(|Z|\) is at most the sum of the absolute signed masses of \(d\)
in the four refined cells. Summed over old cells this is at most
\(4\eps\) by the preceding total variation bound. Let \(c(z)\)
count the points of \(S_i\cup S_j\) in the old cell of \(z\).
Since the supports are disjoint, \(|d(z)|=P_i(z)+P_j(z)\).
Take expectations in the signs and apply Cauchy--Schwarz within
each occupied cell to obtain
\begin{equation}\label{eq:signed-cell}
  12\eps\ \ge\ \sum_{\text{cells}}\sqrt{\sum_{z\text{ in cell}}d(z)^2}
  \ \ge\ \sum_{z\in S_i\cup S_j}\frac{P_i(z)+P_j(z)}{\sqrt{c(z)}} .
\end{equation}
Signs may be shared across cells by linearity of expectation.

\paragraph{From signed cells to occupancy at an encoder sample.}
We now average the rightmost expression of \eqref{eq:signed-cell}
under the encoder itself, allowing its masses to be unequal.
Choose \(i,j\) uniformly in order without replacement, draw \(z\)
from \(P_i\), and independently assign uniform bins to all rows and
columns. Symmetry in \eqref{eq:signed-cell} gives
\(6\eps\ge\E[c(z)^{-1/2}]\).
For \(z=(x,y)\) write \(A_x,B_y,C\) for the row, column and total
counts of \(S_i\cup S_j\). Averaging over bins gives exactly
\[
 \E[c(z)\mid i,j,z]=
 1+\frac{A_x-1}{V}+\frac{B_y-1}{U}+\frac{C-A_x-B_y+1}{UV}.
\]
The initial one is the sample itself. With \(s_+=\max(s,0)\), extend
the right side to all pairs of indices by the formula
\[
 F_{ij}(x,y)=1+(A_x-1)_+\left(\frac1V-\frac1{UV}\right)
                +(B_y-1)_+\left(\frac1U-\frac1{UV}\right)
                +\frac{C-1}{UV}.
\]
It agrees on the sampled support and is at least one everywhere.
By convexity the conditional mean of \(c(z)^{-1/2}\) is at least
\(F_{ij}(x,y)^{-1/2}\).

\paragraph{Removing the bias toward occupied lines.}
Two-bin partitions on either side show that each marginal of
\(P_i\) is within \(2\eps\) of the corresponding marginal of
\(\bar P=K^{-1}\sum_i P_i\). Apply maximal couplings to the two
coordinates using their conditional kernels on the sampled pair.
Each new index \(\tilde x,\tilde y\) separately has its common
marginal independently of \(i,j\). The two new indices may be
correlated. The probability that either changes is at most \(4\eps\).
Since \(F_{ij}^{-1/2}\in[0,1]\), it follows that
\[
 6\eps\ge\E[F_{ij}(\tilde x,\tilde y)^{-1/2}]-4\eps .
\]

On a fixed row let \(a_1,\ldots,a_K\) count the disjoint supports.
Their sum is at most \(N\). If the row is occupied, the probability
that \(i\) or \(j\) selects an occupied label is at least \(2/K\).
Consequently \(\E(a_i+a_j-1)_+\le2(N-1)/K\), also true for an
empty row. The column bound is identical. Finally
\(\E(C-1)\le2N^2/K-1\le2(N^2-1)/K\). Thus
\[
 \E F_{ij}(\tilde x,\tilde y)
 \le 1+\frac2K\left[(N-1)\left(\frac1V+\frac1U-\frac2{UV}\right)
                   +\frac{N^2-1}{UV}\right]=M .
\]
Jensen's inequality yields \(10\eps\ge M^{-1/2}\), proving
\eqref{eq:finite}.
\end{proof}

\paragraph{Dyadic comparison for the stopped record.}
At zero communication Blackthorn~\cite[\S~17.5, Theorem~17.2,
pp.~83--86]{Blackthorn} gives the following bound for a marked batch
when \(m,T,b\ge2\), and on p.~86 for a total decoder with a joint
literal/copy simulator when \(b\ge4\). Here \(b\) is an integer error
exponent. We give the transfer allowing rejection elsewhere in the table.
\[
 \boxed{K=2^m\ge8,\quad \eps\le2^{-b},\quad b\ge4
             \quad\Longrightarrow\quad (T+1)(m-1)+2b\le2n+8.}
\]
By \eqref{eq:d1} a richest row and column each contain at least
\((7/8)(K-1)\ge3K/4\) labels. Reserve \(K/2\) common labels for
reports and use the remaining \(K/2\) as targets. Representatives
on the two lines realize any local labels of respective bit lengths
\(d_1=\lfloor T/2\rfloor(m-1)\) and \(d_2=\lceil T/2\rceil(m-1)\).
Every report succeeds. A copy would produce a target, so the
simulator restricted to literal report lists is one subprobability
law with overlap at least \(1-\eps\) with every target law.

First report prefixes of the original words, padding with zeros
if necessary. Each report pair is compatible with at most
\(2^{(n-d_1)_++(n-d_2)_+}\) targets by disjointness of supports.
The common law gives mass at least \(1-\eps\) to the support of
each target's report law. Summing over targets gives
\((1-\eps)K/2\le 2^{(n-d_1)_++(n-d_2)_+}\). The integer exponent
is therefore at least \(m-1\). If \(d_2>n\), then \(d_2-d_1\le m-1\)
would make this exponent strictly smaller than \(m-1\).

Now use \(2^{d_i-1}\) equal bins on side \(i\), reserving one bit
for its sign. Fix the bin law \(\nu\) of any target. Averaged over
targets, the expected support count in a bin pair drawn from \(\nu\)
is at most
\[
 \beta_*=\frac{N^2}{(K/2)2^{d_1+d_2-2}}
         =2^{2n-(T+1)(m-1)+2}.
\]
Choose the two targets of smallest expected count. Their combined
count \(c\) satisfies \(\E_\nu c\le2\beta_*\). Their mean bin law
\(\mu\) is within \(2\eps\) of \(\nu\) by the literal comparison.
The pointwise
minimum of these two laws has mass \(p\ge1-2\eps\) and is supported
where \(c>0\). Restricting to this common mass in
\eqref{eq:signed-cell} and applying Jensen after normalization gives
\[
 6\eps\ge \E_\mu c^{-1/2}\ge p^{3/2}/\sqrt{2\beta_*}.
\]
Thus \(128\cdot 2^{-2b}\beta_*>1\), since \(p\ge7/8\) and
\(128(7/8)^3>72\). Integrality gives \((T+1)(m-1)+2b\le2n+8\).
For a general large alphabet keep \(2^{\lfloor\log K\rfloor}\)
messages and map other accepted literals to one retained literal.
This preserves copies, rejection and the error bound. Rounding down
\(\log K\) and \(\log(1/\eps)\) costs only \(O_T(1)\) in redundancy.

\subsection{Redundancy and finite examples}
Take \(a=\lfloor T/2\rfloor\), \(b=\lceil T/2\rceil\).
For \(K\ge16\), \(\eps\le1/8\) one has \(r\ge K/2\),
\(U\ge(K/2)^a/3\) and \(V\ge(K/2)^b/3\). Set
\[
       x=\frac{N}{K^{(T+1)/2}},\qquad
       D_T=1+6(2^a+2^b)+18\cdot2^T.
\]
Since \(a+1,b+1\ge(T+1)/2\),
\[
 M\le1+6(2^a+2^b)x+18\cdot2^T x^2\le D_T(1+x^2).
\]
At even \(T\) both line terms gain a further factor \(K^{-1/2}\).
At odd \(T\) one line can be of order \(x\). Zero error is excluded
by \eqref{eq:finite} in this range. For positive error with
\(200D_T\eps^2\le1\), \eqref{eq:finite} gives
\(K^{T+1}\le200D_T\eps^2 N^2\), equivalently
\begin{equation}\label{eq:redundancy}
        2n-(T+1)\log K\ge 2\log(1/\eps)-\log(200D_T).
\end{equation}
A positive limiting rate and vanishing error eventually satisfy the
hypotheses. This derivation of the logarithmic penalty uses only
Theorem~\ref{thm:finite}. The redundancy must diverge, though it
can still be sublinear in \(n\).

For finite lengths one can use the integer bins in
Theorem~\ref{thm:finite} directly. With \(n=96\) and \(\eps=2^{-16}\)
the upper limits on whole message bits are
\[
\begin{array}{c|rrrrrrr}
 T&2&3&4&5&6&7&8\\ \hline
 \lfloor\log K_{\max}\rfloor&56&42&33&28&24&21&18
\end{array}
\]
Here \(K_{\max}\le N^2\) is the largest integer passing
\eqref{eq:finite} for every positive split, with no test when \(r<2\).
For each split \(M\) is nonincreasing once \(r\ge2\), which justifies
binary search. These numbers are necessary ceilings. Achievability
at those lengths would require a separate construction.
For comparison, Blackthorn's displayed dyadic bound above gives
\(\lfloor1+168/(T+1)\rfloor\), one bit higher in each column.
This compares the stated inequalities without optimizing either proof.

\section{Two tests based on product partitions}\label{sec:partitions}

The line queries of Blackthorn~\cite[pp.~85--86]{Blackthorn} and
Claim~\ref{cl:bins} read local labels. Compare their joint law on
each message with the law on independent uniform inputs, excluding
private memories. The two observations have different size constraints.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Observation & Left and right alphabet sizes & Hypothesis\\
\midrule
Classical product map & \(UV\le K^T\) & Arbitrary aspect ratio\\
Entangled instruments & \(U\le K^a,\ V\le K^b\) & Integers \(a,b\ge0,\ a+b=T\)\\
\bottomrule
\end{tabular*}\end{center}

\paragraph{Two tools for random tables.}
Color the \(N^2\) cells independently uniformly in \(K\) colors.
For a fixed subset \(A\) and color \(i\), the count \(C_i(A)\)
has mean \(|A|/K\) and variance at most \(N^2/K\). For \(0<u\le1/2\),
\begin{equation}\label{eq:color-tail}
 \Pr\left[\left|C_i(A)-|A|/K\right|\ge uN^2/K\right]
       \le 2\exp\left(-\frac{u^2N^2}{3K}\right).
\end{equation}
Indeed the natural log moment generating function of the centered
count at \(\pm s\), \(0\le s<3\), is bounded by
\((N^2/K)s^2/(2(1-s/3))\), by \(1+x\le\exp(x)\) and the exponential
series. Use \(s=u/(1+u/3)\) in Markov's inequality.

For any nonempty color class, map a dyadic grid of size at least
\(N^2/u\) into equal intervals for its members. Each probability
changes by at most one grid spacing, adding at most \(u\) in total
variation and preserving perfect correctness. Section~\ref{sec:rank}
uses both \eqref{eq:color-tail} and this sampler for full decoding.

\subsection{Classical labels of arbitrary aspect ratio}
Require the first comparison above for every pair of maps \((f,g)\).
\begin{proposition}\label{prop:classical-partition}
For \(0<u\le1/2\) there is a balanced table meeting this requirement
with error \(4u\) whenever
\begin{equation}\label{eq:partition-budget}
 u^2N^2>3K\left[1+(2T+TN+1)\log K+K^T\right].
\end{equation}
The encoder samples uniformly within a color class.
\end{proposition}
\begin{proof}
Decode by color. Apply \eqref{eq:color-tail} to the preimage
of each event on bin pairs for each pair of maps and color.
There are at most \(K^{2T}\) size pairs, at most
\((UV)^N\le K^{TN}\) pairs of maps for each size, at most
\(2^{K^T}\) events and \(K\) colors. The union bound is strictly
below one by \eqref{eq:partition-budget}, since binary logarithms
dominate natural logarithms. Including the full event makes every
color class nonempty. Dividing by its size changes the bound to
\(2u/(1-u)\le4u\). Averaging covers private randomness and shared
classical coins as well.
\end{proof}

For \(K=2^\ell\) take
\[
            \ell=\left\lfloor
             \frac{2n-2\log(1/u)-4}{T+1}\right\rfloor .
\]
If \(\log(1/u)=o(n)\), the term \(K^T\) dominates the other terms
in brackets for fixed \(T\ge2\), since \(2T/(T+1)>1\).
Also \(u^2N^2\ge16K^{T+1}\). Thus \eqref{eq:partition-budget}
holds eventually. For \(u=1/n\) the error vanishes and the rate tends
to \(1/(T+1)\). This realizes the logarithmic error penalty up to an
additive constant for this restricted test. For rational \(u\) a
finite enumeration of the tables and tests suffices.

\subsection{Entangled instruments with integer allocations of calls}
In the second comparison allow arbitrary shared entanglement and
persistent quantum memory. Either label may encode an entire list.

\begin{proposition}\label{prop:field-partition}
Let \(K=2^\ell\), \(1\le\ell\le s\) and \(n=s+\ell\).
In \(\F_{2^s}\) choose a binary linear surjection \(P\) onto \(\ell\)
bits. Choose field words \(x,y\) and an \(\ell\)-bit word \(u\)
independently uniformly. On message \(m\) output \((x,u),(y,v)\) with
\[
                v=m\xor u\xor P(xy).
\]
Decoding by \(u\xor v\xor P(xy)\) is exact. For the specified label
observations the total variation distance is at most
\begin{equation}\label{eq:field-partition}
                  \sqrt{\min(K^a,K^b)/2^s}.
\end{equation}
\end{proposition}
\begin{proof}
Give each alphabet its uniform probability measure. The difference
of densities between encoding \(m\) and independent shares is
\[
 d_m((x,u),(y,v))=K\ind_{\{u\xor v\xor P(xy)=m\}}-1 .
\]
Use this as the kernel of the operator that averages a function of
\((y,v)\) against the kernel for each \((x,u)\). Expanding in the
binary characters of \(v\) sends the constant block to zero. For
each nonzero character \(c\) the output has the same character in
\(u\), with field kernel
\[
                 (-1)^{c\cdot m}(-1)^{c\cdot P(xy)} .
\]
Different rows are orthogonal since multiplication by a nonzero
difference permutes the field and the character composed with \(P\)
is nontrivial. With the uniform averages the operator norm is
\(2^{-s/2}\). The same bound holds for Hilbert-space-valued functions
by orthogonal expansion.

For an event \(E\) on labels let \(A_i,B_j\) be the POVM effects
depending on the respective local inputs and set
\(B(i)=\sum_{j:(i,j)\in E} B_j\). For a purification \(\psi\) of the
shared state, the event probability at each input pair is the inner
product of the two vectors
\[
 \bigoplus_i (A_i\otimes I)\psi,\qquad
 \bigoplus_i (I\otimes B(i))\psi .
\]
The first norm is at most one by \(A_i^2\le A_i\) and \(\sum_i A_i=I\).
The second is at most \(\sqrt{K^a}\) since every \(B(i)\) is an effect.
The operator bound and Cauchy--Schwarz give the estimate with \(K^a\).
Interchanging the sites gives \eqref{eq:field-partition}. The argument
applies to normal states on arbitrary spatial tensor factors. For
sequential lists compose the local maps with continuation supplied
and pull the final effects back to the initial state. Common
postprocessing, including truncation of a fixed-line list on failure,
can only decrease total variation.
\end{proof}

Let \(t=\lfloor T/2\rfloor\), take \(s\) through powers of two and
use \(\ell=\lfloor(s-\lceil\sqrt{s}\rceil)/t\rfloor\).
Section~\ref{sec:parameters} provides uniform polynomial-time field
arithmetic. Since \(\min(a,b)\le t\), \eqref{eq:field-partition}
vanishes simultaneously for all integer allocations. The rate tends
to \(1/(2(t+1))\), equal to \(1/(T+1)\) for odd \(T\) and \(1/(T+2)\)
for even \(T\). Blackthorn's explicit classical batch codes
give every positive rate below these thresholds for full classical
reports at zero communication~\cite[Corollary~17.4]{Blackthorn}.
For odd \(T\) the entangled label test thus permits the counting
exponent. A general joint decoder may receive \(N^T\) possible
lists per site, regardless of the number of decoded outputs.

\section{Balanced capacity with bounded initial entanglement}\label{sec:rank}

Return to Section~\ref{sec:experiment}, where both submissions
can affect each decoding. Strategies may depend on the published table.
\begin{theorem}[Balanced statistical capacity]\label{thm:rank}
Fix \(T\ge2\). For two \(n\)-bit shares and rejection as the only
stopping condition, the statistical capacity is \(1/(T+1)\) under
either of the following hypotheses on the initial state.
\begin{enumerate}
\item It is a mixture of pure states of Schmidt rank
\(d\le \lfloor 2^{n(T-1)/(2(T+1))}\rfloor\) each.
\item It admits a pure-state ensemble with average entanglement
entropy \(o(n)\). For a pure state the entropy is that of one reduced
state, in bits.
\end{enumerate}
The same sequence of tables gives vanishing marked error in both
cases, uniformly for any specified sublinear bound on the average
entropy. Private ancillas and subsequent local memory are unrestricted.
The deterministic table search always terminates. Its running time
is non-polynomial in \(n\).
\end{theorem}

We prove a finite sufficient condition. For integer \(d\ge1\) and
\(0<u\le1/2\) put
\begin{equation}\label{eq:rank-cost}
\begin{aligned}
 q_1&=2T+1,\qquad r_1=\lceil64d/u^2\rceil+d,\\
 W&=2d^2\log(1+24/u)
        +2N\bigl[Tr_1\log N+2r_1d\log(1+24/u)\bigr].
\end{aligned}
\end{equation}
A uniform encoder on the color classes of some table has marked
error at most \(6u\) for initial rank at most \(d\) if
\begin{equation}\label{eq:rank-budget}
 u^2N^2>12q_1^2K\bigl[\log(4q_1K^2/u)+(K+1)^T+W\bigr].
\end{equation}

\subsection{Concentration for a fixed strategy}
Blackthorn~\cite[\S~17.5, Proposition~17.3, pp.~86--87]{Blackthorn}
uses the exact-return marker and greedy \((2T+1)\)-coloring for
classical maps and separately ensures equal class sizes. We normalize
by actual sizes. Assign each cell \(z\) an independent uniform color
\(D_z\) among \(K\) messages and decode by color. All calls are live.
On an independent uniform input cell the comparison runs both instruments
through all calls, marking exact returns and giving literal colors
otherwise. This single template law serves every message. Composition as
in Section~\ref{sec:history} gives local list POVMs whose tensor products
give the joint probabilities, with memory retained.

\begin{claim}[Joint sampling before coloring]\label{cl:lists}
Fix arbitrary joint list laws at the input cells independently of the table.
Fix also a message \(i\) and a marked event. Write \(h_z\) for the
event probability given input \(z\) in the sampled table and set
\[
                     S=\sum_z(\ind_{\{D_z=i\}}-1/K)h_z .
\]
Then
\begin{equation}\label{eq:fixed-list}
 \Pr_{\rm table}\bigl[|S|\ge uN^2/K\bigr]\le
 \frac{4q_1K}{u}\exp\left(-\frac{u^2N^2}{12q_1^2K}\right).
\end{equation}
\end{claim}
\begin{proof}
Before assigning the table entries, sample a pair of complete output
lists for each input from its joint law, independently across inputs.
These are samples from separate experiments. In particular, two cells
in the same row need not receive the same left list. This step
requires no local hidden-variable representation of the measurements.
Replace \(h_z\) in \(S\) by the sampled event indicator to obtain
\(\widehat S\). Conditional on the table, \(\E\widehat S=S\) and
\(|\widehat S|\le N^2\). If \(|S|\ge uN^2/K\), then
\(\Pr[|\widehat S|\ge uN^2/(2K)\mid\text{table}]\ge u/(2K)\),
by bounding the conditional absolute mean on the two events.

Fix the lists. Draw an edge from each cell to each distinct
\emph{other} cell it submits. Each induced subgraph has at most
\(T\) times as many edges as vertices. Ignoring directions, successively
remove a vertex of degree at most \(2T\) and reinsert in reverse
order to partition the cells into at most \(q_1\) independent sets.
This partition uses only the sampled lists. In one set condition on
all colors outside it. Each event indicator inside it is now fixed,
since every self occurrence is marked as a copy. On the subset
whose indicator is one the centered color indicators are independent.
Apply \eqref{eq:color-tail} with \(u/(2q_1)\), retaining \(N^2/K\)
as a variance bound irrespective of the size of the set. Sum over
the \(q_1\) sets, average over the lists and divide by \(u/(2K)\)
to obtain \eqref{eq:fixed-list}.
\end{proof}

\subsection{Reducing the number of outcomes for one test}
A pure state of Schmidt rank at most \(d\) can be represented on
two \(d\)-dimensional spaces by local isometries and compression of
the list effects to the Schmidt supports, padding if necessary.
\begin{claim}[One signed payoff]\label{cl:payoff}
Fix a table with all classes nonempty, a message and a marked event.
The difference of its probabilities on the uniform message class
and the uniform full table is a weighted sum of input probabilities.
The weights have sum of absolute values at most two. Fix either sign
of this difference. We can reduce the number of local effects to
\(r_1\) per input with loss at most \(u\) in this signed quantity.
The reduction is permitted to depend on the scalar test.
\end{claim}
\begin{proof}
Resolve a local POVM into rank-one effects \(w_j P_j\), retaining
the output list as a name for each term. Here \(P_j\) is a unit
vector projection and \(\sum_j w_j=d\). Make \(M_1=\lceil64d/u^2\rceil\)
independent draws with probabilities \(w_j/d\). Give each draw
effect \(dP_j/M_1\). The unnormalized family is unbiased. Its sum
\(R_0\) satisfies
\begin{equation}\label{eq:frame}
 \E R_0=I,\qquad \E(R_0-I)^2=\frac{d-1}{M_1}I ,
\end{equation}
by idempotence and independence of the distinct draws. Sandwich the
effects by \(R_0^{-1/2}\) on the support. Fill the kernel with at
most \(d\) rank-one projections carrying arbitrary list names. These
at most \(r_1\) entries sum to identity.

The sampled unnormalized payoff equals the normalized event
operator evaluated on \(\psi'=(\sqrt{R_0}\otimes I)\psi\), taking
the sampled site first. The normalized operator is an effect. Its
values on \(\psi'\) and on the unit vector \(\psi\) differ by at most
\[
                 \norm{\psi'-\psi}\,(\norm{\psi'}+1).
\]
By \((\sqrt x-1)^2\le(x-1)^2\) on \(x\ge0\) and \eqref{eq:frame},
\(\E\norm{\psi'-\psi}^2\le(d-1)/M_1\), while
\(\E\norm{\psi'}^2=1\). Cauchy--Schwarz bounds the expected absolute
cost per input by \(2\sqrt{d/M_1}\). Sample for every local input.
Since the mean unnormalized payoff is the original payoff, some
normalized choice loses at most \(4\sqrt{d/M_1}\) in the chosen
direction. Repeat at the other site with the first fixed. The total
loss is at most \(8\sqrt{d/M_1}\le u\). This argument only needs to
preserve one signed payoff at a time.
\end{proof}

\subsection{One finite net for all tables}
\begin{claim}[Simultaneous net]\label{cl:net}
There are at most \(2^W\) choices of state and named measurements
fixed independently of the table such that every reduced strategy
has a representative within \(u\) in signed payoff, simultaneously
for all tables with nonempty classes, messages, events and signs.
\end{claim}
\begin{proof}
Pad the reduced family by zero effects to \(r_1\) entries. It is
represented by an isometry from dimension \(d\) to \(r_1\) whose
rows are the adjoints of the effect vectors. Its row names have
at most \(N^{Tr_1}\) possibilities. Use a \(u/12\)-net in operator
norm for each isometry and a \(u/12\)-net in Euclidean norm for the
initial unit vector. In a real normed space of dimension \(m\), a
maximal \(u/12\)-separated subset of the relevant part of the unit
ball has at most \((1+24/u)^m\) points, by disjoint balls of radius
\(u/24\). Choose centers in the sets themselves. The real ambient
dimensions are \(2r_1d\) and \(2d^2\), respectively. Counting the
names and the two sites' \(N\) inputs gives at most \(2^W\) joint
choices, fixed before the table.

For fixed names, apply the two local isometries to the vector and
test a diagonal event on the row indices. Changing the vector and
both isometries to net points changes the output vector in norm by
at most \(3u/12\) by telescoping. Hence the event probability changes
by at most \(u/2\) at each input and the signed payoff by at most
\(u\). This estimate is uniform in the table.
\end{proof}

Apply Claim~\ref{cl:lists} to the net of Claim~\ref{cl:net},
\(K\) messages and at most \(2^{(K+1)^T}\) marked events.
By \eqref{eq:rank-budget}
the failure probability is below one. The full event implies that
every class size \(n_i\) differs from \(N^2/K\) by at most \(uN^2/K\).
Writing \(\bar h=N^{-2}\sum_z h_z\), the normalized difference is
\[
 \frac{\sum_{z:D_z=i}h_z}{n_i}-\bar h
                 =\frac{S+(N^2/K-n_i)\bar h}{n_i}.
\]
Its absolute value for every net strategy is at most \(2u/(1-u)\le4u\).
Now let the strategy depend on the table. For each event and sign
Claims~\ref{cl:payoff} and~\ref{cl:net} add at most \(2u\), giving \(6u\).
Averaging over a mixture preserves the comparison with a uniform cell.

\subsection{Length, deterministic search and entropy}
\begin{proof}[Proof of Theorem~\ref{thm:rank}]
For \(u=1/n\), \(K=2^\ell\), choose
\begin{equation}\label{eq:rank-endpoint}
 \ell=\left\lfloor\frac{2n}{T+1}\right\rfloor-7\lceil\log n\rceil,
 \qquad d=\left\lfloor 2^{n(T-1)/(2(T+1))}\right\rfloor .
\end{equation}
Compute \(d\) by an integer root of order \(2(T+1)\) of
\(2^{n(T-1)}\). The ratio of \((K+1)^T\) to \(u^2N^2/K\) is
\(O_T(n^{2-7(T+1)})\). Moreover,
\[
 W=O_T(Nd^2 n^3),\qquad Nd^2\le 2^{2Tn/(T+1)},\qquad
 u^2N^2/K\ge n^5\,2^{2Tn/(T+1)} .
\]
Thus \eqref{eq:rank-budget} holds eventually, even rounding its
logarithms up. For \(0\le c<(T-1)/(2(T+1))\) the choice
\(d=\lfloor2^{cn}\rfloor\) leaves an exponential margin for the
net, so one can also take
\(\ell=\lfloor(2n-4\lceil\log n\rceil)/(T+1)\rfloor\).
Here \((K+1)^TK/(u^2N^2)=O_T(n^{-2})\). The converse already holds
for rank-one deterministic strategies.

For rational \(u\) and integer \(d\), enumerate tables with nonempty
classes in a fixed order. For a candidate table test all messages,
marked events and both signs of the difference. A witness reaching
\(7u\) in the chosen direction is described by real and imaginary
coordinates in \([-1,1]\) for a unit vector and all the local
list POVM effects on the two \(d\)-dimensional spaces. Use all
\(N^T\) outcomes per local input. Unit norm, Hermitian symmetry,
nonnegative principal minors and normalization are polynomial
equalities or weak inequalities. The signed payoff is a rational
polynomial in these coordinates.

To certify absence of witnesses, subdivide the coordinate box into
dyadic boxes. Use rational interval evaluation to eliminate any box
inconsistent with a constraint. If boxes survive to arbitrarily fine
scales, choose one point in a surviving box at each such scale.
Compactness gives a convergent subsequence. Polynomial interval
widths tend to zero, so the limit satisfies every weak constraint.
Thus a test with no witness eventually eliminates all boxes.
Advance all candidate searches
in a fixed interleaved order and take the first certified table.
The slack between \(6u\) and \(7u\) ensures termination whenever
\eqref{eq:rank-budget} holds. Use the dyadic sampling rule of
Section~\ref{sec:partitions} to obtain marked error at most \(8u\).
For the finitely many initial lengths where the rounded sufficient
test or positive length check fails, use direct storage. Writing out
even a single full table takes exponential space in \(n\).

For a pure state of any rank, let \(p_j\) be its squared Schmidt
coefficients in decreasing order and \(E\) their entropy. Beyond
\(d\), \(p_j\le1/(d+1)\), so
\[
          \sum_{j>d}p_j\le\frac{E}{\log(d+1)} .
\]
Truncating and renormalizing changes the state in trace distance
by the square root of the tail mass. Contractivity in both the real
and comparison experiments, followed by concavity of the square root
over an ensemble of mean entropy \(\bar E\), gives marked error at most
\begin{equation}\label{eq:entropy-tail}
                 8/n+2\sqrt{\bar E/\log(d+1)} .
\end{equation}
For \eqref{eq:rank-endpoint} the denominator inside the square root
is linear in \(n\). This proves the second assertion and the capacity
claim.
\end{proof}

\paragraph{Why arbitrary dimension remains open.}
Section~\ref{sec:dimension} needs a dimension-independent estimate.
The term of order \(Nd^2\log(1/u)/u^2\) in \(W\) already requires
\(d^2\log(1/u)=O_T(u^4N/K)\) in \eqref{eq:rank-budget}. Projecting
a maximally entangled vector of rank \(D\ge d\) onto a rank-\(d\)
local support gives squared norm at most \(d/D\). This bounds squared
overlap with every rank-\(d\) vector and normalized truncation attains it.
The error at a fixed cutoff can approach one, leaving unrestricted
balanced capacity between \(1/(2T)\) and \(1/(T+1)\).

\clearpage
\part{A horizon-independent rate with a public CRS}
\setcounter{section}{0}
\renewcommand{\thesection}{II.\arabic{section}}
\renewcommand{\theHsection}{comp.\arabic{section}}

\section{Computational security and the rate theorem}\label{sec:comp}
Parts~II and III share the computational experiment below, the LWE
parameters and the pad estimate. Here the public CRS is fresh.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\(\lambda,k,n\) & Security parameter, payload bits, bits per share\\
\(H,H_0\) & Overhead per share and original common header\\
\(L,d\) & Taylor order and terms per shifted inner product\\
\end{tabular}\end{center}

\begin{theorem}[Polynomial horizons]\label{thm:comp}
Assume decisional LWE against the class of quantum polynomial-time
(QPT) tests in Section~\ref{sec:assumption}. There is a classical
public-CRS code with perfect correctness, a deterministic public
decoder and one permanent death bit. For each polynomially bounded
\(k\ge1\), it stores a \(k\)-bit message in two shares of \(n=k+H\)
bits each, where
\begin{equation}\label{eq:overhead}
 H=4h^2+2hDc+D+hDM=O((\lambda\log\lambda)^3).
\end{equation}
It simulates the entire expanded record jointly with a retained
quantum reference in the experiment below. The same setup, code
and online simulator work for every polynomial \(T=T(\lambda,n)\).
For \(k=\lambda H\) the rate is \(1/2-1/(2(\lambda+1))\).
The conclusion extends to the efficient causal feedback interface
in Section~\ref{sec:feedback}.
\end{theorem}

\paragraph{Common computational experiment.}
Sample the public string \(P\) with fresh coins. The two strategies
may start with a joint polynomial-size quantum state entangled with
an external register \(R\). An arbitrary advice state is available
once, independent of the fresh setup and encoder coins. Efficient
preprocessing given \(P\) may select a classical message \(m\) and
distribute auxiliary systems before the encoding coins are used.
The same preparation is used in both worlds. \(R\) is untouched
throughout the execution. Neither final private workspace is observed.

At a live round the laboratories return classical shares by local
QPT instruments. Private memory persists, and each laboratory can
retain its original share and all submissions. The laboratories
cannot communicate. Initially we return only the survival signal.
All successful decodings continue, including replacements. A failure
gives \(\bot\) forever. The test receives \(P,R\) and the ordered
expanded answer vector. It may also receive \(m\). It sees neither
the submitted codewords nor the copy flags.

For every pair of strategies there is one QPT simulator for all
messages, preparations and QPT tests. Given \(P\) and the prescribed
laboratory systems it emits literals, \(\same\) and absorbing \(\bot\),
without receiving the message or any setup secret. For every such
test \(F\) the absolute difference of its acceptance probabilities on
\[
  (P,m,R,\Real(P,m))\qquad\text{and}\qquad
  (P,m,R,\Sim(P)[m])
\]
is negligible in \(\lambda\), averaging over setup. Brackets denote
external expansion. Literal equality with \(m\) leaves a literal
unchanged.

With survival feedback and fixed public inputs (including \(P\) and
schedules), one channel for the fixed strategies generates the template
from the supplied systems. Conditional independence of \(m\) follows if
their joint state is the same for all messages of positive conditional
probability. Joint independence of all simulator inputs from \(m\)
suffices for unconditional independence.
For example, set the first message bit to the first bit of \(P\) and
give constant private systems. Choosing exact returns or unequal
headers by that public bit reveals it through the first template symbol.
The joint comparison covers this correlation. With plaintext feedback,
earlier expanded replies can also influence later symbols.
Under the advice-bearing assumption this includes arbitrary fixed
message sequences, nonuniform circuits and polynomial quantum advice
of the stated form. Under the uniform-only assumption require uniform
efficient generation of the message, initial state, public length
and horizon schedules, setup-dependent preprocessing, strategies,
feedback rule and test. Equivalently one can give the reduction the
same explicitly permitted auxiliary inputs under a matching assumption.
A fixed nonuniform message sequence need not be uniformly generable.

\section{Parameters and assumption}\label{sec:assumption}
For each integer \(\lambda\ge16\), set
\[
\begin{aligned}
 r&=\lceil\log\lambda\rceil,& V&=2^r,& B&=V^2,\\
 w&=8r,& q&=2^w,& h&=\lambda w,\\
 c&=(\lambda+1)w,& M&=c+4\lambda,& a&=3h,\\
 d&=2a+4\lambda,& D&=d+a-1 .
\end{aligned}
\]
Write \(\mathbb Z_q=\mathbb Z/q\mathbb Z\) and \(|z|_q\) for
circular distance to zero. Residues have canonical \(w\)-bit
representations. Use fixed public orders of all rows, coordinates
and bits, and fixed field lengths. Matrices called uniform have
independent uniform entries.

Our sole computational premise is plain decisional LWE, the
indistinguishability of
\begin{equation}\label{eq:lwe}
         (A,As+e\bmod q)\qquad\text{and}\qquad(A,b),
\end{equation}
where \(A\) is uniform in \(\mathbb Z_q^{2h\times\lambda}\),
\(s\in\mathbb Z_q^\lambda\) and \(b\in\mathbb Z_q^{2h}\) are
independent uniform vectors, and the independent integer errors have
mass proportional to \(\exp(-z^2/(2V^2))\).
Use the matching QPT class, including instance-independent polynomial
quantum advice in the advice-bearing case. Each reduction uses one
copy. Project for fewer rows. The sample count, modulus and ratio
of modulus to noise are polynomial. In Regev's framework~\cite{Reg}
we assume precisely \eqref{eq:lwe}, with no auxiliary secret information.

The elementary margins used below are
\begin{align}
 M&\le2h,\qquad 4\lambda\le2h,\qquad
 2hB\le16V^4<q/4,\label{eq:bounds}\\
 \rho&=2^{1-B/2},\qquad
 1-2h\rho-(4hB+1)/q>1/2.\label{eq:margin}
\end{align}
They follow from \(w\ge32,\ r\le V,\ \lambda\le V,\ V\ge16\)
and \(q=V^8\).

\subsection{Bounded sampling from a fixed number of bits}
The stretch of a generator depends on the number of coins used for
its errors. Exact recovery must also hold for every possible draw.
Let \(L=4B\), \(x_z=z^2/(2V^2)\) and use integer weights
\[
 W_z=\left\lfloor 2^{4\lambda}\sum_{j=0}^{L}
                   \frac{(-x_z)^j}{j!}\right\rfloor\quad (|z|\le B),
 \qquad W_z=0\quad (|z|>B).
\]
The even Taylor polynomial overestimates \(\exp(-x_z)\) by at most
\((B/2)^{L+1}/(L+1)!\le(\exp(1)/8)^{L+1}<2^{-4\lambda}\).
This follows from the Taylor remainder and
\(t!\ge(t/\exp(1))^t\). Hence the weights are nonnegative, \(W_0>0\),
and division by \(2^{4\lambda}\) approximates each retained weight
within \(2^{-4\lambda}\). At \(B+j\), \(j\ge1\), the exponent
in absolute value is at least \(B/2+j\). The two omitted tails
sum to at most \(\rho\). The true normalizer is at least one,
so the triangle inequality before and after normalization bounds
one-coordinate total variation by
\(\delta=(2B+1)2^{-4\lambda}+\rho\).

For \(R_0\) coordinates and \(p\) fair bits interpreted as
\(u\in\{0,\ldots,2^p-1\}\), let \(\Samp(R_0,p)\) select the word
whose half-open lexicographic cumulative interval for the product of
normalized weights contains \(u/2^p\). Each interval's probability
changes by at most \(2^{-p}\). The distance from \(R_0\) independent
untruncated errors is therefore at most
\begin{equation}\label{eq:sampling}
     \operatorname{err}(R_0,p)=R_0\delta+(2B+1)^{R_0}2^{-p}.
\end{equation}
There is no need to enumerate the words. With \(S=\sum_z W_z\)
start at index \(\lfloor uS^{R_0}/2^p\rfloor\). With \(j\)
coordinates left the blocks have lengths \(W_z S^{j-1}\).
Subtract the preceding lengths of the selected block and divide by
its positive \(W_z\), rounding down. This gives the index for \(j-1\)
coordinates by subdivision into equal copies. The Taylor sums have
a common denominator dividing \((2V^2)^L L!\). All integers have
polynomial bit length and the computation is exact.

Use \(p_M=M(2r+2)+2\lambda\),
\(\eta_M=\operatorname{err}(M,p_M)\) and
\(\eta_G=\operatorname{err}(4\lambda,2h)\).

In particular
\[
 \eta_G=4\lambda\bigl[(2B+1)2^{-4\lambda}+2^{1-B/2}\bigr]
                   +(2B+1)^{4\lambda}2^{-2h}.
\]
Since \(2B+1\le 2^{2r+2}\), the grid terms are at most
\(2^{-2\lambda}\) and \(2^{-8(r-1)\lambda}\), respectively.
Both errors are negligible. All errors actually sampled in the code
have magnitude at most \(B\).

\section{A public pad and one-use authentication}\label{sec:pad}
\subsection{Stretching a private seed}
\label{sec:pad-stretch}
For a uniform \(G\in\mathbb Z_q^{4\lambda\times\lambda}\) define
\(F_G\) on \(a=3h\) bits. Parse \(h\) bits as the residue vector
\(s\) and use the remaining \(2h\) bits for \(\Samp(4\lambda,2h)\).
Output the \(4h\)-bit representation of \(Gs\) plus this error
vector modulo \(q\). By projection of \eqref{eq:lwe} and
\eqref{eq:sampling}, for a uniform seed the pair \((G,F_G(\mathrm{seed}))\)
can be replaced by \(G\) and \(4h\) fresh bits at cost one LWE
advantage plus \(\eta_G\).

Starting with an \(a\)-bit state \(u\), repeatedly apply \(F_G\),
retain the first \(a\) bits as state and append the last \(h\) bits
to the pad. Truncate to \(k\) bits after \(J=\lceil k/h\rceil\)
steps to obtain \(\Pad_G(u)\).
\begin{lemma}[Private seed]\label{lem:pad}
With uniform \(G\) and a private uniform initial state independent
of \(G\) and all remaining inputs, used only through this pad,
the cost of replacing the pad by a uniform word is at most
\begin{equation}\label{eq:pad}
                     J(\Adv_G+\eta_G).
\end{equation}
The bound holds with public \(G\), including efficient continuation
given \(G\), and with a fresh independent \(G\) kept private.
\end{lemma}
\begin{proof}
In hybrid \(j\) the first \(j\) applications use independent
uniform strings. The next input state is uniform and independent
of the visible prefix. Sample \(j\) blocks, split the challenge
into the next state and block, and compute the suffix with the same
\(G\). This needs no challenge seed and permits other public evaluations.
For private \(G\) the reduction uses the same challenge matrix
internally and withholds it from the test.
\end{proof}
Here and below \(\Adv\) refers to tests of \eqref{eq:lwe} as specified
in Section~\ref{sec:return}. We establish independence before using
Lemma~\ref{lem:pad}.

\subsection{Fixed-length compression}
Let \(U\in\mathbb Z_q^{2h\times\lambda}\) be an independent uniform
matrix. For a \(2h\)-bit column \(z\), let \(f_U(z)\) be the \(h\)-bit
representation of \(U^\top z\bmod q\). For a fixed positive input
length, split into \(h\)-bit blocks, padding the last with zeros.
Start at \(0^h\) and apply \(f_U\) to the chaining value concatenated
with the next block. Denote the result by \(\Hash\). All comparisons
are between inputs of equal fixed length. Two different inputs with
equal hash give a compression collision. Working backwards, equal
inputs to a last call give both equal last blocks and equal preceding
chaining values. Continuing until the first different inputs to a
common output proves the claim.

For completeness the collision-resistance reduction uses only
\eqref{eq:lwe}. Withhold the challenge column \(b_*\), and use
the matrix \(U\) to run a procedure producing a classical collision.
On a verified collision \(z,z'\), \(v=z-z'\) has some unit entry
and \(U^\top v=0\bmod q\). Use the test for a verified collision
and \(|v^\top b_*|_q\le2hB\). For the LWE distribution this condition
holds whenever all errors are bounded, with conditional probability
at least \(1-2h\rho\) since the column was withheld. For a uniform
column the conditional probability is \((4hB+1)/q\) by the unit
entry. Thus the collision probability is at most twice the
corresponding advantage by \eqref{eq:margin}. The procedure
runs once with its allowed auxiliary state.

\subsection{Authenticating the unsigned pair}
Use a Lamport one-time signature~\cite{Lam} on the digest. Independently
sample \(2h\) uniform \(2h\)-bit strings \(z_{i,b}\), \(1\le i\le h\),
\(b\in\{0,1\}\). The verification key \(\vk\) lists all their
images under \(f_U\). To sign \(W\), reveal \(z_{i,\Hash(W)_i}\)
for each \(i\). Verification checks every image against the indicated
slot of \(\vk\). Both \(\vk\) and the signature occupy \(2h^2\)
bits. Set \(\tau=\Hash(\vk)\).

\begin{claim}[One signed string]\label{cl:signature}
Suppose the string signed once depends on \(\vk\), public data
and independent coins, with no other use of the signing secrets.
The appearance in a polynomial list of a verified different pair
\((\vk',W')\) with \(\Hash(\vk')=\tau\) implies a compression
collision except with probability at most
\begin{equation}\label{eq:slot}
                              2h\,2^{-h}.
\end{equation}
\end{claim}
\begin{proof}
Indeed take the first such pair. A different key gives a hash
collision, as do distinct strings of the same digest under a fixed key.
Otherwise take the first differing digest bit. Its signature component
and the unrevealed honest secret in that slot give a compression
collision unless they are the same string.

For each possible slot fix the other secrets, \(U\), independent
coins and initial resources. Given its image, the decision whether
that slot is unrevealed is fixed. On the unrevealed branch all data
available to the procedure depend on the secret only through this
image. For one image the probabilities of selecting the slot and
outputting each of its possible preimages sum to at most one, also
for a quantum procedure with classical output. There are at most
\(2^h\) images for \(2^{2h}\) equally likely secrets. Sum the resulting
\(2^{-h}\) bound over the slots. Uniqueness of a signature on the
original pair is unnecessary.
\end{proof}

\section{Two distributions of commitment keys}\label{sec:commit}
A commitment key \(P_0=[A\mid b]\) has \(M\) rows and
\(\lambda+1\) columns. In binding mode choose \(A,s\) uniformly,
draw \(e\) by \(\Samp(M,p_M)\), and set \(b=As+e\bmod q\).
In hiding mode choose \(P_0\) uniformly. By \eqref{eq:sampling}
and projection the distinguishing cost is one LWE advantage plus
\(\eta_M\), including any efficient continuation given the key.

Commit to a bit \(u\) using a uniform binary column \(l\) of length
\(M\) by the Regev encryption rule with revealed opening coins,
\begin{equation}\label{eq:com}
 \Com(P_0,u,l)=(A^\top l,b^\top l+u q/2)\bmod q .
\end{equation}
An opening is \(u,l\). The entry occupies \(c\) bits. For a binding
key each valid opening of \((v,t)\) satisfies
\begin{equation}\label{eq:binding}
 t-s^\top v=u q/2+e^\top l\bmod q,\qquad |e^\top l|\le MB<q/4 .
\end{equation}
Rounding to the nearer of \(0,q/2\) on the circle recovers the
unique bit, breaking ties on invalid strings toward zero. This
holds for every opening, regardless of how it was chosen.
There may be many opening columns for that bit. The decoder never
needs \(s\), and errors are not accumulated between calls.

For fixed \(P_0\) let \(\beta(P_0)\) be the distance in total
variation from uniform of \(P_0^\top l\) for fresh uniform \(l\).
A shift by a fixed vector preserves this distance. In hiding mode,
\begin{equation}\label{eq:hiding}
          \E\beta(P_0)\le\tfrac12\sqrt{2^{c-M}}=2^{-2\lambda-1}.
\end{equation}
Two different binary columns differ by a unit in some coordinate.
Hence their images under a uniform matrix agree with probability
\(2^{-c}\), also over this power-of-two modulus. Two independent
uniform columns are identical with probability \(2^{-M}\). Subtracting
\(2^{-c}\) from the resulting average collision probability bounds the
mean squared Euclidean distance to uniform by \(2^{-M}\). Apply
Cauchy--Schwarz over the \(2^c\) outputs and the matrix.

Take independent keys \(P_{i,b}\) for \(1\le i\le h\) and
\(b=0,1\). Real setup uses binding mode everywhere. An array for
a \(D\)-bit vector \(X\) at tag \(\tau\) contains \eqref{eq:com}
for every bit \(X_j\) in every row \(i\) under \(P_{i,\tau_i}\),
with independent \(l_{i,j}\). All rows must open to the same \(X\).

In a proof distribution for an honest tag \(\tau_0\), the keys
\(P_{i,\tau_{0,i}}\) are hiding and the others binding. Every
\(\tau\ne\tau_0\) has a first differing position and its row is
binding. Equation~\eqref{eq:binding} in this one row determines
every bit of both vectors in a valid header. This works simultaneously
for all such tags.

\section{The balanced code}\label{sec:balanced}
For \(D\)-bit vectors \(X,Y\) define
\begin{equation}\label{eq:shift}
 K(X,Y)_j=\sum_{i=0}^{d-1}X_iY_{i+j}\pmod 2,\qquad 0\le j<a .
\end{equation}
The last shift uses index \(D-1\). The final \(a-1\) bits of \(X\)
are unused by this formula and are committed to keep lengths identical.

\paragraph{Setup.}
Publish \(P=(U,G,(P_{i,b})_{i,b})\) with independent binding keys
and independent uniform \(U,G\). Discard all secrets. The public
string has \(2h^2+4\lambda h+2hMc\) bits, independent of \(k,T\).

\paragraph{Encoding.}
Generate the signing key and \(\vk\) and set \(\tau_0=\Hash(\vk)\).
Choose independent uniform \(D\)-bit \(X,Y\) and form arrays
\(C_X,C_Y\) with fresh opening lists \(l_X,l_Y\) at \(\tau_0\).
Set
\[
 \begin{aligned}
 C&=m\xor\Pad_G(K(X,Y)),& W&=C\concat C_X\concat C_Y,\\
 \sigma&=\mathsf{Sign}(W),& H_0&=(\vk,W,\sigma).
 \end{aligned}
\]
Return the shares \((H_0,X,l_X)\) and \((H_0,Y,l_Y)\).

\paragraph{Decoding.}
While live, check lengths, equality of the two complete headers
and the signature on \(W'\) under the header's own \(\vk'\).
Use \(\Hash(\vk')\) to select the commitment keys and verify all
left openings against the first array and right openings against
the second. Failure at any check returns permanent \(\bot\).
On success output
\begin{equation}\label{eq:decode}
                  C'\xor\Pad_G(K(X',Y'))
\end{equation}
and continue. The zero word is a valid message. No extra plaintext
validity test is used.

Every honest choice of coins passes, and the two pads cancel.
Counting the verification key and signature, both arrays, one vector
and one opening list gives \(2h^2+2h^2+2hDc+D+hDM\) extra bits
per share as in \eqref{eq:overhead}. The algorithms run in polynomial
time for polynomial \(k\).

\section{Online simulation and authentication}\label{sec:template}

Let \(\mathcal B_b\) encode an auxiliary \(b\) honestly under real setup.
Run both strategies once, preserving their systems and memory. At each live call
\begin{enumerate}
\item Perform every length, header, signature and opening check.
Any failure gives permanent \(\bot\).
\item At the original tag \(\tau_0\), require
\((\vk',W')=(\vk,W)\). On equality emit \(\same\) and signal
survival. On inequality give permanent \(\bot\).
\item At any other tag emit the literal \eqref{eq:decode} and
signal survival.
\end{enumerate}
The online simulator samples an independent uniform \(k\)-bit dummy
\(b\) once and runs \(\mathcal B_b\) given \(P\), without the horizon,
setup secrets or a message oracle. It never tests plaintext equality
with \(b\). Here \(\same\) requests external expansion and can occur
even when the submitted codeword differs from the original.
Use the same external expansion \([m]\) throughout.
The real record on \(m\) and \(\mathcal B_m[m]\) agree until a
verified different \((\vk',W')\) at tag \(\tau_0\) passes all
checks. Indeed, in real setup \eqref{eq:binding} forces the original
vectors for the original unsigned pair, even with a new signature
or new opening coins. The different-tag rules coincide.
Until the first exception each history indexes the same subnormalized
joint state. Its exceptional continuations can change a test probability
by at most their total mass, without coupling measurements across runs.
Run the real experiment and record the first such pair if any.
The other setup components and the preparation can be simulated given
\(U\), and the signing secrets enter the laboratory inputs only through
the verification key and the single signature. The compression bound
and Claim~\ref{cl:signature} give cost at most
\begin{equation}\label{eq:sig}
                   E_{\rm sig}=2\Adv_{\rm hash}+2h\,2^{-h}.
\end{equation}
Selection takes place in that execution. No guess of the round or
rewinding of a laboratory is needed.

\subsection{Hybrid comparison for both setups}\label{sec:paths}
Charge \eqref{eq:sig} once. Follow the public path below for each
of \(b=m\) and the independent dummy, always testing the verified
unsigned pair at the original tag. Both paths end at \(\mathcal W\).
The plain path in Part~III uses one key switch. The last column
indicates whether the destination has an efficient sampler.
\begin{center}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Transition & Change & Cost & Method & Efficient\\
\midrule
\(\Real\to\mathcal B_m\) & Classify replies & \(E_{\rm sig}\) & QPT & Yes\\
\(\mathcal B_b\to\mathcal L_b\) & Original-tag rows & \(E_{\rm keys}\) & QPT & Yes\\
\(\mathcal L_b\to\mathcal U_b\) & Arrays, conditional openings & \(E_{\rm arr}\) & Statistical & Not assumed\\
\(\mathcal U_b\to\mathcal V_b\) & Honest pad seed & \(T2^{-2\lambda}\) & Statistical & Not assumed\\
\(\mathcal V_b\to\mathcal I_b\) & Restore opening generation & \(E_{\rm arr}\) & Statistical & Yes\\
\(\mathcal I_b\to\mathcal W\) & Honest pad & \(J(\Adv_G+\eta_G)\) & QPT & Yes\\
\midrule
Zero CRS, step 1 & Independent original key & \(B_T\) & Statistical & Yes\\
Step 2 & Header equality rule & \(T\lceil k/V\rceil/2^V\) & Statistical & Yes\\
Step 3 & Honest pad & \(J(\Adv_G+\eta_G)\) & QPT & Yes\\
\bottomrule
\end{tabular*}
\end{center}
Only statistical comparisons use conditional openings. The totals
for public and zero setup, respectively, up to negligible index rounding, are
\begin{equation}\label{eq:total}
 E_{\rm sig}
 +2\left(E_{\rm keys}+2E_{\rm arr}+T2^{-2\lambda}
                                   +J(\Adv_G+\eta_G)\right).
\end{equation}
\begin{equation}\label{eq:plain-total}
           B_T+\frac{T\lceil k/V\rceil}{2^V}
                       +J(\Adv_G+\eta_G).
\end{equation}
The second uses \(b\) for a key length, with \(B_T\) given by
\eqref{eq:plain-switch}. All enumeration of keys is confined to the proof.

\section{Changing the rows at the original tag}\label{sec:hybrid}
\paragraph{Selecting the keys.}
Draw \(U\) and the signing key first in \(\mathcal B_b\), reordering
independent draws. This fixes \(\tau_0\) before drawing commitment
keys. Keep \(\vk\) private until encoding. Preparation still follows
the complete \(P\). Change \(P_{i,\tau_{0,i}}\) to hiding one row at
a time, obtaining \(\mathcal L_b\) at cost
\begin{equation}\label{eq:keys}
                  E_{\rm keys}=h(\Adv_{\rm keys}+\eta_M).
\end{equation}
At row \(i\) sample \(U\), the signing key, \(G\) and all other keys
in their current modes. Insert the independent challenge at
\((i,\tau_{0,i})\), prepare, draw the remaining encoding coins, run the strategies,
template rule and test. LWE is within \(\eta_M\) of binding and uniform
gives the next hybrid exactly. The rule needs no secret or binding
at the original tag.
\paragraph{Replacing the original arrays.}
In \(\mathcal L_b\) postpone sampling the opening columns.
Fix \(P\), the signing key and hence \(\tau_0\).
Given \(X,Y\) and the arrays, every column is uniform on its own
fiber of \eqref{eq:com}. These conditional laws factor since the
initial columns are independent and their constraints separate.
On an empty fiber use the zero column, a convention relevant only
after the next replacement.

Replace both original arrays by independent uniform bit strings,
extend by the same conditional opening rule, and sign the resulting
\(W\) as usual. Denote the mathematical experiment by \(\mathcal U_b\).
The statistical cost is at most
\begin{equation}\label{eq:arrays}
                       E_{\rm arr}=2hD\,2^{-2\lambda-1}.
\end{equation}
For fixed keys and \(X,Y\) the product distance is at most
\(2D\sum_i\beta(P_{i,\tau_{0,i}})\) uniformly in the bits. Given
\(U\) and the signing key these matrices have the hiding law.
Average \eqref{eq:hiding} over setup even when preparation uses \(P\).
Conditional openings and the rest of the run extend both laws by
one channel, preserving the bound with a reference. Independent reuse
of the old coins would lose the joint law.
At fixed arrays and public data these conditional samplers are local,
depending on \(X\) alone on the left and \(Y\) alone on the right.

\section{A statistical estimate for the joint record}\label{sec:prefixcomp}
In \(\mathcal U_b\), replace the seed used \emph{only} to form
the honest \(C\) by an independent uniform \(a\)-bit word, obtaining
\(\mathcal V_b\). Every different-tag answer still uses the actual
submitted vectors in \eqref{eq:decode}.

\begin{proposition}\label{prop:prefixcomp}
For every effect testing the complete expanded record and \(R\),
the absolute difference in its acceptance probabilities in
\(\mathcal U_b[m]\) and \(\mathcal V_b[m]\) is at most
\begin{equation}\label{eq:joint}
                   T(2^a-1)2^{-d/2}\le T2^{-2\lambda}.
\end{equation}
\end{proposition}

\subsection{What a matched header determines}
Fix the setup with the binding secrets, signing key, uniform arrays,
\(m,b\) and the preparation's classical data. For a sequence \(p\)
of common headers passing the public signature and template checks,
write \(z(p)\) for the expanded prefix. At the original tag the
verified unsigned pair must be the original one, giving \(m\).
For each other tag, \eqref{eq:binding} in its first differing row
determines every bit of both vectors and thus \eqref{eq:decode},
regardless of opening coins. Use the same rounding on impossible
prefixes. Even for repeated headers \(z(p)\) is consistent under
truncation. We next bound the correlation of the seed indicator
with such prefixes, then sum over candidates.

\subsection{A binary character estimate}
For independent uniform \(D\)-bit \(x,y\), any nonzero binary
\(a\)-vector \(v\), and Hilbert vectors \(p_x,q_y\) of norm at most
one, we have
\begin{equation}\label{eq:phase}
 \left|\E_{x,y}(-1)^{v\cdot K(x,y)}\ip{p_x}{q_y}\right|
          \le 2^{-d/2}.
\end{equation}
Indeed the exponent is \(L_v(x)\cdot y\), where \(L_v(x)\) is
the coefficient vector of the binary polynomial product of the
first \(d\) bits of \(x\) with \(v\), fitting in \(D=d+a-1\)
positions. The earliest nonzero coefficient in a product is the
product of the earliest nonzero coefficients. Thus this map has
rank \(d\). By Cauchy--Schwarz in \(y\) the square is bounded by
\[
 \E_y\left\|\E_x(-1)^{L_v(x)\cdot y}p_x\right\|^2
 =\E_{x,x'}\ind_{\{L_v(x)=L_v(x')\}}\ip{p_x}{p_{x'}}
 \le\Pr[L_v(x)=L_v(x')]=2^{-d}.
\]
Here the primed sample is independent and the equality uses
orthogonality in \(y\). Expanding the indicator of any \(a\)-bit
word \(u\) in characters gives
\begin{equation}\label{eq:indicator}
 \left|\E_{x,y}\bigl(\ind_{\{K(x,y)=u\}}-2^{-a}\bigr)
                       \ip{p_x}{q_y}\right|
       \le 2^{-a}(2^a-1)2^{-d/2}.
\end{equation}
The vectors may depend on the chosen \(u\).

\subsection{Matched histories}
With the data fixed above, purify the initial laboratories and \(R\)
to \(\psi\), keeping any extra register inert. The remaining
\(x,y\) are independent uniform words. For a candidate \(u\), form
the honest ciphertext using \(u,b\), then sign to obtain the header.
Keep this header fixed without conditioning \(x,y\) on
\(K(x,y)=u\). Each laboratory's remaining inputs can now be sampled
from its own variable. Absorb the local conditional opening coins
into the corresponding instrument.

For each admissible \(p=(H_1,\ldots,H_t)\) above, run each local
process through \(t\) with survival after every earlier call. Let
\(A_p^x,B_p^y\) be its effects for that sequence and passing all
its own opening checks. Then
\begin{equation}\label{eq:local}
       \sum_p A_p^x\le I,\qquad \sum_p B_p^y\le I .
\end{equation}
Compose outcome maps in time order including memory, sum compatible
private histories and apply the adjoint to the identity. Histories
are disjoint across \(p\), and the unrestricted sum preserves trace.
This uses no commutation within a site. Survival with \(p\) has effect
\(A_p^x\otimes B_p^y\). Indeed every live path passes both tests and
conversely every such pair of histories has common headers, valid
openings and the specified feedback at every step, so their sums
factor. With reference observable \(Q\) the contribution is
\[
           \langle\psi|A_p^x\otimes B_p^y\otimes Q|\psi\rangle .
\]

\subsection{The absorbing suffix}
Apply \eqref{eq:stop} to the expanded record. For parent \(p^-\)
use \(Q_p=E_{\overline{z(p)}}-E_{\overline{z(p^-)}}\), a Hermitian
contraction. Repeated literals, including \(0^k\), count at each depth.
For fixed \(u,x,y\) the acceptance probability is consequently
\(e_0+\sum_{t=1}^T g_{t,u}(x,y)\), where \(e_0\) is the initial
all-\(\bot\) expectation, independent of \(x,y,u\), and
\begin{equation}\label{eq:matching}
 g_{t,u}(x,y)=\sum_{|p|=t}
       \langle\psi|A_p^x\otimes B_p^y\otimes Q_p|\psi\rangle .
\end{equation}
No test of a failed pair of private submissions or conditioning on
survival has entered this expression.

\subsection{A bound independent of the number of histories}
\begin{proof}[Proof of Proposition~\ref{prop:prefixcomp}]
For fixed \(t,u\) form the orthogonal sums
\[
 p_x=\bigoplus_p(A_p^x\otimes I\otimes I)\psi,\qquad
 q_y=\bigoplus_p(I\otimes B_p^y\otimes Q_p)\psi .
\]
Their inner product is \eqref{eq:matching}. Each squared norm is
at most one by \eqref{eq:local}, since \(A^2\le A\) for an effect
and \(Q_p^2\le I\). The number of matching prefixes does not enter.

The difference at step \(t\) is the difference between using
\(K(x,y)\) and averaging over \(u\), namely
\[
      \sum_u\E_{x,y}\bigl(\ind_{\{K(x,y)=u\}}-2^{-a}\bigr)
                              g_{t,u}(x,y).
\]
Apply \eqref{eq:indicator} for each \(u\), sum over the \(2^a\)
candidates and then over \(t\). Since \(d/2=a+2\lambda\),
this gives \eqref{eq:joint}. Averaging the fixed data completes
the proof. The direct sums bound scalar probabilities. There is
no algorithmic evaluation of the laboratories on multiple seeds.
\end{proof}

\section{Returning to efficient experiments}\label{sec:return}
Keep the independent seed in \(\mathcal V_b\) but restore ordinary
commitments to \(X,Y\) under the selected hiding rows with fresh
opening coins. Reversing \eqref{eq:arrays} costs \(E_{\rm arr}\).
The resulting \(\mathcal I_b\) is efficient and its private seed
is independent of the vectors, arrays and opening lists.
Apply \eqref{eq:pad} only to the original ciphertext. The reduction
uses its challenge \(G\) in the public string and samples the other
keys in their specified modes. After preparation it draws \(X,Y\)
and the arrays, forms \(C\) by XOR with the current hybrid pad,
signs \(W\), and runs the template process and test. Different-tag
answers use the public algorithm with that same \(G\). The last
pad is uniform, so \(C\) can be sampled uniformly. Call this endpoint
\(\mathcal W\). The use of \(b\) has disappeared and the expansion
\([m]\) remains unchanged on both paths.

Each advantage refers to ordinary tests of \eqref{eq:lwe} with the
cost of preparation, a single execution and the final test included.
In the nonuniform case a maximizing hybrid index can be fixed as
advice. In the uniform case take the average signed difference in
each telescoping family. A uniform reduction chooses an index
uniformly, with negligible rounding error using polynomially many
bits. Its signed expectation is the endpoint difference divided
by the number of transitions, up to the stated sampling errors.
Use the larger path bound for each advantage in \eqref{eq:total}.
All factors are polynomial. Each explicit statistical error is
negligible, proving Theorem~\ref{thm:comp} for survival feedback.

\section{Online plaintext feedback and the rate}\label{sec:feedback}
\subsection{The interactive comparison}
After each success return a specified public polynomial-time causal
function of the expanded prefix, public data and independent public
coins. Total time and communication must be polynomial. This includes
the latest plaintext or the full prefix. The ideal interface immediately
expands \(\same\) and sends feedback to the simulator, which forwards
it without flags. One simulator serves all messages. Feedback can
make later template symbols depend on \(m\), precluding a general claim of
a message-independent law drawn in advance.
The reductions know \(m\) from preparation and can expand and answer
online. For the statistical step fix the public coins. After each local
header prefix \(p\) use the reply computed from \(z(p)\), continuing
arbitrarily on inadmissible paths. Binding secrets are constants of
this analysis only. Prefix consistency gives one tree of local maps
per site and hence \eqref{eq:local}. On matching valid paths the replies
are the actual ones, so \eqref{eq:matching} and the direct sum bound
apply. Average the coins for \eqref{eq:total}.

\subsection{Storage and the premise of the converse}
The rate \(\frac{k}{2(k+H)}=\frac12-\frac{H}{2(k+H)}\) is at least \(1/2-\xi\)
for \(0<\xi<1/2\) and \(k\ge\lceil(1-2\xi)H/(2\xi)\rceil\).
Taking \(k=\lambda H\) works simultaneously for all polynomial
horizons. Charging the \(O(H)\)-bit CRS once preserves the limit.
For scale, at \(\lambda=16\), \(h=512,\ c=544,\ M=608,\ a=1536,\ d=3136\)
and \(D=4671\), giving \(H=4\,057\,125\,439\) bits per share.

In any supported real setup, one share fixes the header, both arrays
and the selected keys. By \eqref{eq:binding} every accepted completion
has the same vectors and plaintext, despite possible multiple openings.
Both maximum counts in \eqref{eq:d1} are one. Distinct honest supports
therefore have disjoint projections on either share, ruling out statistical
one-share secrecy. For a fixed table \eqref{eq:ordinary} would imply
\(\eps\ge(2^k-2)/(2(2^k-1))\) by \eqref{eq:d1}. That proof uses
unrestricted support tests and \eqref{eq:d2} uses arbitrary partitions.
Our efficient tests average over fresh setup. No guarantee conditional
on an arbitrary CRS follows.

\clearpage
\part{Plain-model security for a prescribed horizon}
\setcounter{section}{0}
\renewcommand{\thesection}{III.\arabic{section}}
\renewcommand{\theHsection}{plain.\arabic{section}}

\section{A balanced code without setup}\label{sec:plain}

Without a public binding row the common header carries only
a ciphertext and polynomial tag. We must also account for the keys
determined by changed word pairs.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\(L,T,d\) & Prescribed budget, actual horizon, candidate original key\\
\(H,H_*,H_0\) & Header, overhead per share, extractor row length\\
\(b,pL\) & Key length and length of one local report\\
\end{tabular}\end{center}

\begin{theorem}[Zero CRS for a prescribed budget]\label{thm:plain}
Assume the two distributions in \eqref{eq:lwe} are indistinguishable
to the quantum polynomial-time class of Section~\ref{sec:assumption}.
Then for each prescribed polynomial budget \(L(\lambda)\ge1\)
there is a uniform plain-model code for classical messages with
two \(n\)-bit shares, perfect correctness, a deterministic public
decoder and rejection as the only stopping condition. The code
uses zero CRS bits. Its rate is
\[
             \frac{k}{2n}=\frac{\lambda}{2(\lambda+1)}
                         =\frac12-\frac1{2(\lambda+1)} .
\]
One code and one online simulator at the lengths chosen from
\((\lambda,L)\) serve all \(T\le L(\lambda)\). They give computational
indistinguishability of the full expanded record jointly with a
retained quantum reference, including the efficient causal plaintext
feedback of Section~\ref{sec:feedback}. The block length grows with
\(L\).
\end{theorem}

Use Sections~\ref{sec:comp} and~\ref{sec:feedback} with \(P\) omitted.
The efficiently specified integer \(L\) is a public length parameter.
It does not bound the degree of a test's running time. Prepare \(m\),
the two laboratories and untouched \(R\) jointly before the independent
encoder coins. Keep the same one-copy advice and uniform-generation
requirements. Only statistical comparisons fix classical choices.
Even full plaintext feedback hides copy flags and submitted words,
unlike the changed-word oracle of~\cite[Definition~3]{DK}. The
simulator receives the laboratory systems and replies, with no
separate input of \(m\).

\subsection{A private matrix and a short authentication key}
Use \(\lambda\ge16\) and all parameters of Section~\ref{sec:assumption}
unchanged as \(L\) varies. The private \(4\lambda^2w+3h\) bits of
\(s_*=(G,u)\) encode \(G\in\mathbb Z_q^{4\lambda\times\lambda}\)
and the \(3h\)-bit state \(u\). Write \(\Pad(s_*)=\Pad_G(u)\).
No matrix is sent. Lemma~\ref{lem:pad} with \(J=\lceil k/h\rceil\)
and \(\eta_G=\operatorname{err}(4\lambda,2h)\) applies only after
the original seed is independent uniform and used solely through the pad.

Set the integer lengths by
\begin{equation}\label{eq:plain-lengths}
\begin{aligned}
 b&=4\lambda^2w+3h+2V,\\
 p&=\text{least power of two at least }\max\{4096,128(L+1)(b+1)\},\\
 N_0&=p^{24},\qquad H_*=N_0+V,\qquad
 k=\lambda H_*,\qquad n=(\lambda+1)H_* .
\end{aligned}
\end{equation}
Here \(b\) counts all key bits. For \(\lambda=16,L=2\) this gives
\(b=34\,336\), \(p=2^{24}\), \(N_0=2^{576}\) and \(n=17(2^{576}+16)\)
bits per share at rate \(8/17\). Security is asymptotic.

Parse a \(b\)-bit key \(D=(s_*,\alpha,\beta)\) into the generator
seed and two elements of \(\F_{2^V}\). Split a \(k\)-bit ciphertext
\(C\) into \(m_C=\lceil k/V\rceil\) consecutive \(V\)-bit blocks
\(c_1,\ldots,c_{m_C}\), padding only the last with zeros. Define
\begin{equation}\label{eq:plain-auth}
               \Auth_D(C)=\beta+\sum_{i=1}^{m_C} c_i\alpha^i .
\end{equation}
For uniform \(D\), given \(s_*\), a ciphertext generated independently
of the two authentication words, and its tag, \(\alpha\) remains
uniform. A prescribed tag on a different \(C'\) gives a nonzero
polynomial equation in \(\alpha\) of degree at most \(m_C\).
The positive starting exponent and fixed string length ensure that
at least one nonconstant coefficient differs. Its success probability
is at most \(m_C/2^V\). A different tag on the same \(C\) always fails.

\subsection{Encoding, decoding and online simulation}
Section~\ref{sec:short} specifies a deterministic map
\(F:\bits^{N_0}\times\bits^{N_0}\to\bits^b\).
The encoder draws independent uniform \(X,Y\in\bits^{N_0}\) and sets
\[
 \begin{aligned}
 D&=F(X,Y)=(s_*,\alpha,\beta),\qquad C=m\xor\Pad(s_*),\\
 H&=(C,\Auth_D(C)),\qquad
 \text{shares}=\bigl((H,X),(H,Y)\bigr).
 \end{aligned}
\]
To decode, check the lengths and exact equality of the two headers.
On the submitted pair \((H',X'),(H',Y')\), recompute
\(D'=F(X',Y')\), verify the tag in \(H'\) on its ciphertext \(C'\)
using \(D'\), and return \(C'\xor\Pad(s_*')\) on success.
Every failed check gives permanent rejection. The public decoder
stores only the death bit. It never compares with an original word.
Every possible honest encoding passes and decrypts to \(m\).
Each share occupies \(k+V+N_0=n\) bits.

The simulator draws \(X,Y\) as above and an independent uniform
header \(H\) of \(k+V\) bits. It supplies the resulting shares to
the laboratories and retains all private states across calls.
Check formatting and agreement of the submitted headers on every
live call. On failure emit absorbing \(\bot\). Otherwise use the
following rule.
\begin{enumerate}
\item If \((X',Y')=(X,Y)\), emit \(\same\) for \(H'=H\) and
absorbing \(\bot\) for any other header.
\item If at least one word changed, run the real decoder, emitting
the literal answer or absorbing \(\bot\).
\end{enumerate}
Thus \(\same\) marks the exact original pair internally. The interface
expands it immediately and the simulator forwards the causal reply.
It never enumerates histories or keys.

\section{From matching trials to the simulator}\label{sec:trial}
We first state the extraction property used to compare headers
and prove it in Section~\ref{sec:short}.

\begin{proposition}[Changed keys and one local report]\label{prop:short}
Let \(X,Y\) be independent uniform \(N_0\)-bit words independent
of the initial systems. Two noncommunicating instruments on their
respective inputs produce \(L\) local words apiece. Let \(\mathcal B\)
contain the entire right residual system, its classical data and
\(R\), together with the following classical information.
\begin{itemize}
\item Keep both local word equality flags at each position.
\item Keep \(F(X'_j,Y'_j)\) at every changed position and \(0^b\)
at every unchanged one.
\item Keep any one \(pL\)-bit classical report on the left instrument's
local data.
\end{itemize}
For the map in Section~\ref{sec:short}, \(D=F(X,Y)\) satisfies
\begin{equation}\label{eq:short}
 \Delta(\rho_{D\mathcal B},U_b\otimes\rho_{\mathcal B})
                          \le\delta_*=2^{-p/2}.
\end{equation}
The instruments may use public constants fixed independently of
\(X,Y\).
\end{proposition}

\subsection{Switching the original key}
\begin{claim}[Switching the original key]\label{cl:switch}
In an intermediate experiment draw an independent uniform \(b\)-bit
\(D\) for the original header and for checking and decoding replies
on the exact original words \(X,Y\). Still use \(F\) on every changed
pair. For any test of the expanded record and \(R\), the absolute
difference from the real experiment is at most
\begin{equation}\label{eq:plain-switch}
 B_T=\sum_{t=1}^{T}2^{(t+1)b}\bigl(2\delta_*+2\cdot2^{-p}\bigr).
\end{equation}
\end{claim}

\begin{proof}
Fix the classical preparation and public coins, leaving the conditional
quantum systems intact. In \eqref{eq:stop} the all-rejection terms
cancel. We evaluate each successful prefix difference on the right
trial history with its reference substate.

\paragraph{Local trial paths.}
At a success depth \(t\), sum over \(b\)-bit strings \(d,e_1,\ldots,e_t\).
These indices stand for the original key and the effective keys used
by the decoder. For each fixed list run two local processes.
\begin{enumerate}
\item Both use the fixed original header determined by \(m,d\).
Each starts with its own word and prescribed initial laboratory.
\item At round \(j\) each laboratory produces its submission and
computes a trial answer from its \emph{own} submitted header using
\(e_j\). It verifies the tag and decrypts locally. On a valid trial
prefix it computes the prescribed causal reply. A failed local check
or malformed string may be continued arbitrarily. Record a malformed
submission by an invalid header symbol and a dummy word. Pad the
lists after \(t\) up to \(L\).
\item In the joint prefix test require \(D=d\). Use the flags to
require \(e_j=d\) for unchanged words and \(e_j\) equal to the
reported changed key otherwise. Require well-formed, matching
headers and success throughout the prefix. Evaluate the effect
difference using the right trial history.
\end{enumerate}
No local operation in this trial depends on the other side's flag.
On a matching successful prefix, induction shows that trial replies
are precisely the live replies. The private outcome maps, including
their post-measurement states, therefore coincide. Conversely every
live successful prefix selects exactly one index list. This proves
the identity with exact header comparisons without summing over
possible ciphertexts, feedback strings or private histories as
additional guesses.

\paragraph{The short left report.}
Encode each header, including an invalid symbol, injectively at a
fixed binary length and concatenate the first \(t\) encodings.
Compare these two strings by a fresh uniform binary matrix with
\(p\) output bits. It is independent of the trials and used only
for analysis. Report the left image with zeros appended to \(pL\)
bits. All remaining data for the test, including the right image,
are present in \(\mathcal B\) and \(D\). Reject an invalid right
path. If the sequences coincide, the right local checks suffice.
If they differ, their nonzero difference is killed with probability
\(2^{-p}\) by independence of the rows. Even on a false match the
right effect difference is a contraction. Thus the error in replacing
equality is at most \(2^{-p}\) per list in each experiment.

For each fixed matrix use \eqref{eq:short}. A Hermitian contraction
costs at most \(2\delta_*\) in expectation. The product comparison
is exactly the trial for the independent \(D\), because the trial
uses the fixed candidate \(d\) to form its header. Supplying the
true \(D\) to the laboratories before applying \eqref{eq:short}
would invalidate this step. Averaging the matrix and summing the
\(2^{(t+1)b}\) lists at each depth proves \eqref{eq:plain-switch}.
\end{proof}

Since \((L+1)b\le p/128\), \(L\le p\) and \(p\ge4096\),
\[
 B_T\le 4L\,2^{(L+1)b-p/2}\le 2^{-p/4}.
\]
The exponential factor involves short keys. No factor counts
strings of length \(k\).

\subsection{Authentication and the last computational comparison}
In the intermediate experiment switch on unchanged words to the
simulator's header equality rule, immediately expanding a copy to
\(m\). The original header always passes and decrypts to \(m\).
The rules first differ only upon a successful new header on unchanged
words. Run the equality rule and monitor all attempted headers.
Given the generator seed and original header, \(\alpha\) is uniform.
In this run no later check uses \(\alpha,\beta\) separately. The
independent key was sampled independently of \(X,Y\), and keys on
changed pairs are computed from the submitted words. Conditional on
the fixed data the entire path distribution, including the quantum
memory, is independent of \(\alpha\). By \eqref{eq:plain-auth}
the exceptional mass is at most \(T m_C/2^V\). Splitting the
subnormalized branches at the first difference gives the same bound
for any test with \(R\) retained.

The original tag may now be sampled uniformly and independently by
the additive mask \(\beta\). Only \(C\) uses the original generator
seed. Apply Lemma~\ref{lem:pad} with \(G\) hidden. The efficient
reduction forms the header using \(m\) and its challenge
pad, samples \(X,Y\) independently, runs the equality rule, expands
copies, supplies feedback and applies the test. It uses the initial
systems only once. With a uniform pad the resulting law is exactly
the externally expanded online simulation. Adding \eqref{eq:plain-switch},
\(T\lceil k/V\rceil/2^V\) and \eqref{eq:pad} gives
\eqref{eq:plain-total}, negligible for every prescribed polynomial
\(L\) even with index rounding. It remains to prove Proposition~\ref{prop:short}.

\section{Extraction with changed keys and a local report}\label{sec:short}

For simultaneous changes see~\cite[Theorem~5]{BJK} and~\cite[Appendix~A]{ABJ}.
Our quantum-message companion~\cite[Part~IV, \S~28]{PWQ} includes a
label in each input triple. It marks unchanged triples and keeps all
other values jointly with the right laboratory's remaining algebra
in the commuting model.
Here we use equal-length classical inputs in the spatial model.
Lemma~\ref{lem:schedule} allows the extra left report needed for
feedback in Section~\ref{sec:trial}. It can contain local data beyond
the flags and keys of Proposition~\ref{prop:inner}.

\subsection{Seeded maps and the function on two words}\label{sec:plain-maps}
Retain \eqref{eq:plain-lengths}. Put
\[
\begin{aligned}
 t_0&=p^6,\qquad s_0=p^{14},\qquad H_0=(L+3)s_0,\\
 Q&=\min\{2^j:2^j>4Lp,\ j\in\mathbb Z,\ j\ge0\},\qquad D_0=Q^2 .
\end{aligned}
\]
Use the fixed bases of Section~\ref{sec:parameters} and its polynomial
convention. The degrees \(p,t_0,V\) are powers of two. The orders
\(Q,2t_0\) are polynomial, with \(Q\le8Lp,\ D_0\le64p^4\).
In Sections~\ref{sec:seeded}--\ref{sec:rounds} make the substitution
\begin{equation}\label{eq:plain-recursion}
\begin{aligned}
 (T,n_X,d,k,g)&=(L,N_0,N_0,b,4),\\
 (p,t,s,\rowlen,q,D_g)&=(p,t_0,s_0,H_0,Q,D_0),\\
 F(X,Y)&=\Ext_b(X,S)\quad\text{with \(S\) from \eqref{eq:key}} .
\end{aligned}
\end{equation}
Thus \(F\) denotes the key map here. Keep both equality flags separately.
Here \(Q\) is the advice field order. The disclosure length in
Lemma~\ref{lem:schedule} is \(L(b+p)\). The final map needs no rank test.

With \(A_*=N_0,\ j_*=H_0\), we have \(b\le H_0<N_0<(2t_0)^5\).
The degree-four design takes \(\lceil R_0/16\rceil\) graphs per fresh
grid when \(R_0\) remain. The overlap sum is at most
\(j-R_0+16(\lceil R_0/16\rceil-1)<j\) and
\(64t_0^2(1+\lceil\log H_0\rceil)\le s_0\), since \(H_0\le p^{16}\)
and \(64(1+16\log p)\le p^2\). Lemma~\ref{lem:seeded} gives error
\begin{equation}\label{eq:short-seeded}
             H_0\sqrt{2(N_0+1)2^{-t_0}}\le 2^{-t_0/3}
\end{equation}
because \(3\log(2(N_0+1)H_0^2)\le t_0\) for \(p\ge4096\).

\subsection{Transfers and entropy accounting}\label{sec:plain-transfer}
\begin{proof}[Proof of Proposition~\ref{prop:short}]
Place \(R\) and an inert purifying register on the right. Retain the
left report as \(A\) in Lemma~\ref{lem:schedule}. With both duplicates
and the full opposite laboratory, Lemma~\ref{lem:transfer} gives
\begin{equation}\label{eq:plain-transfer}
 e(\Ext_j(W,S_0)\mid A_0)\le 2u+2v+e_0,\qquad e_0=2^{-t_0/8},
\end{equation}
for seed error \(u\) and distance \(v\) to the \(j+t_0\) entropy
witness. Here \(A_0\) is the retained sender space.
The exchange uses \(q_0=2L+4p(L+1)\) bits, with \(q_0+p+1\le t_0/12\).
Before the return at separation, smoothing gives
\(H_0-(L+1)s_0=2s_0\ge s_0+t_0\). For \(u=e(Z_{i-1}\mid\bob)\), the three
orders (including the empty list) bound the \(W_i,Z_i\) errors by
\(12u+7e_0\) and \(24u+15e_0\), so \(e(Z_i\mid\bob)\le40^i e_0\).
\paragraph{The report and final seed.}
The right computes and sends all changed final seeds. Send the
honest last prefix and compute \(S\) on the right. The left knows
each changed left word and its final seed. It can now send the
changed keys (using \(0^b\) on unchanged pairs) \emph{and} its arbitrary
local report before receiving \(S\), at total cost at most \(L(b+p)\) bits. The two
last transfers give error at most \(7\cdot40^{D_0}e_0\).

A sufficient entropy budget for each long input, including the
largest extraction, is
\begin{equation}\label{eq:plain-surplus}
  2q_0+p+8(D_0+2)(L+1)H_0+L(b+p)+H_0+t_0\le N_0 .
\end{equation}
This is \(C_*\) from Lemma~\ref{lem:schedule} plus disclosure and
the largest entropy requirement. With \(b,L\le p\), \(H_0\le2p^{15}\),
\(D_0\le64p^4\) and \(p\ge4096\), the left side is below
\(4096p^{20}\le p^{24}\). We checked the short row separately.

Average the conditional comparisons and restore the discarded mass.
In trace distance the total cost is at most
\[
        (2LN_0+1)2^{-p}+7\cdot40^{D_0}2^{-t_0/8}\le2^{-p/2}.
\]
Indeed \(2LN_0+1\le2^{p/2-1}\) and \(3+6D_0+p/2+1\le t_0/8\).
Within each classical input and output block the extra copies are
fixed functions of the preserved labels. Dephase the classical
reports and trace out unused copies to recover precisely the actual
right residual system and \(R\) in \eqref{eq:short}.
\end{proof}

All lengths, loops and field operations in the code are polynomial
in \(\lambda,L\). Together with \eqref{eq:plain-total} this proves
Theorem~\ref{thm:plain}. Neither the proof transmissions nor the sum
over candidate keys is performed by the code or simulator.

\section{Why the plain-model length depends on the budget}\label{sec:budget-limit}

Choose \(L(\lambda)\) before the lengths, then allow all \(T\le L(\lambda)\).
Although \(H_*\) cancels from the rate, a single plain-model schedule
\(n(\lambda)\) for all polynomial \(T\), including polynomials in \(n\),
remains open.
The two costs of \(L\) enter at different steps.
\[
\begin{array}{ll}
\text{Extraction \eqref{eq:plain-surplus}} &
 Q>4Lp,\quad D_0=Q^2,\quad L(b+p)\text{ disclosure bits},\\
\text{Trial feedback \eqref{eq:plain-switch}} &
 2^{(T+1)b}\le 2^{(L+1)b}\le 2^{p/128}.
\end{array}
\]
The first pays for separating advice, changed rows, seeds, keys and
one report. The second counts short keys at the last depth to make
the local replies agree. The choice \(p\ge128(L+1)(b+1)\) absorbs
this count only in the prescribed range.

In Part~II a matched prefix and fixed analysis data determine the
literals, leaving local tests. Here a short tag need not determine
a literal without the key. Even an honestly sampled binding matrix
would not certify every matrix in a submitted header. Requiring a
binding witness in verification would require supplying it jointly
with a switched row in hiding mode. Indistinguishability of public
matrices alone supplies no such witness. This limitation of the proof
gives no impossibility result.

\section*{Scope of the finite checks}
The functions in \texttt{verify.py} use integers and rationals on finite
examples. General operator bounds, asymptotics and security require the
proofs above. The program neither tests the LWE assumption nor allocates large codewords.

\paragraph{Statistical codes.}
\texttt{grid\_counts}, \texttt{separating\_advice} and
\texttt{base\_encryption} cover four grids, \(65\,535\) differences,
the posterior and \(16\,384\) shifted-tag cases.
\texttt{right\_instrument} gives \(269/6760\) with transpose versus
\(1421/6760\) without. \texttt{tuple\_measurement} finds interference
in all eight aggregate cells under common normalization.
\texttt{hash\_control} bounds both mean squares in \eqref{eq:coherenthash}
by \(I/64\) over \(65\,536\) maps, using rational enclosures for labeled
recovery. \texttt{prefix\_tests} checks \(10\,920\) identities.
\texttt{quantum\_histories} compares aggregated laws with recursion
on 256 history pairs per Bell example. Omitting the common \(1/\sqrt2\), the full-rank
determinant is \((12/25)^{2j}\), giving 121 and 13 positive records.
\texttt{parameters} checks bounds for 192 pairs \((T,\xi)\) and
\texttt{growing\_parameters} checks 240 schedules. Another 192 tests use synthetic lengths.

\paragraph{Equal shares.}
\texttt{signed\_cells} and \texttt{capacity} cover 520 cells, occupancies,
\(1\,203\) line counts and 264 ceilings, including the seven one-bit
improvements above. \texttt{partition\_sharpness} checks 44 bounds,
22 Gram tables and 16 Bell tests. \texttt{rank\_checks} uses both
\(2^{\lfloor cn\rfloor}\) and \(\lfloor2^{cn}\rfloor\) at 44 interior
scales \(c=(T-1)/(4(T+1))\), 33 endpoint roots, 729 graphs and
the noncommuting frame moment \eqref{eq:frame} at sizes one to four.

\paragraph{Public CRS.}
\texttt{check\_lengths}, \texttt{check\_grid} and
\texttt{check\_real\_arithmetic} cover 531 lengths, inverse sampling
and arithmetic at \(\lambda=16\). For \(q=4,M=5\),
\texttt{check\_hiding} lifts openings including empty fibers on
\(1024\) keys (mean variation \(261/4096\), collision \(35/128\)).
\texttt{check\_shifts} tests 208 maps and \texttt{check\_toy\_code}
tests signed headers. In \texttt{check\_prefixes}, partial traces match
\eqref{eq:matching} on \(8192\) examples, with selected gap
\(188521274563/10^{14}<3/8\).

\paragraph{Plain model.}
\texttt{plain\_parameters}, \texttt{sampling} and \texttt{finite\_fields}
test 576 schedules, Taylor weights, grid overlaps, 392 advice triples
and \(4\,095\) tag differences. In \texttt{feedback}, 384 toy reference
recursions agree with the trial sum. Each nonzero six-bit difference
has \(32^2\) collisions among all \(64^2\) ordered fingerprint row
pairs, including repetitions.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}